\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Rigidity of hyperbolic cusps with convex boundary for general dual metrics},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremone}{Theorem 1}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dS}{\mathrm{dS}}

\newcommand{\sysess}{\mathrm{sys}_{\mathrm{ess}}}
\newcommand{\sysc}{\mathrm{sys}_c}
\newcommand{\Haus}{\mathcal{H}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\CBB}{\mathrm{CBB}}
\newcommand{\III}{\mathrm{III}}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\sArea}{sArea}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Perim}{Perim}
\DeclareMathOperator{\Length}{Length}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Cut}{Cut}
\DeclareMathOperator{\dev}{dev}
\DeclareMathOperator{\slit}{slit}
\DeclareMathOperator{\argmin}{arg\,min}

\title[Dual-metric rigidity of hyperbolic cusps]{Rigidity of hyperbolic cusps with convex boundary for general dual metrics}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $T^2$ be the closed oriented $2$-torus, and let $d$ be a $\CAT(1)$ length metric on $T^2$ whose non-constant contractible closed local geodesics all have length greater than $2\pi$. We prove that a convex hyperbolic cusp is uniquely determined up to isometry fixing the cusp apex by its dual metric $(T^2,d)$. This extends the polyhedral theorem of Fillastre and Izmestiev and the smooth theorem for curvature less than~$1$ to general dual metrics, settling the doubly periodic case of Schlenker's parabolic problem. We adapt the method of Volkov and Prosanov and the surgery framework of the companion paper on Fuchsian manifolds. Here the Hessian of the Schl\"afli functional degenerates along parabolic dilations. We overcome this degeneracy using a discrete isoperimetric inequality on the flat cone torus formed by the links and a stability estimate that does not depend on the combinatorics.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Main result}\label{sec:intro-main}
Let $T^2$ be the closed oriented $2$-torus. Working in the upper half-space model $\Hy^3=\{(x_1,x_2,t)\in\R^2\times(0,\infty)\}$ with distinguished ideal point $\infty\in\partial_\infty\Hy^3$, a \emph{convex hyperbolic cusp} (or simply a \emph{cusp}) is a pair $(G,\Lambda)$, where $\Lambda\subset\R^2$ is a rank-$2$ lattice of horizontal parabolic translations $(x,t)\mapsto(x+\lambda,t)$ for $\lambda\in\Lambda$, and $G\subset\Hy^3$ is a $\Lambda$-invariant closed convex subset that is upward closed and trapped between two horoballs:
\[
\{t\ge H'\} \subset G \subset \{t\ge m\} \qquad \text{for some constants } 0<m\le H'<\infty.
\]
The quotient $C=G/\Lambda$ is a complete hyperbolic $3$-manifold with a single rank-$2$ cusp end at $\infty$ and compact convex boundary $\partial C=\partial G/\Lambda\cong T^2$. The standard orientation of $\R^2$ induces a canonical orientation on $\R^2/\Lambda$, and via horizontal projection on $\partial C$ and on the dual quotient $\Sigma_G/\Lambda$ defined below. A \emph{marking} of $(G,\Lambda)$ is an orientation-preserving isomorphism $\pi_1(T^2)\xrightarrow{\sim}\Lambda$, meaning that it sends positively oriented bases of $\pi_1(T^2)$ to positively oriented bases of $\Lambda\subset\R^2$; equivalently, it specifies an isotopy class of orientation-preserving homeomorphisms $T^2\to\Sigma_G/\Lambda$.

Associated to $\partial G$ is its \emph{dual surface} (Gauss image) $\Sigma_G\subset\dS^3$, consisting of all downward-oriented supporting planes of $G$ in $\Hy^3$, equipped with the intrinsic path metric $d_{\Sigma_G}$ induced from de Sitter space $\dS^3$ (see~\cite[\S10]{PaperH} and~\cite[\S2.5]{PaperQ}). The quotient $(T^2,d):=(\Sigma_G,d_{\Sigma_G})/\Lambda$ is the \emph{dual metric} of the cusp $(G,\Lambda)$. When $\partial G$ is smooth and strictly convex, the Gauss map identifies $d$ with the Riemannian metric induced by the third fundamental form $\III$ of $\partial G/\Lambda$. For any convex hyperbolic cusp, $(T^2,d)$ is a length metric on $T^2$ of curvature at most~$1$ in the sense of Alexandrov ($\CAT(1)$) whose non-constant contractible closed local geodesics all have length greater than $2\pi$, written $\sysc(d)>2\pi$.

Conversely, every such metric on $T^2$ is realized as the dual metric of a convex hyperbolic cusp: the strictly polyhedral case was established by Fillastre and Izmestiev~\cite{FI11}, and the general $\CAT(1)$ existence theorem was proved in~\cite[Theorem~10.3]{PaperH}. For uniqueness, Fillastre and Izmestiev~\cite[Theorem~A]{FI11} proved uniqueness in the strictly polyhedral case using a concave Schl\"afli variational principle, up to hyperbolic isometries fixing $\infty$ (including vertical parabolic dilations $(x,t)\mapsto\lambda(x,t)$ for $\lambda>0$). Among all convex cusps, uniqueness when the dual metric is smooth ($C^\infty$) of curvature less than~$1$ was established in~\cite[Theorem~11]{PaperQ}. On the induced-metric ($\CBB(-1)$) side, polyhedral existence and uniqueness are due to Fillastre--Izmestiev~\cite{FI09}, general existence is due to Fillastre--Izmestiev--Veronelli~\cite{FIV16}, and general induced-metric uniqueness follows from the non-compact convex-set rigidity theorems of Luo--Luo--Rao~\cite{LLR26} and Zhao~\cite{Zhao26}. In higher genus ($g\ge 2$), general induced-metric rigidity of compact Fuchsian hyperbolic $3$-manifolds was proved by Prosanov~\cite{Pro23} using a polyhedral stability method of Volkov's type~\cite{Vol68}, applied at two scales; for the polyhedral dual metric on compact admissible hyperbolic $3$-manifolds, see~\cite{Pro25}. For compact Fuchsian manifolds, uniqueness for general $\CAT(1)$ dual metrics was established in the companion paper~\cite[Theorem~1]{PaperF}.

Our main result, Theorem~\ref{thm:main}, establishes uniqueness of convex hyperbolic cusps for all $\CAT(1)$ dual metrics on $T^2$, with no smoothness assumption. This settles uniqueness in the general doubly periodic ($T^2$-invariant) case of Schlenker's parabolic dual-metric problem~\cite[\S4.4, Question~4.12]{Sch20}.

\begin{theoremone}\headlabel{1}{thm:main}
Let $(T^2,d)$ be a length metric on the $2$-torus $T^2$ of curvature at most~$1$ in the sense of Alexandrov ($\CAT(1)$) whose non-constant contractible closed local geodesics all have length greater than $2\pi$. Let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be two marked convex hyperbolic cusps in $\Hy^3$ whose dual metrics are isometric to $(T^2,d)$ via orientation-preserving isometries respecting the markings. Then there exists an orientation-preserving isometry $F\in\Isom^+(\Hy^3)$ fixing $\infty$ such that $F\Lambda_1 F^{-1}=\Lambda_2$, compatibly with the markings, $F(G_1)=G_2$, and $F$ induces the given isometry between the dual metrics.
\end{theoremone}

Any unmarked isometry $f\colon(\Sigma_{G_1}/\Lambda_1,d_{G_1})\to(\Sigma_{G_2}/\Lambda_2,d_{G_2})$ pulls back the marking of $(G_2,\Lambda_2)$ to a marking of $(G_1,\Lambda_1)$, after composing with an orientation-reversing isometry of $\Hy^3$ fixing $\infty$ if $f$ reverses orientation. Thus the marked and unmarked uniqueness statements are equivalent: every isometry between the dual metrics of two convex hyperbolic cusps extends to an isometry of $\Hy^3$ fixing $\infty$ and mapping one cusp onto the other.

\subsection{Overview of the proof}\label{sec:intro-overview}
The proof of Theorem~\ref{thm:main} adapts the Volkov--Prosanov mixed-object scheme~\cite{Vol68,Pro23} and the dual-metric surgery framework of~\cite{PaperF} to the parabolic cusp setting on $T^2$. Unlike the compact Fuchsian case of~\cite{PaperF}, vertical parabolic dilations $(x,t)\mapsto\lambda(x,t)$ act by uniform additive shifts $h\mapsto h+c\cdot\mathbf{1}$ on the support heights. The hyperbolic Schl\"afli functional $V$ is therefore invariant, and its Hessian $M=\Hess_h V$ is degenerate along the constant vector $\mathbf{1}$.

In Section~\ref{sec:setup}, we set up Minkowski coordinates for convex polyhedral cusps with coparticles $P=P(d,V,h)$ and show in Proposition~\ref{prop:power} that the Hessian $M$ coincides with the cotangent Laplacian of the Euclidean power diagram on the flat cone torus $(\bar S,\bar g)$ formed by the links, with edge weights $w_e=\bar\ell_e/\bar d_e$. We also verify that the gnomonic link homeomorphism $\Psi_{\mathrm{link}}\colon(T^2,d)\to(\bar S,\bar g)$ is globally bi-Lipschitz with constants controlled by $\osc_V(h)$ and a net radius $r_1$, and in Proposition~\ref{prop:schlafli} we derive the Schl\"afli formula $dV=\sum_i\kappa_i\,dh_i-\sum_e\ell_e\,d\alpha_e$ when the metric varies on semi-ideal bricks.

In Section~\ref{sec:klein}, we introduce a real-analytic $1$-form $\eta$ on the Klein disk whose exterior derivative is the hyperbolic area form (Lemma~\ref{lem:kite}) to control the geometry of a dual face $F_w$ when its vertical cone curvature $\kappa_w$ is negative. From this we obtain a quantitative lower bound on $-\kappa_w$ at obstructive vertices (Lemma~\ref{lem:nonobs}) and an area estimate bounding $\sArea_{\mathrm{Klein}}(F_w)$ from below in terms of $A^*_w$ and $|\kappa_w|$ when $\kappa_w$ is small and negative (Lemma~\ref{lem:klein-area}).

In Section~\ref{sec:iso}, because $M\mathbf{1}=0$, we replace the pointwise diagonal scaling estimate of~\cite{PaperF} with an $A^*$-weighted discrete isoperimetric inequality on $(\bar S,\bar g)$ whose constant is uniform over all triangulations (Corollary~\ref{cor:iso}). For contractible dual cycles (Proposition~\ref{prop:caseB}), an inward parallel flow first bounds the inradius of a flat cone disk by its area (Lemma~\ref{lem:inradius}). We then slit the disk along a shortest-path forest, apply Green's theorem, and peel leaves in reverse order of first visit to bound the holonomy error independently of tree depth. For essential dual cycles (Proposition~\ref{prop:caseA}), the flat link metrics converge uniformly to a smooth flat torus; developing a box bounded by four minimizing geodesics then gives a contradiction.

In Section~\ref{sec:stability}, a discrete coarea argument (Lemma~\ref{lem:coarea}) turns the isoperimetric cut bound into an oscillation bound for $(-M)^{-1}b$. Lemma~\ref{lem:sharp-osc} then sharpens the oscillation threshold of~\cite[Proposition~6.16]{FI11} for critical points of $-V$ by $C^1$ continuation. We combine this threshold with continuation backward in $s$ by the implicit function theorem, on a larger oscillation domain, and with an inward pseudo-gradient flow on the compact convex polytope $P_{C_1}$; this proves the stability estimate of Theorem~\ref{thm:stab}, with constants independent of $|V|$ and of the triangulation.

In Section~\ref{sec:cusp}, we set up a global dome chart on $T^2$ and establish convergence of pulled-back dual metrics (Lemma~\ref{lem:conv}). Using a compact Klein polar body, we reduce cusp rigidity to equality of support heights on the support of the dual curvature-excess measure (Propositions~\ref{prop:height-uniq} and~\ref{prop:flat-uniq}). We also prove empty-disk, net, and gradient bounds (Lemma~\ref{lem:net-grad}), construct circumscribed approximations with sequential shaving (Proposition~\ref{prop:shaving}), and verify the polyhedral transport estimates on $T^2$ for all real support heights (Proposition~\ref{prop:transport}).

Finally, Section~\ref{sec:assembly} completes the proof of Theorem~\ref{thm:main}. We pick two disjoint non-flat balls $U_\pm$ to factor out uniform height shifts under parabolic dilations. We then transfer to the torus the metric surgeries of~\cite{PaperF}, including the clearing of cone points from coarse edges, and the Volkov--Prosanov mixed-object scheme gives the contradiction.

\section{Minkowski geometry and the Schl\"afli functional}\label{sec:setup}

\subsection{Upper half-space and Minkowski coordinates}\label{sec:setup-mink}
Work in the upper half-space model $\Hy^3=\{(x_1,x_2,t)\in\R^2\times(0,\infty)\}$ with cusp apex $\infty\in\partial_\infty\Hy^3$ and truncating horosphere $H_0=\{t=t_0\}$ for a fixed $t_0>0$. Given any reference height $T_0>0$, identify $\Hy^3$ with the future hyperboloid $\{X\in\R^{1,3}:\langle X,X\rangle=-1,\ X_0>0\}$ in Minkowski space with inner product $\langle X,Y\rangle=-X_0Y_0+X_1Y_1+X_2Y_2+X_3Y_3$, sending $(0,0,T_0)$ to $(1,0,0,0)$ and $\infty$ to the null ray $\R_{>0}(1,0,0,1)$ by
\begin{equation}\label{eq:mink-X}
X(x,t) = \left(\frac{|x|^2+t^2+T_0^2}{2T_0t},\ \frac{x_1}{t},\ \frac{x_2}{t},\ \frac{|x|^2+t^2-T_0^2}{2T_0t}\right).
\end{equation}
Set $o_{\mathrm{vec}}:=\frac{t_0}{T_0}(1,0,0,1)$. This future-directed null vector satisfies $\langle o_{\mathrm{vec}},o_{\mathrm{vec}}\rangle=0$ and $\langle X(x,t),o_{\mathrm{vec}}\rangle=-t_0/t$.

A lower dome (Euclidean hemisphere orthogonal to $\partial_\infty\Hy^3$)
\[
L_i = \partial D(c_i,\rho_i) = \bigl\{(x,t)\in\Hy^3 : |x-c_i|^2+t^2=\rho_i^2\bigr\}
\]
has highest point $p_i=(c_i,\rho_i)$, horosphere foot $q_i=(c_i,t_0)\in H_0$, and outward unit normal $N_i\in\dS^3$ pointing down into $D(c_i,\rho_i)$, so that the upward closed half-space $H^-_{L_i}=\{|x-c_i|^2+t^2\ge\rho_i^2\}$ is $\{\langle X,N_i\rangle\le 0\}$. In Minkowski coordinates,
\begin{equation}\label{eq:mink-N}
N(c_i,\rho_i) = \left(\frac{|c_i|^2-\rho_i^2+T_0^2}{2T_0\rho_i},\ \frac{c_{i,1}}{\rho_i},\ \frac{c_{i,2}}{\rho_i},\ \frac{|c_i|^2-\rho_i^2-T_0^2}{2T_0\rho_i}\right).
\end{equation}
Direct substitution gives $\langle N_i,N_i\rangle=1$, $\langle X(x,t),N_i\rangle=(\rho_i^2-|x-c_i|^2-t^2)/(2t\rho_i)$, and
\begin{equation}\label{eq:mink-uh}
u_i := \langle -N_i,o_{\mathrm{vec}}\rangle = \frac{t_0}{\rho_i} = e^{h_i} > 0, \qquad h_i := \dist_{\mathrm{signed}}(H_0,L_i) = \ln\frac{t_0}{\rho_i}\in\R.
\end{equation}
A vertical parabolic dilation $(x,t)\mapsto\lambda(x,t)$ with $\lambda>0$ fixes $\infty$, multiplies each radius $\rho_i$ by $\lambda$, shifts the support-height vector by $h\mapsto h+c\cdot\mathbf{1}$ where $c=-\ln\lambda$, and scales $u\mapsto e^c u$.

\subsection{Power-diagram Laplacian and link geometry}\label{sec:setup-power}
Let $V\subset T^2$ be a finite nonempty subset. Denote by $D_c(V)$ the space of marked concave spherical cone-metrics on $(T^2,V)$ with cone angles $\theta_i=2\pi+A^*_i\ge 2\pi$ at all $i\in V$, constant curvature $+1$ on $T^2\setminus V$, and $\sysc(d)>2\pi$; let $D_{sc}(V)\subset D_c(V)$ be the subspace of strictly concave metrics where $\theta_i>2\pi$ for every $i\in V$. For $d\in D_c(V)$ and an admissible height vector $h\in\mathcal{H}(d)$~\cite[Proposition~4.15]{FI11}, let $P=P(d,V,h)$ be the corresponding convex polyhedral cusp with coparticles and compatible geodesic triangulation $\mathcal{T}$ of $(T^2,d)$. Here $\mathcal{U}(d):=\exp(\mathcal{H}(d))\subset\R_{>0}^V$ is the closed convex polyhedral cone (in $\R_{>0}^V$) of admissible support-function values $u=e^h$, with nonempty interior $\Int\mathcal{U}(d)=\exp(\Int\mathcal{H}(d))$ consisting of the non-obstructive configurations~\cite[Proposition~4.15 and Lemma~4.20]{FI11}, and $\mathcal{M}^*(d):=\mathcal{H}(d)/\R\cdot\mathbf{1}$ is the quotient by uniform height shifts. Let $(\bar S,\bar g)$ denote the flat Euclidean cone torus formed by gluing the Euclidean link triangles $\triangle q_iq_jq_k$ of the semi-ideal bricks $B_{ijk}$~\cite[\S3.3]{FI11}, with horospherical coordinates scaled by $t_0^{-1}$ so that $q_i$ corresponds to $c_i/t_0$ and each dome has scaled radius $e^{-h_i}=\rho_i/t_0$.

\begin{proposition}\label{prop:power}
Let $P=P(d,V,h)$ with $d\in D_c(V)$ and $h\in\mathcal{H}(d)$, with no sign condition on the vertical cone curvatures $\kappa_i=2\pi-\omega_i$ or on $h_{ij}$ and $h_{ijk}$.
\begin{enumerate}[label=(\arabic*)]
\item Each link edge $e=(ij)\in E(\mathcal{T})$ has Euclidean length $\bar d_e$ given by
\begin{equation}\label{eq:power-d}
\bar d_{ij}^2 = e^{-2h_i}+e^{-2h_j}-2e^{-h_i-h_j}\cos\alpha_{ij}, \qquad \cosh h_{ij} = \frac{e^{h_j}\bar d_{ij}}{\sin\alpha_{ij}}, \qquad \cosh h_{ji} = \frac{e^{h_i}\bar d_{ij}}{\sin\alpha_{ij}},
\end{equation}
and the quantity $\bar h_{ij}:=e^{-h_i}\tanh h_{ij}$ satisfies $\bar h_{ij}+\bar h_{ji}=\bar d_{ij}$.
\item In each link triangle $\triangle=\triangle q_iq_jq_k$, the horizontal projection $\bar v_\Delta$ of the primal vertex $v_\Delta=L_i\cap L_j\cap L_k$ is the Euclidean power center of the circles $(q_i,e^{-h_i})$, $(q_j,e^{-h_j})$, and $(q_k,e^{-h_k})$, with signed perpendicular distance $\bar h_{ijk}=\frac{\sin\alpha_{ij}}{e^{h_i+h_j}\bar d_{ij}}\tanh h_{ijk}$ to the line $q_iq_j$ and projected dual edge length $\bar\ell_e:=\bar h_{ijk}+\bar h_{ijl}\ge 0$.
\item The Hessian $M=\Hess_h V(d,h)$ of the Schl\"afli functional~\cite[Lemma~5.10, eq.~(33)]{FI11} coincides with the power-diagram cotangent Laplacian:
\begin{equation}\label{eq:power-M}
w_e := \frac{\tanh h_{ijk}+\tanh h_{ijl}}{\sin\alpha_e\cosh h_{ij}\cosh h_{ji}} = \frac{\bar\ell_e}{\bar d_e} \ge 0, \qquad x^T(-M)x = \sum_{e=(ij)\in E(\mathcal{T})} \frac{\bar\ell_e}{\bar d_e}(x_i-x_j)^2.
\end{equation}
\item Counting loop edges twice in the vertex sum, the link areas satisfy
\begin{equation}\label{eq:power-area}
\sum_{e\in E(\mathcal{T})} \bar d_e\bar\ell_e = 2\Area_{\E^2}(\bar S), \qquad \sum_{i\in V} \sArea_{\E^2}(\bar F_i) = \Area_{\E^2}(\bar S),
\end{equation}
where $\sArea_{\E^2}(\bar F_i):=\frac{1}{2}\sum_{\vec e=(i\to j)}\bar h_{ij}\bar\ell_e = e^{-2h_i}\sArea_{\mathrm{Klein}}(F_i)$, with $\sArea_{\mathrm{Klein}}(F_i)$ denoting the signed Klein area of the developed face $F_i$ defined in~\eqref{eq:sarea-klein-def}.
\item On each brick triangle $\Delta\subset S^2$, where the $1$-homogeneous support function takes the form $u(x)=e^{h(x)}=c_{\mathrm{vec}}\cdot x$ with $c_{\mathrm{vec}}\in\R^3$ and $\|c_{\mathrm{vec}}\|=t_0/t(v_\Delta)$, the gnomonic map $x\mapsto y(x):=x/u(x)$ sends $\Delta$ diffeomorphically onto the Euclidean link triangle $\triangle q_iq_jq_k\subset\{z\cdot c_{\mathrm{vec}}=1\}$ and glues across all edges of $\mathcal{T}$ to a global homeomorphism $\Psi_{\mathrm{link}}\colon(T^2,d)\to(\bar S,\bar g)$ satisfying
\begin{equation}\label{eq:link-pullback}
\Psi_{\mathrm{link}}^*\bar g_{\E^2} = e^{-2h}(g_d+dh\otimes dh), \qquad dA_{\bar S} = \frac{\sqrt{u^2+\|\nabla_{S^2}u\|^2}}{u^3}\,dA_d.
\end{equation}
If $0=\min_V h\le\max_V h\le C$ and $V$ is an $r_1$-net in $(T^2,d)$ with $r_1\in(0,\pi/2)$, then with $M_u:=e^C/\cos r_1$ we have $1\le u\le M_u$, $\|\nabla_{S^2}u\|\le M_u$,
\begin{equation}\label{eq:link-bilip}
\frac{1}{M_u}\,d(x,y) \le d_{\bar S}\bigl(\Psi_{\mathrm{link}}(x),\Psi_{\mathrm{link}}(y)\bigr) \le \sqrt{1+M_u^2}\,d(x,y) \qquad (\forall x,y\in T^2),
\end{equation}
and, denoting by $\sysess$ the infimum of lengths of non-contractible closed curves on $T^2$,
\begin{equation}\label{eq:link-sys-area}
\sysess(\bar S) \ge \frac{\sysess(T^2,d)}{M_u}, \qquad \frac{\Area(T^2,d)}{M_u^2} \le \Area_{\E^2}(\bar S) \le \sqrt{2}\,M_u\Area(T^2,d).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
To establish~(1) and~(2), consider two lower domes $L_i$ and $L_j$ with scaled radii $R_i=e^{-h_i}$ and $R_j=e^{-h_j}$ meeting at exterior dihedral angle $\alpha_{ij}\in(0,\pi)$. Their normals satisfy $\langle N_i,N_j\rangle=(R_i^2+R_j^2-\bar d_{ij}^2)/(2R_iR_j)=\cos\alpha_{ij}$, which gives the first identity in~\eqref{eq:power-d}. From~\cite[eq.~(60)]{FI11}, we have $\sinh h_{ij}=(e^{h_j-h_i}-\cos\alpha_{ij})/\sin\alpha_{ij}$, and hence
\[
\cosh^2 h_{ij} = \frac{e^{2(h_j-h_i)}-2e^{h_j-h_i}\cos\alpha_{ij}+1}{\sin^2\alpha_{ij}} = \left(\frac{e^{h_j}\bar d_{ij}}{\sin\alpha_{ij}}\right)^2.
\]
Since $\cosh h_{ij}>0$, the remaining identities in~\eqref{eq:power-d} follow. Furthermore,
\[
\bar h_{ij} = \frac{e^{-h_i}\sinh h_{ij}}{\cosh h_{ij}} = \frac{e^{-2h_i}-e^{-h_i-h_j}\cos\alpha_{ij}}{\bar d_{ij}},
\]
so $\bar h_{ij}+\bar h_{ji}=\bar d_{ij}$. In the horizontal plane, the power functions $f_m(z)=|z-q_m|^2-R_m^2$ take the common value $-(t_v/t_0)^2$ at $\bar v_\Delta=x_v/t_0$ for $m\in\{i,j,k\}$. The intersection semicircle $L_i\cap L_j$ has scaled Euclidean radius $r_{ij}/t_0=R_iR_j\sin\alpha_{ij}/\bar d_{ij}$, which equals $\sin\alpha_{ij}/(e^{h_i+h_j}\bar d_{ij})$. The signed horizontal distance from its highest point $p_{ij}$, which projects onto the line $q_iq_j$, to $\bar v_\Delta$ equals $(r_{ij}/t_0)\tanh h_{ijk}=\bar h_{ijk}$ and has the sign of $h_{ijk}$.

After substituting~\eqref{eq:power-d} into the expression for $w_e$, the factors $\sin\alpha_e$ and $e^{h_i+h_j}$ cancel, so $w_e=\bar\ell_e/\bar d_e$. This proves~(3).

For~(4), observe that for any Euclidean triangle $\triangle q_iq_jq_k$ and any point $\bar v\in\R^2$, the sum of signed areas of the three subtriangles with apex $\bar v$ satisfies $\frac{1}{2}(\bar d_{ij}\bar h_{ijk}+\bar d_{jk}\bar h_{jki}+\bar d_{ki}\bar h_{kij})=\Area_{\E^2}(\triangle)$. Summing over all $\triangle\in\mathcal{T}$ and grouping by edges gives $\sum_e \bar d_e\bar\ell_e=2\Area_{\E^2}(\bar S)$, since every edge has two distinct sides because all cone angles are at least $2\pi$~\cite[Remark~5.11]{FI11}. Splitting $\bar d_e=\bar h_{ij}+\bar h_{ji}$ then shows that $\sum_i\sArea_{\E^2}(\bar F_i)=\Area_{\E^2}(\bar S)$. Since $\bar h_{ij}=e^{-h_i}\tanh h_{ij}$ and $\bar\ell_e=e^{-h_i}(\tanh h_{ijk}+\tanh h_{ijl})/\cosh h_{ij}$, we obtain
\[
\frac{1}{2}\bar h_{ij}\bar\ell_e = \frac{1}{2}e^{-2h_i}(\tanh h_{ijk}+\tanh h_{ijl})\frac{\sinh h_{ij}}{\cosh^2 h_{ij}},
\]
whose sum over all half-edges incident to $i$ equals $e^{-2h_i}\sArea_{\mathrm{Klein}}(F_i)$.

For~(5), on each non-degenerate spherical brick triangle $\Delta\subset S^2$, the map $y(x)=x/u(x)$ sends $\Delta$ into the affine plane $\{z\cdot c_{\mathrm{vec}}=1\}$. Because $x\cdot x=1$ and $x\cdot dx=0$, differentiating gives $dy=(u\,dx-x\,du)/u^2$. Hence $|dy|^2=(u^2|dx|^2+du^2)/u^4=e^{-2h}(g_d+dh\otimes dh)$ and $dA_{\bar S}=u^{-3}\sqrt{u^2+\|\nabla_{S^2}u\|^2}\,dA_d$, which is~\eqref{eq:link-pullback}. For any two vertices $x_i,x_j$ of $\Delta$, we have $|y(x_i)-y(x_j)|^2=u_i^{-2}+u_j^{-2}-2(u_iu_j)^{-1}\cos\alpha_{ij}=\bar d_{ij}^2$, so $y(\Delta)$ is congruent to $\triangle q_iq_jq_k$. Along each shared edge $e=[x_i,x_j]$ with $\alpha_{ij}\in(0,\pi)$, the restriction $u|_e$ is determined by $u_i$ and $u_j$ alone, so $y$ glues continuously to a global homeomorphism $\Psi_{\mathrm{link}}\colon T^2\to\bar S$. Writing any $x\in\Delta$ as a nonnegative linear combination $x=\sum_{a=1}^3\lambda_a x_a$ gives $\sum_{a=1}^3\lambda_a\ge|x|=1$, hence $u(x)\ge\min_V u=1$. The upper bounds $u\le M_u$ and $\|\nabla_{S^2}u\|\le M_u$ follow from Lemma~\ref{lem:net-grad}(3) below, which relies only on the $1$-homogeneous convexity of $u$ on $\cone(T^2,d)$. Combining these bounds with~\eqref{eq:link-pullback}, we obtain $M_u^{-2}g_d\le\Psi_{\mathrm{link}}^*\bar g_{\E^2}\le(1+M_u^2)g_d$ and $M_u^{-2}dA_d\le dA_{\bar S}\le\sqrt{2}\,M_u\,dA_d$, from which~\eqref{eq:link-bilip} and~\eqref{eq:link-sys-area} follow.
\end{proof}

\subsection{The varying-metric Schl\"afli formula}\label{sec:setup-schlafli}
The space of all marked spherical cone-metrics on $(T^2,V)$ (without the restriction $\theta_i\ge 2\pi$) carries a standard smooth $3|V|$-manifold structure, with local coordinate charts near any $d_0\in D_c(V)$ given by the edge lengths $(\alpha_e)_{e\in E(\mathcal{T}_0)}$ of any non-degenerate geodesic triangulation $\mathcal{T}_0$ of $(T^2,d_0)$. Small perturbations preserve the strict triangle inequalities, and transition maps between overlapping triangulations are real-analytic by spherical trigonometry. Inside this ambient smooth manifold, $D_{sc}(V)$ is an open smooth $3|V|$-manifold, while $D_c(V)$ is a smooth manifold with corners embedded in it and cut out by the inequalities $\theta_i\ge 2\pi$ ($i\in V$). Set $\mathcal{H}(D_c(V)):=\{(d,h):d\in D_c(V),\ h\in\mathcal{H}(d)\}$, with interior $\Int\mathcal{H}(D_c(V)):=\{(d,h):d\in D_{sc}(V),\ h\in\Int\mathcal{H}(d)\}$, and define the Schl\"afli functional
\begin{equation}\label{eq:V-def}
V(d,h) := \sum_{i\in V} h_i\kappa_i - 2\Vol\bigl(P(d,V,h)\bigr),
\end{equation}
where $\Vol(P)$ is the algebraic sum of the hyperbolic volumes of the semi-ideal bricks $B_{ijk}$~\cite[Definition~5.4]{FI11}.

\begin{proposition}\label{prop:schlafli}
The functional $V$ belongs to $C^0(\mathcal{H}(D_c(V)))\cap C^1(\Int\mathcal{H}(D_c(V)))$, is invariant under uniform shifts $h\mapsto h+c\cdot\mathbf{1}$, and satisfies $V(d,\cdot)\in C^2(\mathcal{H}(d))$ with $\Hess_h V(d,h)=M$ for every fixed $d\in D_c(V)$. On $\Int\mathcal{H}(D_c(V))$, its total differential is
\begin{equation}\label{eq:schlafli-dV}
dV = \sum_{i\in V} \kappa_i\,dh_i - \sum_{e\in E(\mathcal{T})} \ell_e\,d\alpha_e,
\end{equation}
which extends continuously across weighted-Delaunay flip walls and across boundary angle-$\pi$ crease perturbations.
\end{proposition}

\begin{proof}
Fix a non-degenerate geodesic triangulation $\mathcal{T}$ of $(T^2,d)$ and truncate the ideal apex $\infty$ of each brick $B_{ijk}$ by the horosphere $H_0=\{t=t_0\}$~\cite[Figure~8]{FI11}. The truncated brick $B_{ijk}^{\mathrm{tr}}$ has seven faces---the horospherical triangle $\triangle q_iq_jq_k\subset H_0$, three vertical hyperbolic faces containing vertical rays from $\infty$, and three lower-dome faces on $L_i,L_j,L_k$---and fifteen edges. The three horospherical edges $q_iq_j,q_jq_k,q_kq_i\subset H_0$ meet the vertical faces at constant dihedral angle $\pi/2$ because every vertical face consists of geodesics orthogonal to $H_0$. Likewise, the six edges $p_ip_{ij},\dots,p_kp_{kj}$ between dome faces and vertical faces meet at constant dihedral angle $\pi/2$ because each vertical geodesic from $\infty$ to $p_i$ is orthogonal to $L_i$. The three truncated vertical edges $q_ip_i,q_jp_j,q_kp_k$ have signed truncated lengths $h_i,h_j,h_k$ and interior dihedral angles $\omega_{ijk},\omega_{jik},\omega_{kij}$, which are the Euclidean angles of $\triangle q_iq_jq_k$ and sum to $\pi$. Finally, the three primal half-edges $vp_{ij},vp_{jk},vp_{ki}$ have signed lengths $h_{ijk},h_{jki},h_{kij}$ and interior dihedral angles $\pi-\alpha_{ij},\pi-\alpha_{jk},\pi-\alpha_{ki}$.

Apply the Milnor--Rivin Schl\"afli formula for horospherically truncated ideal hyperbolic polyhedra~\cite[p.~294]{Mil94}, \cite[Theorem~14.5]{Riv94}, \cite[\S5.2, Lemma~5.5]{FI11} to each of the six signed semi-ideal orthoschemes decomposing $B_{ijk}$. Extending from the embedded regime $h_i,h_{ij},h_{ijk}>0$ to the connected open parameter domain $\mathcal{D}_\Delta\times\R^3$ by real-analytic continuation, all internal orthoscheme edges cancel in pairs and leave
\[
2\,d\Vol(B_{ijk}) = -(h_i\,d\omega_{ijk}+h_j\,d\omega_{jik}+h_k\,d\omega_{kij}) + (h_{ijk}\,d\alpha_{ij}+h_{jki}\,d\alpha_{jk}+h_{kij}\,d\alpha_{ki}).
\]
Summing over all bricks of $\mathcal{T}$ and substituting $\sum_{\Delta\ni i}d\omega_{ijk}=-d\kappa_i$ and $h_{ijk}+h_{ijl}=\ell_e$ gives $2\,d\Vol(P)=\sum_{i\in V}h_i\,d\kappa_i+\sum_{e\in E(\mathcal{T})}\ell_e\,d\alpha_e$. Differentiating~\eqref{eq:V-def} cancels $\sum_i h_i\,d\kappa_i$ identically; what remains is~\eqref{eq:schlafli-dV}, on each fixed-triangulation cell.

Across any weighted-Delaunay flip wall in $\Int\mathcal{H}(D_c(V))$, or at fixed $d\in D_c(V)$, both adjacent triangulations $\mathcal{T}$ and $\mathcal{T}'$ are non-degenerate, flipped edges satisfy $\ell_e=0$ and $w_e=0$, and shared edges retain identical signed half-lengths on a common refinement. Hence $V\in C^1(\Int\mathcal{H}(D_c(V)))$ and $V(d,\cdot)\in C^2(\mathcal{H}(d))$~\cite[Proposition~5.8]{FI11}. Consider also a boundary point of $\partial\mathcal{H}(D_c(V))$ where a dual face $D_1^*$ has interior angle $\pi$ at a vertex $i$ along two boundary edges $ik$ and $il$ forming a crease segment $k\text{--}i\text{--}l$. Because $D_1^*$ lies in the open hemisphere $\{x\in S^2 : c_{\mathrm{vec}}\cdot x>0\}$, we have $\alpha_{ik}+\alpha_{il}<\pi$, and the three planes $L_i,L_k,L_l$ meet in a common hyperbolic line $\gamma=L_k\cap L_l$ containing the primal vertex $v_1$ dual to $D_1^*$ as well as the vertices $v_2,v_3$ dual to the faces across $ik$ and $il$. Perturbing $d$ so that the crease bends to form a collapsing triangle $\triangle ikl$ with interior angle $\pi-\epsilon$ at $i$ ($\epsilon\downarrow 0$) produces a primal vertex $v_0\to v_0^*\in\gamma$ lying between $v_1$ and both $v_2,v_3$, and with edge lengths satisfying $\cos\alpha_{kl}=\cos(\alpha_{ik}+\alpha_{il})+\sin\alpha_{ik}\sin\alpha_{il}(1-\cos\epsilon)$, so $d\alpha_{kl}=d\alpha_{ik}+d\alpha_{il}+O(\epsilon)\,d\epsilon$. Letting $\ell_{kl}\to\ell_1$, $\ell_{ik}\to\ell_2$, and $\ell_{il}\to\ell_3$, we have $\ell_1+\ell_2=\ell_{ik}^{\mathrm{lim}}$ and $\ell_1+\ell_3=\ell_{il}^{\mathrm{lim}}$, so
\[
\ell_{kl}\,d\alpha_{kl}+\ell_{ik}\,d\alpha_{ik}+\ell_{il}\,d\alpha_{il} \longrightarrow (\ell_1+\ell_2)\,d\alpha_{ik}+(\ell_1+\ell_3)\,d\alpha_{il} = \ell_{ik}^{\mathrm{lim}}\,d\alpha_{ik}+\ell_{il}^{\mathrm{lim}}\,d\alpha_{il},
\]
while $\omega_{ikl}\to\pi$ preserves continuity of $\kappa_i$ and of $dV$. Finally, shift invariance holds because $\sum_{i\in V}\kappa_i=0$ on $T^2$~\cite[Lemma~5.7]{FI11}.
\end{proof}
\section{Klein face areas and non-obstructiveness}\label{sec:klein}

Fix $P=P(d,V,h)$ with $d\in D_{sc}(V)$ and $h\in\mathcal{H}(d)$, together with a compatible triangulation $\mathcal{T}$. Fix a strictly conical vertex $w\in V$ with cone angle $\theta_w=2\pi+A^*_w>2\pi$ and vertical cone curvature $\kappa_w=2\pi-\omega_w$, and assume that all developed vertices $v_{j,j+1}$ of the face $F_w$ lie in $B_{\Hy^2}(p_w,R)$. Develop the boundary chain $\Gamma$ of $F_w$ into the Klein disk $\D^2\subset\R^2$ centered at $O=p_w$, so that all developed vertices lie in $B_{\E^2}(O,\tanh R)$.

In $\D^2$, each co-oriented edge line $e_j$ ($j=1,\dots,n$) has equation $x\cos\alpha_j+y\sin\alpha_j=\tanh g_j$ with $g_j:=h_{wj}\in\R$, outward unit normal $\hat n_j=(\cos\alpha_j,\sin\alpha_j)$, unit tangent $\hat t_j=(-\sin\alpha_j,\cos\alpha_j)$, and normal advance $\alpha_{j+1}-\alpha_j=\omega_{j,j+1}\in(0,\pi)$ summing to $\omega_w=2\pi-\kappa_w$. The edge displacement from $v_{j-1,j}$ to $v_{j,j+1}$ equals $\frac{\tanh g_{j,j+1}+\tanh g_{j,j-1}}{\cosh g_j}\,\hat t_j$, which points along $+\hat t_j$ whenever $\ell_j=g_{j,j-1}+g_{j,j+1}>0$. Thus consecutive positive-length edges always turn counterclockwise. Define the signed Klein area of $F_w$ by
\begin{equation}\label{eq:sarea-klein-def}
\sArea_{\mathrm{Klein}}(F_w) := \frac{1}{2}\int_\Gamma (x\,dy-y\,dx) = \frac{1}{2}\sum_{j=1}^n (\tanh g_{j,j-1}+\tanh g_{j,j+1})\frac{\sinh g_j}{\cosh^2 g_j}.
\end{equation}

\subsection{The hyperbolic area one-form}\label{sec:klein-kite}
Define the real-analytic $1$-form $\eta$ on $\D^2$ by
\begin{equation}\label{eq:eta-def}
\eta := \frac{(1-r^2)^{-1/2}-1}{r^2}(x\,dy-y\,dx) = \frac{1}{\sqrt{1-r^2}\bigl(1+\sqrt{1-r^2}\bigr)}(x\,dy-y\,dx), \qquad r^2=x^2+y^2<1.
\end{equation}
In polar coordinates, $d\eta=(1-r^2)^{-3/2}\,dx\wedge dy=dA_{\Hy^2}$ on $\D^2$, and $\eta$ vanishes identically along every radial ray from $O$. Consequently, for any oriented closed polygonal curve $C\subset\D^2$ with winding number $n_C(p)$ around $p\in\D^2\setminus C$,
\begin{equation}\label{eq:sarea-winding}
\begin{aligned}
\sArea_{\Hy^2}(C) &:= \oint_C \eta = \iint_{\D^2} n_C(p)\,dA_{\Hy^2}(p), \\
\sArea_{\mathrm{Klein}}(C) &:= \frac{1}{2}\oint_C (x\,dy-y\,dx) = \iint_{\D^2} n_C(p)\,dA_{\mathrm{Klein}}(p).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:kite}
For every $2$-corner $(\gamma_{j,j+1};g_j,g_{j+1})$ with $g_j,g_{j+1}\in\R$ and $\gamma_{j,j+1}\in(0,\pi)$,
\begin{equation}\label{eq:kite-corner}
\gamma_{j,j+1}-\omega_{j,j+1} = \int_{[p_j,v_{j,j+1}]} \eta + \int_{[v_{j,j+1},p_{j+1}]} \eta.
\end{equation}
Cutting $\Gamma$ at any vertex $v_*$, so that $\Gamma$ runs from $v_*$ to $v_*'=R_{\omega_w}(v_*)=R_{-\kappa_w}(v_*)$, and setting $C:=\Gamma\cup[v_*',v_*]$, we obtain
\begin{equation}\label{eq:kite-loop}
A^*_w+\kappa_w = \int_\Gamma \eta = \sArea_{\Hy^2}(C) - \int_{[v_*',v_*]} \eta.
\end{equation}
In particular, when $\kappa_w=-\eps<0$ with $\eps\in(0,\pi)$, we have $v_*'=R_{+\eps}(v_*)$, $\int_{[v_*',v_*]}\eta=-\Area_{\Hy^2}(\triangle Ov_*v_*')\in[-\eps(\cosh R-1),0]$, and $\frac{1}{2}\int_{[v_*',v_*]}(x\,dy-y\,dx)=-\frac{1}{2}r_*^2\sin\eps\le 0$ for $r_*:=\|v_*\|$. Therefore
\begin{equation}\label{eq:kite-neg}
A^*_w = \eps+\sArea_{\Hy^2}(C)+\Area_{\Hy^2}(\triangle Ov_*v_*'), \qquad \sArea_{\mathrm{Klein}}(F_w) = \sArea_{\mathrm{Klein}}(C)+\frac{1}{2}r_*^2\sin\eps,
\end{equation}
which gives $\sArea_{\Hy^2}(C)\ge A^*_w-\eps\cosh R$ and $\sArea_{\mathrm{Klein}}(F_w)\ge\sArea_{\mathrm{Klein}}(C)$.
\end{lemma}

\begin{proof}
In $\R^{1,2}$, the unit normals
\[
N_1 = (\sinh g_1,\cosh g_1,0), \qquad N_2 = (\sinh g_2,\cosh g_2\cos\omega,\cosh g_2\sin\omega)
\]
satisfy $\cos\gamma = \langle N_1,N_2\rangle = -\sinh g_1\sinh g_2+\cosh g_1\cosh g_2\cos\omega$.
For every triple $(g_1,g_2,\gamma)\in\R\times\R\times(0,\pi)$, the inequalities $\cos\gamma<1\le\cosh(g_1-g_2)$ and $\cos\gamma>-1\ge-\cosh(g_1+g_2)$ imply $|\cos\gamma+\sinh g_1\sinh g_2|<\cosh g_1\cosh g_2$. Hence $\omega(g_1,g_2,\gamma)\in(0,\pi)$ and the Klein coordinates $p_1,p_2,v_{12}\in\D^2$ are real-analytic functions on the connected open domain $\R\times\R\times(0,\pi)$. On the nonempty open subset $\{g_1,g_2,g_{12},g_{21}>0\}$, the embedded convex hyperbolic quadrilateral $Op_1v_{12}p_2$ has interior angles $\omega,\pi/2,\pi-\gamma,\pi/2$, so Gauss--Bonnet gives $\gamma-\omega=\Area_{\Hy^2}(Op_1v_{12}p_2)=\int_{[p_1,v_{12}]}\eta+\int_{[v_{12},p_2]}\eta$ since radial segments contribute $0$. By real-analytic continuation,~\eqref{eq:kite-corner} holds on all of $\R\times\R\times(0,\pi)$.

Summing~\eqref{eq:kite-corner} over $j=1,\dots,n$ merges $[v_{j-1,j},p_j]+[p_j,v_{j,j+1}]=[v_{j-1,j},v_{j,j+1}]$ along each straight line $e_j$, using rotational invariance of $\eta$ to match the cut endpoints, and gives $\int_\Gamma\eta=\sum_{j=1}^n(\gamma_{j,j+1}-\omega_{j,j+1})=A^*_w+\kappa_w$, proving~\eqref{eq:kite-loop}. When $\kappa_w=-\eps\in(-\pi,0)$, the chord $[v_*',v_*]$ runs clockwise from angle $+\eps$ to $0$ around $O$. Thus $\int_{[v_*',v_*]}\eta=-\Area_{\Hy^2}(\triangle Ov_*v_*')$ and $\frac{1}{2}\int_{[v_*',v_*]}(x\,dy-y\,dx)=-\frac{1}{2}r_*^2\sin\eps$. Because $\triangle Ov_*v_*'$ lies inside the hyperbolic sector of radius $R$ and central angle $\eps$, its hyperbolic area is at most $\eps(\cosh R-1)$. This gives~\eqref{eq:kite-neg} and the concluding inequalities.
\end{proof}

\subsection{Quantitative non-obstructiveness}\label{sec:klein-nonobs}

\begin{lemma}\label{lem:nonobs}
Suppose $w\in V$ with $\theta_w=2\pi+A^*_w>2\pi$ has all developed vertices of $F_w$ in $B_{\Hy^2}(p_w,R)$ and is obstructive, meaning that some merged vertex $v_*$ of $F_w$ has merged hyperbolic exterior angle $\gamma_{\mathrm{orig}}(v_*)\ge\pi$. Then
\begin{equation}\label{eq:nonobs}
-\kappa_w \ge \min\!\left(\frac{\pi}{4},\ \frac{A^*_w}{17\cosh^3 R}\right).
\end{equation}
\end{lemma}

\begin{proof}
By~\cite[Lemma~6.11]{FI11} (see also~\cite[Lemma~4.5]{PaperF}), obstructiveness implies $\kappa_w<0$; set $\eps:=-\kappa_w=\omega_w-2\pi>0$. If $\eps\ge\pi/4$, then~\eqref{eq:nonobs} holds immediately, so assume $0<\eps<\pi/4$.

At any vertex $v\in B_{\Hy^2}(O,R)$ with Euclidean norm $r_v=\tanh\rho_v$ ($\rho_v\le R$), the differential $T:=d(\mathrm{Klein})_v\colon T_v\Hy^2\to T_v\D^2$ is an orientation-preserving linear isomorphism. Rotating coordinates so that $v=(r_v,0)$, the Klein metric $ds_{\Hy^2}^2=\cosh^4(\rho_v)\,dx^2+\cosh^2(\rho_v)\,dy^2$ shows that in orthonormal bases $T$ has singular values $\cosh^{-2}\rho_v$ and $\cosh^{-1}\rho_v$. The induced circle homeomorphism $\Phi_T(u):=Tu/\|Tu\|$ satisfies $\Phi_T(-u)=-\Phi_T(u)$ and lifts to a smooth strictly increasing diffeomorphism $\widetilde\Phi_T\colon\R\to\R$ with
\begin{equation}\label{eq:klein-dphi}
\widetilde\Phi_T(\theta+\pi)=\widetilde\Phi_T(\theta)+\pi, \qquad \frac{d\widetilde\Phi_T}{d\theta} = \frac{\cosh\rho_v}{\cos^2\theta+\cosh^2\rho_v\sin^2\theta} \in \left[\frac{1}{\cosh R},\ \cosh R\right].
\end{equation}
At a merged vertex $v_*$, the directed hyperbolic tangents of the consecutive merged edge lines advance monotonically counterclockwise by $\gamma_{j,j+1}\in(0,\pi)$ with sum $\gamma_{\mathrm{orig}}(v_*)$, while their Klein images $\hat t_j$ advance monotonically counterclockwise by $\omega_{j,j+1}\in(0,\pi)$ with sum $\tau_*:=\omega(v_*)$. By~\eqref{eq:klein-dphi}, $\gamma_{\mathrm{orig}}(v_*)\ge k\pi$ if and only if $\tau_*\ge k\pi$ for every integer $k\ge 1$; in particular, $\tau_*\ge\pi$.

Consider first the degenerate case $L=0$, where all edges have length $0$. Then all $n$ corners merge at a single vertex $v_0\in B_{\Hy^2}(O,R)$ with $\gamma_{\mathrm{orig}}(v_0)=2\pi+A^*_w$ and $\tau_*=\omega_w=2\pi+\eps$. Integrating~\eqref{eq:klein-dphi} gives
\[
\eps = \widetilde\Phi_T(\theta_0+2\pi+A^*_w)-\widetilde\Phi_T(\theta_0)-2\pi = \int_{\theta_0}^{\theta_0+A^*_w}\frac{d\widetilde\Phi_T}{d\theta}\,d\theta \ge \frac{A^*_w}{\cosh R} \ge \frac{A^*_w}{17\cosh^3 R}.
\]

Assume now that the Euclidean length $L$ of $\Gamma$ is positive. Cut $\Gamma$ at the obstructive merged vertex $v_*$. If only one edge has positive length, then $\tau_*=\omega_w=2\pi+\eps$, $\Gamma=[v_*,v_*']$, and $C=[v_*,v_*']\cup[v_*',v_*]$ has $\sArea_{\Hy^2}(C)=0$, so~\eqref{eq:kite-neg} gives $A^*_w\le\eps\cosh R$ directly. In general, rotate $\D^2$ around $O$ so that the outgoing positive-length edge from $v_*=(x_0,y_0)$ has heading $\theta(0^+)=0$, and parameterize $\Gamma(s)=(x(s),y(s))$ by Euclidean arclength $s\in[0,L]$ from $\Gamma(0)=v_*$ to $\Gamma(L)=v_*'=R_{+\eps}(v_*)$. Because positive-length edges turn counterclockwise, the heading $\theta(s)$ is piecewise constant and non-decreasing on $(0,L)$, satisfying
\[
0 = \theta(0^+) \le \theta(s) \le \theta(L^-) = \omega_w-\tau_* = 2\pi+\eps-\tau_* \le \pi+\eps < \frac{5\pi}{4}.
\]
Let $s_1\in[0,L]$ be the parameter where $\theta(s)$ crosses $\pi$, setting $s_1=L$ if $\theta(L^-)\le\pi$. On $[0,s_1]$, we have $y'(s)=\sin\theta(s)\ge 0$, so $y(s)$ rises from $y_0$ to $y_{\max}:=y(s_1)$. On $[s_1,L]$, we have $\theta(s)\in(\pi,\pi+\eps]$, which gives $x'(s)=\cos\theta(s)<0$ and $0\le -y'(s)=\tan(\theta(s)-\pi)(-x'(s))\le(\tan\eps)(-x'(s))$. Integrating over $[s_1,L]$ and using $x(s_1)-x(L)<2$ from $\Gamma\subset\D^2$ gives $0\le y_{\max}-y(L)<2\tan\eps$. Since $|y(L)-y_0|\le|v_*'-v_*|=2\|v_*\|\sin(\eps/2)<\eps$, the entire closed curve $C=\Gamma\cup[v_*',v_*]$ lies inside $B_{\E^2}(O,\tanh R)$ and inside the horizontal strip
\[
S_{\mathrm{strip}} := (-1,1)\times\bigl[\min(y_0,y(L)),\ y_{\max}\bigr].
\]
Using $\tan\eps<\frac{4}{\pi}\eps$ on $(0,\pi/4)$, the strip height satisfies $H_{\mathrm{strip}}=\max(y_{\max}-y_0,y_{\max}-y(L))<\eps+2\tan\eps<4\eps$, so $\Area_{\E^2}(S_{\mathrm{strip}})<8\eps$.

For every point $p=(x_p,y_p)\in\D^2\setminus C$ whose first coordinate $x_p$ avoids all vertex $x$-coordinates, shoot the upward vertical ray $R_p^+=\{(x_p,y):y>y_p\}$. Along $\Gamma$, the derivative $x'(s)=\cos\theta(s)$ is strictly positive on $I_1:=\{\theta\in[0,\pi/2)\}$, zero on $\{\theta=\pi/2\}$, and strictly negative on $I_3:=\{\theta\in(\pi/2,\pi+\eps]\}$ because $\pi+\eps<3\pi/2$. Hence $I_1$ crosses $R_p^+$ at most once left-to-right, contributing $0$ or $-1$ to $n_C(p)$; $I_3$ crosses $R_p^+$ at most once right-to-left, contributing $0$ or $+1$; and the chord $[v_*',v_*]$ crosses $R_p^+$ at most once, contributing $-1$, $0$, or $+1$. Thus $|n_C(p)|\le 2$ for almost every $p\in\D^2\setminus C$, whereas $n_C(p)=0$ outside $S_{\mathrm{strip}}\cap B_{\E^2}(O,\tanh R)$. Since $dA_{\Hy^2}=(1-r^2)^{-3/2}\,dA_{\E^2}\le\cosh^3(R)\,dA_{\E^2}$ on $B_{\E^2}(O,\tanh R)$,~\eqref{eq:sarea-winding} and~\eqref{eq:kite-neg} give $\sArea_{\Hy^2}(C)\le 2\cosh^3(R)\cdot 8\eps=16\cosh^3(R)\,\eps$ and therefore $A^*_w\le\eps\cosh R+16\cosh^3(R)\,\eps\le 17\cosh^3(R)\,\eps$, proving~\eqref{eq:nonobs}.
\end{proof}

\subsection{Klein area at small negative curvature}\label{sec:klein-area}

\begin{lemma}\label{lem:klein-area}
Let $w\in V$ with $\theta_w=2\pi+A^*_w>2\pi$ have all developed vertices of $F_w$ in $B_{\Hy^2}(p_w,R)$.
\begin{enumerate}[label=(\arabic*)]
\item If $\kappa_w\in[0,\pi)$, then $\sArea_{\mathrm{Klein}}(F_w)\ge\cosh^{-3}(R)A^*_w-\frac{1}{2}\kappa_w$.
\item If $\kappa_w=-\eps$ with $\eps\in(0,\pi/4)$, then
\begin{equation}\label{eq:klein-area}
\sArea_{\mathrm{Klein}}(F_w) \ge \cosh^{-3}(R)\,A^*_w - 7\eps.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Assertion~(1) is~\cite[Lemma~4.4]{PaperF}. To prove~(2), consider first the degenerate case $L=0$ where all edges have length $0$. Then $\sArea_{\mathrm{Klein}}(F_w)=0$, while all $n$ corners merge at a single vertex $v_0\in B_{\Hy^2}(O,R)$ with $\gamma_{\mathrm{orig}}(v_0)=2\pi+A^*_w$ and $\omega_w=2\pi+\eps$. Integrating~\eqref{eq:klein-dphi} gives $A^*_w\le\eps\cosh R$, and hence $\cosh^{-3}(R)A^*_w\le\cosh^{-2}(R)\eps\le\eps<7\eps$. This establishes~\eqref{eq:klein-area}.

Assume henceforth that $L>0$, so that $r_*:=\max_j\|v_{j,j+1}\|\in(0,\tanh R]$. Choose a merged vertex $v_*$ attaining $\|v_*\|=r_*$, cut $\Gamma$ at $v_*$, and rotate $\D^2$ around $O$ so that $v_*=(r_*,0)$ and $v_*'=(r_*\cos\eps,r_*\sin\eps)$. Put $\theta_{\mathrm{out}}:=\theta(0^+)$, $\omega_*:=\omega(v_*)\in(0,2\pi+\eps]$, and $\theta_{\mathrm{in}}^{(0)}:=\theta_{\mathrm{out}}-\omega_*$. Because $\Gamma\subset\overline{B}(O,r_*)$ and the outgoing edge from $(r_*,0)$ enters $\{x<r_*\}$, we may choose $\theta_{\mathrm{out}}\in(\pi/2,3\pi/2)$. Similarly, the unrotated incoming edge enters $(r_*,0)$ from $\overline{B}(O,r_*)\setminus\{v_*\}$, which forces $\cos\theta_{\mathrm{in}}^{(0)}>0$. Since $\theta_{\mathrm{in}}^{(0)}=\theta_{\mathrm{out}}-\omega_*$ lies in $(-3\pi/2-\eps,3\pi/2)$ and $\eps<\pi/4$, the positivity $\cos\theta_{\mathrm{in}}^{(0)}>0$ splits into two disjoint ranges.

Suppose first that $\theta_{\mathrm{in}}^{(0)}\in(-3\pi/2-\eps,-3\pi/2)$. Then $\omega_*>2\pi$, and for every $s\in(0,L)$ the heading satisfies $\frac{\pi}{2}<\theta_{\mathrm{out}}\le\theta(s)\le\theta(L^-)=\theta_{\mathrm{in}}^{(0)}+2\pi+\eps<\frac{\pi}{2}+\eps$. Hence $x'(s)=\cos\theta(s)<0$ and $y'(s)=\sin\theta(s)>\cos\eps>0$ everywhere on $(0,L)$, so $\Gamma$ is a graph $x=x_\Gamma(y)$ over $y\in[0,r_*\sin\eps]$ joining $(r_*,0)$ to $(r_*\cos\eps,r_*\sin\eps)$. Because $\frac{dx_\Gamma}{dy}=\cot\theta(s)$ is non-increasing as $y$ increases, $x_\Gamma(y)$ is concave and lies everywhere to the right of the closing chord $x_{\mathrm{chord}}(y)$. Hence $n_C(x,y)=\mathbf{1}_{x_{\mathrm{chord}}(y)<x<x_\Gamma(y)}\in\{0,1\}$ almost everywhere. Since $n_C\ge 0$ everywhere on $B_{\E^2}(O,\tanh R)$, Lemma~\ref{lem:kite} gives
\begin{align*}
\sArea_{\mathrm{Klein}}(F_w) &\ge \sArea_{\mathrm{Klein}}(C) \ge \cosh^{-3}(R)\sArea_{\Hy^2}(C) \\
&\ge \cosh^{-3}(R)A^*_w-\cosh^{-2}(R)\eps \ge \cosh^{-3}(R)A^*_w-7\eps.
\end{align*}

Suppose instead that $\theta_{\mathrm{in}}^{(0)}\in(-\pi/2,\pi/2)$. Rotate coordinates by $+\eps/2$ to orthonormal $(X,Y)$ axes with unit vectors $\hat u=(\cos\frac{\eps}{2},\sin\frac{\eps}{2})$ and $\hat w=(-\sin\frac{\eps}{2},\cos\frac{\eps}{2})$, so that
\[
v_*=(X_0,Y_-), \qquad v_*'=(X_0,Y_+), \qquad X_0:=r_*\cos\frac{\eps}{2}, \qquad Y_\pm:=\pm r_*\sin\frac{\eps}{2},
\]
and the closing chord $[v_*',v_*]$ is the vertical segment $\{X=X_0,\ Y\in[Y_-,Y_+]\}$ traversed downward. The rotated heading $\phi(s):=\theta(s)-\eps/2$ is piecewise constant, non-decreasing on $(0,L)$, and satisfies
\[
\phi(0^+)\in\left(\frac{\pi}{2}-\frac{\eps}{2},\ \frac{3\pi}{2}-\frac{\eps}{2}\right), \qquad \phi(L^-)=\theta_{\mathrm{in}}^{(0)}+2\pi+\frac{\eps}{2}\in\left(\frac{3\pi}{2}+\frac{\eps}{2},\ \frac{5\pi}{2}+\frac{\eps}{2}\right).
\]
Define the transition parameters
\begin{align*}
s_1^- &:= \sup\{s\in[0,L]:\phi<\pi\text{ on }(0,s)\}, & s_1^+ &:= \inf\{s\in[0,L]:\phi>\pi\text{ on }(s,L)\}, \\
s_2^- &:= \sup\{s\in[0,L]:\phi<2\pi\text{ on }(0,s)\}, & s_2^+ &:= \inf\{s\in[0,L]:\phi>2\pi\text{ on }(s,L)\}.
\end{align*}
Since $\phi(0^+)<2\pi$ and $\phi(L^-)>\pi$, these satisfy $0\le s_1^-\le s_1^+\le s_2^-\le s_2^+\le L$. On the plateau $[s_1^-,s_1^+]$, where $\phi\equiv\pi$, $Y$ stays constant at $Y_{\mathrm{top}}:=Y(s_1^-)=Y(s_1^+)\ge Y_-$ while $X'=-1$, so $X(s_1^+)\le X(s_1^-)$. On $[s_2^-,s_2^+]$, where $\phi\equiv 2\pi$, $Y$ stays constant at $Y_{\mathrm{bot}}:=Y(s_2^-)=Y(s_2^+)\le Y_+$ while $X'=+1$, so $X(s_2^+)\ge X(s_2^-)$.

The remaining portion of $(0,L)$ splits into three possibly empty open intervals. On $J_1:=(0,s_1^-)$, we have $\phi\in(\frac{\pi}{2}-\frac{\eps}{2},\pi)$ and $Y'=\sin\phi>0$, so $Y$ strictly increases from $Y_-$ to $Y_{\mathrm{top}}$, with $Y_{\mathrm{top}}=Y_-$ if $J_1=\emptyset$. Because $\frac{dX_1}{dY}=\cot\phi$ is non-increasing as $Y$ increases, the resulting graph $X=X_1(Y)$ on $[Y_-,Y_{\mathrm{top}}]$ is concave with $X_1(Y_-)=X_0$ and $X_1(Y_{\mathrm{top}})=X(s_1^-)$. On $J_-:=(s_1^+,s_2^-)$, we have $\phi\in(\pi,2\pi)$ and $Y'=\sin\phi<0$, so $Y$ strictly decreases from $Y_{\mathrm{top}}$ to $Y_{\mathrm{bot}}$; if $J_-=\emptyset$, then $s_1^+=s_2^-$ and $Y_{\mathrm{top}}=Y_{\mathrm{bot}}\in[Y_-,Y_+]$. On $[Y_{\mathrm{bot}},Y_{\mathrm{top}}]$, increasing $Y$ decreases $s$ and hence decreases $\phi\in(\pi,2\pi)$, which increases $\frac{dX_-}{dY}=\cot\phi$; thus the graph $X=X_-(Y)$ is convex with $X_-(Y_{\mathrm{top}})=X(s_1^+)$ and $X_-(Y_{\mathrm{bot}})=X(s_2^-)$. Finally, on $J_2:=(s_2^+,L)$, we have $\phi\in(2\pi,\frac{5\pi}{2}+\frac{\eps}{2})$ and $Y'=\sin\phi>0$, so $Y$ strictly increases from $Y_{\mathrm{bot}}$ to $Y_+$, with $Y_{\mathrm{bot}}=Y_+$ if $J_2=\emptyset$, and the graph $X=X_2(Y)$ on $[Y_{\mathrm{bot}},Y_+]$ is concave with $X_2(Y_{\mathrm{bot}})=X(s_2^+)$ and $X_2(Y_+)=X_0$.

Shooting the rightward horizontal ray $\{(X,Y_p):X>X_p\}$ from any point $p=(X_p,Y_p)\in\R^2\setminus C$ with $Y_p\notin\{Y_-,Y_+,Y_{\mathrm{top}},Y_{\mathrm{bot}}\}$, we obtain the winding-number formula
\begin{equation}\label{eq:winding-3band}
\begin{aligned}
n_C(X,Y) &= \mathbf{1}_{Y\in(Y_-,Y_{\mathrm{top}}),\,X<X_1(Y)} - \mathbf{1}_{Y\in(Y_{\mathrm{bot}},Y_{\mathrm{top}}),\,X<X_-(Y)} \\
&\quad + \mathbf{1}_{Y\in(Y_{\mathrm{bot}},Y_+),\,X<X_2(Y)} - \mathbf{1}_{Y\in(Y_-,Y_+),\,X<X_0},
\end{aligned}
\end{equation}
under the convention $(a,b)=\emptyset$ whenever $a\ge b$. Because $Y_{\mathrm{bot}}\le Y_+$, $Y_{\mathrm{top}}\ge Y_-$, and $Y_{\mathrm{bot}}\le Y_{\mathrm{top}}$, every point where $n_C\ne 0$ lies in one of three disjoint $Y$-bands, and any empty band contributes $0$.

In the top band $Y\in(Y_+,Y_{\mathrm{top}})$, nonemptiness requires $Y_{\mathrm{top}}>Y_+$, which forces both $J_1\ne\emptyset$ and $J_-\ne\emptyset$ with $[Y_+,Y_{\mathrm{top}}]\subseteq[Y_{\mathrm{bot}},Y_{\mathrm{top}}]$. Only $J_1$ and $J_-$ meet this band, so $n_C(X,Y)=\mathbf{1}_{X<X_1(Y)}-\mathbf{1}_{X<X_-(Y)}\ge -1$, taking the value $-1$ precisely when $X_1(Y)<X<X_-(Y)$. Set $t:=(Y_{\mathrm{top}}-Y)/(Y_{\mathrm{top}}-Y_+)\in[0,1]$ and $\lambda:=(Y_{\mathrm{top}}-Y_+)/(Y_{\mathrm{top}}-Y_-)\in(0,1)$. Concavity of $X_1$ on $[Y_-,Y_{\mathrm{top}}]$ gives $X_1(Y)\ge(1-\lambda t)X(s_1^-)+\lambda t X_0$, while convexity of $X_-$ on $[Y_+,Y_{\mathrm{top}}]$ gives $X_-(Y)\le(1-t)X(s_1^+)+t X_-(Y_+)$. We have $X(s_1^+)\le X(s_1^-)$, $X_0-X(s_1^-)\le 2r_*$, and $X_-(Y_+)\le\sqrt{r_*^2-Y_+^2}=X_0$ because $(X_-(Y_+),Y_+)\in\Gamma\subset\overline{B}(O,r_*)$. Since $1-\lambda=(Y_+-Y_-)/(Y_{\mathrm{top}}-Y_-)=2r_*\sin(\eps/2)/(Y_{\mathrm{top}}-Y_-)$, subtracting gives
\begin{align*}
X_-(Y)-X_1(Y) &\le (1-t)\bigl(X(s_1^+)-X(s_1^-)\bigr) + t\bigl(X_-(Y_+)-X_0\bigr) + t(1-\lambda)\bigl(X_0-X(s_1^-)\bigr) \\
&\le t\,\frac{4r_*^2\sin(\eps/2)}{Y_{\mathrm{top}}-Y_-}.
\end{align*}
Integrating over $Y\in(Y_+,Y_{\mathrm{top}})$ using $\int_{Y_+}^{Y_{\mathrm{top}}}t\,dY=\frac{1}{2}(Y_{\mathrm{top}}-Y_+)$ and $(Y_{\mathrm{top}}-Y_+)/(Y_{\mathrm{top}}-Y_-)<1$ gives
\[
\iint_{Y\in(Y_+,Y_{\mathrm{top}})} \bigl(-n_C(X,Y)\bigr)_+\,dX\,dY \le 2r_*^2\sin(\eps/2) \le r_*^2\eps.
\]

In the bottom band $Y\in(Y_{\mathrm{bot}},Y_-)$, nonemptiness requires $Y_{\mathrm{bot}}<Y_-$, which forces $J_2\ne\emptyset$ and $J_-\ne\emptyset$ with $[Y_{\mathrm{bot}},Y_-]\subseteq[Y_{\mathrm{bot}},Y_{\mathrm{top}}]$. Symmetrically, $n_C(X,Y)=\mathbf{1}_{X<X_2(Y)}-\mathbf{1}_{X<X_-(Y)}$, and concavity of $X_2$ on $[Y_{\mathrm{bot}},Y_+]$, convexity of $X_-$ on $[Y_{\mathrm{bot}},Y_-]$, $X(s_2^-)\le X(s_2^+)$, and $X_-(Y_-)\le\sqrt{r_*^2-Y_-^2}=X_0$ give
\[
\iint_{Y\in(Y_{\mathrm{bot}},Y_-)} \bigl(-n_C(X,Y)\bigr)_+\,dX\,dY \le 2r_*^2\sin(\eps/2) \le r_*^2\eps.
\]

In the middle strip $Y\in(Y_-,Y_+)$, the formula~\eqref{eq:winding-3band} gives $-n_C(X,Y)\le 2$ everywhere, while when $J_-=\emptyset$ the top and bottom bands are empty and $-n_C(X,Y)\le 1$. Since $C\subset\overline{B}(O,r_*)$, we have $n_C(X,Y)=0$ for $|X|\ge r_*$, and hence
\[
\iint_{Y\in(Y_-,Y_+)} \bigl(-n_C(X,Y)\bigr)_+\,dX\,dY \le 2\cdot(2r_*)\cdot\bigl(2r_*\sin(\eps/2)\bigr) \le 4r_*^2\eps.
\]

Summing all three bands gives $\iint_{\{n_C<0\}}(-n_C)\,dA_{\mathrm{Klein}}\le 6r_*^2\eps<6\eps$. On the positive set $\{n_C>0\}\subset B_{\E^2}(O,\tanh R)$, dropping the negative contribution to $\sArea_{\Hy^2}(C)$ and applying Lemma~\ref{lem:kite}, we get
\begin{align*}
\iint_{\{n_C>0\}} n_C\,dA_{\mathrm{Klein}} &\ge \cosh^{-3}(R)\iint_{\{n_C>0\}} n_C\,dA_{\Hy^2} \\
&\ge \cosh^{-3}(R)\sArea_{\Hy^2}(C) \ge \cosh^{-3}(R)A^*_w-\cosh^{-2}(R)\eps.
\end{align*}
Combining these estimates with $\sArea_{\mathrm{Klein}}(F_w)\ge\sArea_{\mathrm{Klein}}(C)$ from Lemma~\ref{lem:kite} produces
\[
\sArea_{\mathrm{Klein}}(F_w) \ge \iint_{\{n_C>0\}} n_C\,dA_{\mathrm{Klein}} - \iint_{\{n_C<0\}} (-n_C)\,dA_{\mathrm{Klein}} \ge \cosh^{-3}(R)A^*_w - 7\eps,
\]
completing the proof.
\end{proof}
\section{Isoperimetric cut bounds on the link torus}\label{sec:iso}

\subsection{Inradius bound for flat cone disks}\label{sec:iso-inradius}

\begin{lemma}\label{lem:inradius}
Let $D$ be a compact topological closed disk equipped with a piecewise-Euclidean flat cone metric glued from finitely many Euclidean triangles, with polygonal boundary $\partial D$ and total positive interior curvature
\begin{equation}\label{eq:omega-plus}
\omega^+(D) := \sum_{\substack{q_i\in\Int(D)\\ \kappa_i>0}} \kappa_i < 2\pi, \qquad \kappa_i := 2\pi-\omega_i,
\end{equation}
with no condition on the negative interior curvatures $\kappa_i<0$. Then every point $q\in\Int(D)$ satisfies
\begin{equation}\label{eq:inradius}
\Area(D) \ge \frac{2\pi-\omega^+(D)}{2}\,\dist_D(q,\partial D)^2.
\end{equation}
In particular, whenever $\omega^+(D)<0.01$, we have $\dist_D(q,\partial D)\le\sqrt{\Area(D)/3}$.
\end{lemma}

\begin{proof}
Fix $q\in\Int(D)$ and set $\rho:=\dist_D(q,\partial D)>0$. Define the $1$-Lipschitz distance function $g(x):=\dist_D(x,\partial D)$ and the inward parallel sets
\[
D_t := \{x\in D : g(x)\ge t\}, \qquad L(t) := \Haus^1(\partial D_t) \qquad \text{for } t\in(0,\rho).
\]

A minimizing geodesic from $x\in\Int(D)$ to $\partial D$ never passes through an interior positive-curvature cone point ($\omega_i<2\pi$), because locally developing the sector of angle at most $\omega_i/2<\pi$ into $\R^2$ and replacing the corner by a chord shortens the path. It may pass through finitely many interior negative-curvature cone points ($\omega_i>2\pi$), visiting each at most once, and meets $\partial D$ either orthogonally at an open boundary edge or at a boundary vertex. To verify that only finitely many combinatorial unfolding classes of minimizing geodesics reach each Euclidean triangle $\triangle\subset D$, enclose every vertex of the finite triangulation in pairwise disjoint small balls $B(v,r_0)$ avoiding all non-incident edges. Inside $B(v,r_0)$, a straight geodesic segment missing $v$ sweeps angle less than $\pi$ around $v$, crosses only $O(1)$ triangles in the star of $v$, and cannot re-enter $B(v,r_0)$ without crossing a non-incident edge at length cost bounded below by a positive constant $c_0>0$. Combined with total length at most $\diam(D)$ and at most one visit per negative-curvature cone point, this bounds the number of triangles crossed uniformly.

Subdivide each triangle $\triangle\subset D$ by the finite arrangement of visibility rays emitted from all unfolded boundary vertices and interior cone points of either curvature sign. On each resulting convex subpolygon $P\subset\triangle$, we have $g(x)=\min_{a\in A_P} g_a(x)$ for a finite collection of smooth unit-gradient functions $g_a$ of two types: linear functions $g_a(x)=n_a\cdot x+c_a$ with $|n_a|=1$, representing distance to an unfolded boundary edge, and radial functions $g_a(x)=t_a+|x-p_a|$ with offset $t_a=g(p_a)\ge 0$, representing distance from an unfolded boundary vertex or negative-curvature interior cone point. Along any blocking visibility ray emitted from a positive-curvature interior cone point, the obstructed candidate satisfies $g_a>g$ strictly by the shortcutting argument above and is therefore inactive in a neighborhood of that ray, so it creates no corners or jumps in $\partial D_t$. Consequently, $|\nabla g|=1$ almost everywhere on $D$, and the cut set $\Cut(\partial D)$ where two or more active functions $g_a$ tie for the minimum is a finite union of straight segments, parabola arcs, and hyperbola arcs. Exclude the finite set $E_{\mathrm{crit}}\subset(0,\rho)$ consisting of values of $g$ at cone points, vertices of $\Cut(\partial D)$, tangencies of level curves with $\Cut(\partial D)$, head-on collisions $\nabla g_a=-\nabla g_b$, and heights of collapsed $1$-dimensional ridges. For every $t\in(0,\rho)\setminus E_{\mathrm{crit}}$, the set $D_t$ is a finite disjoint union of compact $2$-dimensional domains $U_1(t),\dots,U_{m(t)}(t)$ with $m(t)\ge 1$ since $q\in D_t$. Each boundary $\partial U_j(t)$ is a piecewise-smooth simple closed curve made of straight segments ($k_g=0$) and concave circular arcs of radius $r_a=t-t_a$, whose geodesic curvature with respect to the inward normal $\nabla g$ of $U_j(t)$ equals $-1/r_a$, crossing any active visibility ray orthogonally and $C^1$-smoothly.

For every $x\in D\setminus D_t=\{g<t\}$, a minimizing geodesic from $x$ to $\partial D$ remains in $\{g<t\}$ and joins $x$ to the connected boundary $\partial D$, so $D\setminus D_t$ is path-connected. Because $D$ is a topological disk, every component $U_j(t)$ of $D_t$ has connected complement in $D$ and is therefore a simply connected topological disk with $\chi(U_j(t))=1$.

Fix $t\in(0,\rho)\setminus E_{\mathrm{crit}}$ and a corner $x_k\in\partial U_j(t)$ where two smooth cells $\{g_1\ge t\}$ and $\{g_2\ge t\}$ meet transversely with $\nabla g_1(x_k)\ne\pm\nabla g_2(x_k)$. Locally near $x_k$, $D_t=\{g_1\ge t\}\cap\{g_2\ge t\}$ has tangent cone $\{v\cdot\nabla g_1\ge 0\}\cap\{v\cdot\nabla g_2\ge 0\}$, a convex wedge of interior angle $\alpha_k=\pi-\tau_k\in(0,\pi)$ and exterior turning angle $\tau_k=\angle(\nabla g_1(x_k),\nabla g_2(x_k))\in(0,\pi)$. Differentiating $g_1(x_k(t))=g_2(x_k(t))=t$ gives $x_k'(t)\cdot\nabla g_1=x_k'(t)\cdot\nabla g_2=1$; projecting onto the two inward-pointing boundary unit tangents $T_1,T_2$ entering $\partial U_j(t)$, we find $x_k'(t)\cdot T_1=x_k'(t)\cdot T_2=\tan(\tau_k/2)$. Along each smooth arc $\gamma_a\subset\partial U_j(t)$ advancing inward at normal speed $+1$, the length derivative is $-\int_{\gamma_a}k_g\,ds$, which vanishes on straight segments and equals $+\Delta\theta_a$ on circular arcs of angular span $\Delta\theta_a$. Adding the contributions of all arcs and corners of $\partial U_j(t)$ and using $2\tan(\tau_k/2)\ge\tau_k$ on $(0,\pi)$ yields
\[
\frac{d}{dt}\,\Haus^1(\partial U_j(t)) = -\int_{\partial U_j(t)} k_g\,ds - \sum_{x_k\in\partial U_j(t)} 2\tan\frac{\tau_k}{2} \le -\left(\int_{\partial U_j(t)} k_g\,ds + \sum_{x_k\in\partial U_j(t)} (\pi-\alpha_k)\right).
\]
By piecewise-Euclidean Gauss--Bonnet on the simply connected flat cone disk $U_j(t)$,
\[
\int_{\partial U_j(t)} k_g\,ds + \sum_{x_k\in\partial U_j(t)} (\pi-\alpha_k) = 2\pi - \sum_{p_i\in\Int(U_j(t))} \kappa_i \ge 2\pi - \omega^+(U_j(t)).
\]
Summing over the $m(t)\ge 1$ disjoint components $U_1(t),\dots,U_{m(t)}(t)$, we obtain
\begin{equation}\label{eq:L-prime}
L'(t) \le -\sum_{j=1}^{m(t)}\bigl(2\pi-\omega^+(U_j(t))\bigr) \le -2\pi\,m(t)+\omega^+(D) \le -\bigl(2\pi-\omega^+(D)\bigr)
\end{equation}
for every $t\in(0,\rho)\setminus E_{\mathrm{crit}}$.

Now consider a critical value $t_0\in E_{\mathrm{crit}}$. Away from the finite set of cone points and isolated intersections of active level curves $\{g_a=t_0\}$ with their own active visibility rays, cover $\{g=t_0\}$ by local flat Euclidean charts $B(x_0,r)\subset\Int(D)$ around non-cone points $x_0\in\{g=t_0\}$; in each such chart, triangulation edges are invisible and every active candidate $g_b$ with $g_b(x_0)=t_0$ is smooth with $|\nabla g_b|=1$. For each local candidate $g_a$, let $J^+(a)$ and $J^-(a)$ denote the sets of points on $\{g_a=t_0\}\cap B(x_0,r)$ that are limits of active points of $\partial D_t$ as $t\downarrow t_0$ and $t\uparrow t_0$, respectively. If a non-degenerate open subarc of $\{g_a=t_0\}\cap B(x_0,r)$ lay in $J^+(a)\setminus J^-(a)$, then some candidate $g_b$ would satisfy $g_b=g_a=t_0$ along that subarc with $g_b\le g_a$ on $\{g_a<t_0\}$, so $\nabla g_b=\pm\nabla g_a$ along the subarc. The sign $+\nabla g_a$ determines the same line or circle center and radius along the open subarc, and hence $g_b\equiv g_a$, whereas $-\nabla g_a$ gives $g_b<t_0<g_a$ on $\{g_a>t_0\}$, contradicting membership in $J^+(a)$. Thus $J^+(a)\subseteq J^-(a)$ up to finitely many points for every active local candidate $g_a$. Meanwhile, newly spawned circular arcs around negative-curvature cone points with $g(q_i)=t_0$ have total length at most $\omega_i(t-t_0)\to 0$ as $t\downarrow t_0$. Hence $L(t_0^+)\le L(t_0^-)$ at every $t_0\in E_{\mathrm{crit}}$. Integrating~\eqref{eq:L-prime} from $t$ to $\rho$ with $L(\rho^-)\ge 0$ gives $L(t)\ge(2\pi-\omega^+(D))(\rho-t)$ on $(0,\rho)$. Applying the coarea formula to $g$ on each triangle $\triangle\subset D$, we get
\[
\Area(D) \ge \int_0^\rho L(t)\,dt \ge \int_0^\rho\bigl(2\pi-\omega^+(D)\bigr)(\rho-t)\,dt = \frac{2\pi-\omega^+(D)}{2}\,\rho^2. \qedhere
\]
\end{proof}

\subsection{Contractible dual cycles}\label{sec:iso-contractible}
Let $P=P(d',V,h)$ with $d'\in D_{sc}(V)$, $h\in\mathcal{H}(d')$, and $0=\min_V h\le\max_V h\le C_2$ have compatible triangulation $\mathcal{T}$ and link torus $(\bar S,\bar g)$ satisfying $\Area_{\E^2}(\bar S)\le C_{\mathrm{area}}$. Set $C_{\mathrm{rad}}:=\sqrt{C_{\mathrm{area}}/3}$. In every link triangle $\triangle=\triangle q_iq_jq_k$, the normalization $h_i\ge 0$ ensures that the power center $\bar v_\Delta$ satisfies
\begin{equation}\label{eq:power-center-dist}
|\bar v_\Delta-q_i| = e^{-h_i}\tanh d_{\Hy^2}(p_i,v_\Delta) < e^{-h_i} \le 1.
\end{equation}

Suppose $\gamma$ is a contractible simple closed cycle in the $3$-regular dual graph $\mathcal{T}^*$ that bounds a unique topological disk $\Omega_\gamma\subset T^2$ with nonempty vertex set $U_\gamma:=V\cap\Omega_\gamma$. Let $\mathcal{K}_\gamma$ be the subcomplex of triangles of $\mathcal{T}$ having at least one vertex in $U_\gamma$, partitioned into sets $F_3,F_2,F_1$ of triangles with $3$, $2$, or $1$ vertices in $U_\gamma$. Notice that $F_1$ is nonempty: otherwise every boundary triangle of $\mathcal{K}_\gamma$ would lie in $F_2$, and then all boundary triangles along $\gamma$ would share a single outer vertex $q_k\notin U_\gamma$. Hence $\gamma=\partial N(q_k)$ and $T^2=\Omega_\gamma\cup N(q_k)\cong S^2$, a contradiction. Pulling back $\mathcal{K}_\gamma$ resolves boundary identifications~\cite[Proposition~6.16, Case~1]{FI11} and produces a compact flat cone disk $D_\gamma$ with $\chi(D_\gamma)=\chi(\Omega_\gamma)=1$; in particular, when $|F_1|=1$, the boundary $\partial D_\gamma$ is a $1$-gon. Its interior vertices are $\{q_i:i\in U_\gamma\}$, its boundary $\partial D_\gamma$ consists of the primal edges $(q_j,q_k)$ ($j,k\notin U_\gamma$) of $F_1$-triangles, and $\Area_{\E^2}(D_\gamma)\le\Area_{\E^2}(\bar S)\le C_{\mathrm{area}}$. Write $L_{\bar\ell}(\gamma):=\sum_{e\in\gamma}\bar\ell_e$ and $A^*(U):=\sum_{i\in U}A^*_i$.

\begin{proposition}\label{prop:caseB}
Suppose $K:=\sum_{i\in U_\gamma}|\kappa_i|<0.01$ and $L_{\bar\ell}(\gamma)<1$, and set $R_{\mathrm{dev}}:=3+3C_{\mathrm{rad}}$. Then
\begin{equation}\label{eq:slit-area-bound}
\sum_{i\in U_\gamma} \sArea_{\E^2}(\bar F_i) \le \frac{1}{2\pi}\,L_{\bar\ell}(\gamma)^2 + \left(2.2+\frac{2e^{2K}}{\pi}K\right)R_{\mathrm{dev}}^2\sum_{i\in U_\gamma}|\kappa_i|.
\end{equation}
Consequently, if $|\kappa_i|\le\eps_0 A^*_i$ and $\sArea_{\E^2}(\bar F_i)\ge c_A A^*_i$ for all $i\in V$ with $\eps_0\le\min\bigl(\frac{0.01}{A^*_{\max}},\frac{c_A}{4.5R_{\mathrm{dev}}^2}\bigr)$ and $A^*(V)\le A^*_{\max}$, then every contractible simple closed cycle $\gamma$ in $\mathcal{T}^*$ satisfies
\begin{equation}\label{eq:caseB-iso}
L_{\bar\ell}(\gamma) \ge c_B\sqrt{A^*(U_\gamma)}, \qquad c_B := \min\!\left(\frac{1}{\sqrt{A^*_{\max}}},\ \sqrt{\pi c_A}\right).
\end{equation}
\end{proposition}

\begin{proof}
Let $S:=\{q_i\in U_\gamma:\kappa_i\ne 0\}=\{q_1,\dots,q_N\}$, ordered by non-decreasing distance $\dist_{D_\gamma}(q_r,\partial D_\gamma)$. Inductively connect $q_r$ by a shortest geodesic in $D_\gamma$ to $\partial D_\gamma$, stopping at its first hit on $\partial D_\gamma\cup\bigcup_{s<r}P_F(q_s)$. By the triangle inequality and Lemma~\ref{lem:inradius}, since $\omega^+(D_\gamma)\le K<0.01$, each tail-merged path $P_F(q_r)$ has length $\dist_{D_\gamma}(q_r,\partial D_\gamma)\le C_{\mathrm{rad}}$. This produces a crossing-free shortest-path forest $F\subset D_\gamma$ in which every point $x\in F$ connects along $F$ to $\partial D_\gamma$ in length at most $C_{\mathrm{rad}}$, and $\Omega_{\slit}:=(D_\gamma\setminus F)^-$ is a simply connected flat Euclidean polygon admitting a global orientation-preserving local isometry $\dev_F\colon\Omega_{\slit}\to\R^2$.

Define $T_1,\dots,T_p$ to be the closures of the connected components of $F\setminus\partial D_\gamma$, without merging trees that meet only at a boundary vertex $q_k\in\partial D_\gamma$. Order $T_1,\dots,T_p$ cyclically counterclockwise along $\partial D_\gamma$, and angularly inside $D_\gamma$ around any shared boundary vertex. Then $T_1,\dots,T_p$ partition $S$, and each $T_m$ is a rooted geodesic tree meeting $\partial D_\gamma$ at a single root $r_m\in\partial D_\gamma$ with a unique root stub entering $\Int(D_\gamma)$.

\emph{Step 1.} Choose $\delta>0$ smaller than the distance from $\partial D_\gamma$ to all interior vertices, branch points, and non-root segments of $F$, so that $F\cap(N_\delta(\partial D_\gamma)\setminus\partial D_\gamma)$ consists only of the $p$ pairwise disjoint root stubs of $T_1,\dots,T_p$. Let $\triangle_0,\dots,\triangle_{M-1}$ be the counterclockwise cyclic order of the boundary triangles $F_1\cup F_2$ along $\gamma$. Each $\triangle_s\in F_1\cup F_2$ meets $N_\delta(\partial D_\gamma)\setminus F$ in one or more connected collar sectors $\sigma$ separated by any root stubs entering $\triangle_s$; denote by $\dev_\sigma\colon\R^2_{\triangle_s}\to\R^2$ the unique Euclidean isometry extending $\dev_F|_\sigma$. Fix an initial sector $\sigma_0$ of $\triangle_0$, normalize $\dev_{\sigma_0}(\bar v_{\triangle_0})=0$, and set
\[
R_{\max} := \max\!\left(\max_{x\in\Omega_{\slit}}|\dev_F(x)|,\ \max_{\sigma}|\dev_\sigma(\bar v_{\triangle(\sigma)})|\right) < \infty.
\]

Every $x\in\Omega_{\slit}$ has a shortest geodesic $\beta_x$ in $D_\gamma$ to $\partial D_\gamma$ of length at most $C_{\mathrm{rad}}$. Following $\beta_x$ to its first hit $z\in F\cup\partial D_\gamma$ and then along $P_F(z)$ to $\partial D_\gamma$ stays inside $\Omega_{\slit}$ with total length at most $2C_{\mathrm{rad}}$. Hence $|\dev_F(x)-\dev_F(y_x)|\le 2C_{\mathrm{rad}}$ for some $y_x\in\partial D_\gamma$. The point $y_x$ lies on the boundary edge of an $F_1$-triangle $\triangle_y$ adjacent to a collar sector $\sigma_y$, so $\dev_F(y_x)=\dev_{\sigma_y}(y_x)$, and~\eqref{eq:power-center-dist} gives $|\dev_F(y_x)-\dev_{\sigma_y}(\bar v_{\triangle_y})|<1$.

Walk counterclockwise along the collar $N_\delta(\partial D_\gamma)$ from $\sigma_0$ to any collar sector $\sigma$. Crossing a shared primal edge between adjacent sectors of $\triangle_s$ and $\triangle_{s+1}$ with no intervening root preserves the developing isometry and shifts $\bar v_\triangle$ by $\bar\ell_{e_s}$; crossing the root stub of $T_m$ applies the tree holonomy $T_{T_m}\in\Isom^+(\R^2)$, a composition of planar rotations $R(\hat q_a,\kappa_a)$ around the developed cone points $\hat q_a\in\dev_F(\Omega_{\slit})\subset\overline{B}(0,R_{\max})$ of $T_m$. For any composition $T=R(\hat q_k,\kappa_k)\circ\dots\circ R(\hat q_1,\kappa_1)$ with $\sum_{a=1}^k|\kappa_a|\le K$ and any $z_0\in\overline{B}(0,R_{\max})$, the iterates $z_a:=R(\hat q_a,\kappa_a)(z_{a-1})$ satisfy $|z_a-z_{a-1}|=2|\sin(\kappa_a/2)|\,|z_{a-1}-\hat q_a|\le|\kappa_a|(|z_{a-1}|+R_{\max})$, so $|z_a|+R_{\max}\le(1+|\kappa_a|)(|z_{a-1}|+R_{\max})\le e^K(|z_0|+R_{\max})\le 2e^K R_{\max}$ and therefore
\begin{equation}\label{eq:rot-disp}
|T(z_0)-z_0| \le \sum_{a=1}^k |z_a-z_{a-1}| \le 2e^K R_{\max}\sum_{a=1}^k|\kappa_a|.
\end{equation}
Because each root stub $T_1,\dots,T_p$ is crossed at most once along the walk from $\sigma_0$ to $\sigma$ and $T_1,\dots,T_p$ partition $S$, we obtain $|\dev_\sigma(\bar v_{\triangle(\sigma)})|\le L_{\bar\ell}(\gamma)+2e^K K R_{\max}<1+2e^K K R_{\max}$. Together with $|\dev_F(x)|\le 2C_{\mathrm{rad}}+1+\max_\sigma|\dev_\sigma(\bar v_{\triangle(\sigma)})|$, this implies $R_{\max}\le(2+2C_{\mathrm{rad}})+2e^K K R_{\max}$. Since $K<0.01$ implies $2e^K K<0.021$, rearranging gives
\begin{equation}\label{eq:R-dev}
R_{\max} \le \frac{2+2C_{\mathrm{rad}}}{1-0.021} < 3+3C_{\mathrm{rad}} = R_{\mathrm{dev}}.
\end{equation}

\emph{Step 2.} Set $\alpha_0:=\frac{1}{2}(x\,dy-y\,dx)$ on $\R^2$. For each $\triangle\in\mathcal{K}_\gamma$, let $P_\triangle$ denote the union of the kites $\mathrm{kite}_v(\triangle)$ over $v\in\triangle\cap U_\gamma$ and let $\mathcal{A}_\triangle$ be the sum of their signed areas, so $\mathcal{A}_\triangle=\Area_{\E^2}(\triangle)$ for $\triangle\in F_3$ and
\[
\sum_{i\in U_\gamma}\sArea_{\E^2}(\bar F_i) = \Area_{\E^2}(D_\gamma) - \sum_{\triangle\in F_1\cup F_2}\bigl(\Area_{\E^2}(\triangle)-\mathcal{A}_\triangle\bigr).
\]
By Green's theorem on $\Omega_{\slit}$, $\Area_{\E^2}(D_\gamma)=\oint_{\dev_F(\partial\Omega_{\slit})}\alpha_0$. For each boundary triangle $\triangle_s\in F_1\cup F_2$, the signed polygonal region $\triangle_s\setminus P_{\triangle_s}$ has counterclockwise boundary $[q_j,q_k]+[q_k,m_{ki}]+[m_{ki},\bar v_{\triangle_s}]+[\bar v_{\triangle_s},m_{ij}]+[m_{ij},q_j]$ when $\triangle_s\in F_1$, or $[q_k,m_{ki}]+[m_{ki},\bar v_{\triangle_s}]+[\bar v_{\triangle_s},m_{jk}]+[m_{jk},q_k]$ when $\triangle_s\in F_2$. Subdivide $\triangle_s\setminus P_{\triangle_s}$ algebraically along the straight rays $[\bar v_{\triangle_s},r_m]$ for every root stub $T_m$ entering $\Int(\triangle_s)$ at either an interior point $r_m\in(q_j,q_k)$ or a boundary vertex $r_m=q_k$. If $k_s\ge 0$ stubs enter $\Int(\triangle_s)$, this decomposes $\triangle_s\setminus P_{\triangle_s}$ into $k_s+1$ algebraic pieces $K_{s,0},\dots,K_{s,k_s}$ matching the consecutive collar sectors $\sigma_{s,0},\dots,\sigma_{s,k_s}$ of $\triangle_s$; two stubs arriving at the same boundary vertex $q_k$ inside $\triangle_s$ enclose the cancelling stub pair $[q_k,\bar v_{\triangle_s}]+[\bar v_{\triangle_s},q_k]$ of area $0$, evaluated under the intermediate sector's isometry.

Evaluate
\[
-\bigl(\Area_{\E^2}(\triangle_s)-\mathcal{A}_{\triangle_s}\bigr) = \sum_{a=0}^{k_s}\oint_{-\dev_{\sigma_{s,a}}(\partial K_{s,a})}\alpha_0
\]
and add the result to $\oint_{\dev_F(\partial\Omega_{\slit})}\alpha_0$. Every subsegment of every boundary edge $[q_j,q_k]\subset\partial D_\gamma$ cancels between $\dev_F(\partial D_\gamma)$ and $-\dev_{\sigma_{s,a}}(\partial K_{s,a})$. Across every shared crossing edge $[q_k,q_i]$ between $\triangle_s$ and $\triangle_{s+1}$ with no root arriving along $[q_k,q_i]$, the segment $[q_k,m_{ki}]$ cancels and $-\dev_\sigma([m_{ki},\bar v_{\triangle_s}]+[\bar v_{\triangle_{s+1}},m_{ki}])=+\dev_\sigma([\bar v_{\triangle_s},\bar v_{\triangle_{s+1}}])$ merges into the counterclockwise developed dual edge of $\gamma$. At each root stub $T_m$ entering $\Int(\triangle_s)$ between sectors $\sigma_m^-$ and $\sigma_m^+$, the unmatched rays extend $T_m$ by the single segment $[r_m,\bar v_{\triangle_s}]$ to $w_{0,m}:=\bar v_{\triangle_s}$, with developed endpoints $w_{0,m}^+:=\dev_{\sigma_m^-}(\bar v_{\triangle_s})$ and $w_{0,m}^-:=\dev_{\sigma_m^+}(\bar v_{\triangle_s})=T_{T_m}(w_{0,m}^+)$. At each root stub $T_m$ arriving along a shared crossing edge $[q_k,q_i]$ between the last sector $\sigma_m^-$ of $\triangle_s$ and the first sector $\sigma_m^+$ of $\triangle_{s+1}$, rewriting $\dev_{\sigma_m^+}([m_{ki},\bar v_{\triangle_{s+1}}])=\dev_{\sigma_m^+}([m_{ki},\bar v_{\triangle_s}])+\dev_{\sigma_m^+}([\bar v_{\triangle_s},\bar v_{\triangle_{s+1}}])$ supplies the dual edge $+\dev_{\sigma_m^+}([\bar v_{\triangle_s},\bar v_{\triangle_{s+1}}])$ of $\gamma$ and extends $T_m$ by the two-segment stub $[q_k\to m_{ki}\to\bar v_{\triangle_s}]$ to $w_{0,m}:=\bar v_{\triangle_s}$ with endpoints $w_{0,m}^+:=\dev_{\sigma_m^-}(\bar v_{\triangle_s})$ and $w_{0,m}^-:=\dev_{\sigma_m^+}(\bar v_{\triangle_s})=T_{T_m}(w_{0,m}^+)$.

By definition of $R_{\max}$, every $w_{0,m}^+$ belongs to $\overline{B}(0,R_{\max})\subset\overline{B}(0,R_{\mathrm{dev}})$, and by~\eqref{eq:rot-disp} and~\eqref{eq:R-dev} its image $w_{0,m}^-=T_{T_m}(w_{0,m}^+)$ satisfies $|w_{0,m}^-|\le(1+2e^K K)R_{\max}\le(1+0.021)\frac{2+2C_{\mathrm{rad}}}{1-0.021}<R_{\mathrm{dev}}$, so $w_{0,m}^-\in\overline{B}(0,R_{\mathrm{dev}})$. Inserting opposite closing chords $[w_{0,m}^+,w_{0,m}^-]$ and $[w_{0,m}^-,w_{0,m}^+]$ at every $m=1,\dots,p$ yields the algebraic identity
\begin{equation}\label{eq:green-decomp}
\sum_{i\in U_\gamma}\sArea_{\E^2}(\bar F_i) = \sArea_{\E^2}(\widehat\gamma) + \sum_{m=1}^p \oint_{C(T_m)}\alpha_0,
\end{equation}
where $\widehat\gamma:=\dev(\gamma)\cup\bigcup_{m=1}^p[w_{0,m}^+,w_{0,m}^-]$ is a closed planar polygonal curve of length $L(\widehat\gamma)=L_{\bar\ell}(\gamma)+\sum_{m=1}^p|w_{0,m}^--w_{0,m}^+|$, and each $C(T_m):=\slit(T_m)\cup[w_{0,m}^-,w_{0,m}^+]$ is the closed planar loop formed by walking around the developed slit of the single rooted tree $T_m$ from $w_{0,m}^+$ to $w_{0,m}^-$ and closing by $[w_{0,m}^-,w_{0,m}^+]$.

\emph{Step 3.} Consider a single rooted tree $T=T_m$ containing $k$ cone points $q_1,\dots,q_k\in S$ with curvatures $\kappa_1,\dots,\kappa_k$ satisfying $\sum_{r=1}^k|\kappa_r|\le K<0.01$, and root $w_0^+\in\overline{B}(0,R_{\max})\subset\overline{B}(0,R_{\mathrm{dev}})$. We prove by induction on $k$ that
\begin{equation}\label{eq:tree-peel}
\left|\oint_{C(T)}\alpha_0\right| \le 2.2\,R_{\mathrm{dev}}^2\sum_{r=1}^k|\kappa_r|.
\end{equation}
When $k=0$, $\slit(T)$ retraces itself with $w_0^-=w_0^+$, so $\oint_{C(T)}\alpha_0=0$. For $k\ge 1$, index $q_1,\dots,q_k$ in order of first visit during the depth-first boundary walk $\slit(T)$, so $q_k$ is the last cone point entered for the first time and has no cone-point descendants. Let $y$ be the parent of $q_k$ in $T$, and let $\sigma_k$ be the developed path from $y^+$ to $q_k^{\dev}$ when $q_k$ is entered. Because every cone point whose subtree finishes before $q_k$ is entered was first visited prior to $q_k$, peeling leaves in reverse first-visit order leaves every remaining cone point $q_r^{\dev}$ ($1\le r\le k$) at its original developed position in $\dev_F(\Omega_{\slit})\subset\overline{B}(0,R_{\max})\subset\overline{B}(0,R_{\mathrm{dev}})$. Let $T':=T\setminus\{q_k\}$ be the tree obtained by removing the leaf branch $\sigma_k$, with boundary walk $\slit(T')$ ending at $a:=(w_0^-)'$, and let $\beta$ be the portion of $\slit(T')$ from $y^+$ to $a$.

Along the return path from $y^+$ to the root in $T$, every ancestor cone point $q_r$ ($r<k$) has its return-visit rotation center $c_r$ in $T'$ rigidly rotated by $R_k:=R(q_k^{\dev},\kappa_k)$ relative to $T'$. By the conjugation identity in $\Isom^+(\R^2)$,
\[
R\bigl(R_k(c_r),\kappa_r\bigr)\circ R_k = R_k\circ R(c_r,\kappa_r),
\]
the portion of $\slit(T)$ after leaving $y^-=R_k(y^+)$ equals the rigid image $R_k(\beta)$, ending at $w_0^-=R_k(a)$. Moreover, because peeling $q_k$ gives $T_T=R_k\circ T_{T'}$, iterating this relation inductively over the first $k-1$ cone points gives $T_{T'}=R(q_{k-1}^{\dev},\kappa_{k-1})\circ\dots\circ R(q_1^{\dev},\kappa_1)$, where every rotation center $q_r^{\dev}$ stays at its original first-visit position in $\overline{B}(0,R_{\max})$. In the difference of closed $1$-chains $C(T)-C(T')$, the prefix from $w_0^+$ to $y^+$ cancels and leaves
\begin{align*}
C(T)-C(T') &= \underbrace{\bigl(\sigma_k-R_k(\sigma_k)+[R_k(y^+),y^+]\bigr)}_{L_k} \\
&\quad + \underbrace{\bigl([y^+,R_k(y^+)]+R_k(\beta)+[R_k(a),a]-\beta\bigr)}_{B_k} + \partial\triangle\bigl(w_0^+,a,R_k(a)\bigr).
\end{align*}
Since $L_k$ and $B_k$ are closed curves, shifting the origin of $\alpha_0$ to $q_k^{\dev}$ preserves both integrals. Relative to $q_k^{\dev}$, $R_k$ is a pure rotation about the origin, so $R_k^*\alpha_0^{(q_k)}=\alpha_0^{(q_k)}$. Consequently, $\sigma_k$ cancels $-R_k(\sigma_k)$ in $L_k$, $\beta$ cancels $R_k(\beta)$ in $B_k$, and $[R_k(y^+),y^+]$ cancels $[y^+,R_k(y^+)]$ between $L_k$ and $B_k$. We are left with
\begin{equation}\label{eq:leaf-peel-id}
\oint_{C(T)}\alpha_0 - \oint_{C(T')}\alpha_0 = -\frac{1}{2}|a-q_k^{\dev}|^2\sin\kappa_k + \sArea_{\E^2}\!\Bigl(\triangle\bigl(w_0^+,a,R_k(a)\bigr)\Bigr).
\end{equation}
Because all rotation centers of $T_{T'}$ lie in $\overline{B}(0,R_{\max})$ and $w_0^+\in\overline{B}(0,R_{\max})$, applying~\eqref{eq:rot-disp} to $a=T_{T'}(w_0^+)$ gives $|a-w_0^+|\le 2e^K K R_{\max}<0.03R_{\mathrm{dev}}$. Together with $|q_k^{\dev}|\le R_{\mathrm{dev}}$ and $|w_0^+|\le R_{\mathrm{dev}}$, we obtain $|a-q_k^{\dev}|\le 2.03R_{\mathrm{dev}}$ and $|\sArea_{\E^2}(\triangle(w_0^+,a,R_k(a)))|\le\frac{1}{2}|a-w_0^+|\,|a-q_k^{\dev}|\,|\kappa_k|$. Therefore
\[
\left|\oint_{C(T)}\alpha_0 - \oint_{C(T')}\alpha_0\right| \le \left(\frac{2.03^2}{2}+\frac{0.03\cdot 2.03}{2}\right)R_{\mathrm{dev}}^2|\kappa_k| < 2.2\,R_{\mathrm{dev}}^2|\kappa_k|.
\]
Summing over all $k$ peeled leaves establishes~\eqref{eq:tree-peel}.

\emph{Step 4.} Parameterizing any closed rectifiable planar curve $\widehat\gamma$ of length $L$ at constant speed $L/(2\pi)$ on $[0,2\pi]$ as $z(t)=\sum_{n\in\Z}c_n e^{int}$ gives $L^2=4\pi^2\sum n^2|c_n|^2$ and $|\sArea_{\E^2}(\widehat\gamma)|=|\pi\sum n|c_n|^2|\le\pi\sum n^2|c_n|^2=L^2/(4\pi)$. By~\eqref{eq:rot-disp}, $L(\widehat\gamma)\le L_{\bar\ell}(\gamma)+2e^K R_{\mathrm{dev}}\sum_{i\in U_\gamma}|\kappa_i|$; applying $(a+b)^2\le 2a^2+2b^2$ then yields
\[
|\sArea_{\E^2}(\widehat\gamma)| \le \frac{1}{2\pi}\,L_{\bar\ell}(\gamma)^2 + \frac{2e^{2K}R_{\mathrm{dev}}^2}{\pi}\left(\sum_{i\in U_\gamma}|\kappa_i|\right)^2.
\]
Substituting this bound and~\eqref{eq:tree-peel} into~\eqref{eq:green-decomp} proves~\eqref{eq:slit-area-bound}.

Finally, under the stated hypotheses on $|\kappa_i|$ and $\sArea_{\E^2}(\bar F_i)$, if $L_{\bar\ell}(\gamma)\ge 1$ then $L_{\bar\ell}(\gamma)\ge\frac{1}{\sqrt{A^*_{\max}}}\sqrt{A^*(U_\gamma)}$ immediately. If $L_{\bar\ell}(\gamma)<1$, then $K=\sum_{i\in U_\gamma}|\kappa_i|\le\eps_0 A^*(U_\gamma)<\eps_0 A^*_{\max}\le 0.01$, because $F_1\ne\emptyset$ implies $U_\gamma\subsetneq V$ and $d'\in D_{sc}(V)$ implies $A^*(U_\gamma)<A^*(V)\le A^*_{\max}$. Substituting $\sum_{U_\gamma}\sArea_{\E^2}(\bar F_i)\ge c_A A^*(U_\gamma)$ and $\sum_{U_\gamma}|\kappa_i|\le\eps_0 A^*(U_\gamma)$ into~\eqref{eq:slit-area-bound} with $(2.2+\frac{2e^{0.02}}{\pi}\cdot 0.01)R_{\mathrm{dev}}^2\eps_0<2.21R_{\mathrm{dev}}^2\eps_0\le\frac{1}{2}c_A$, we obtain $\frac{1}{2\pi}L_{\bar\ell}(\gamma)^2\ge\frac{1}{2}c_A A^*(U_\gamma)$. Hence $L_{\bar\ell}(\gamma)\ge\sqrt{\pi c_A A^*(U_\gamma)}$, which proves~\eqref{eq:caseB-iso}.
\end{proof}

\subsection{Essential dual cycles}\label{sec:iso-essential}

\begin{proposition}\label{prop:caseA}
Fix a general $\CAT(1)$ metric $(T^2,d)$ with $\sysc(d)>2\pi$, a constant $C_2>0$, and a net radius $r_1\in(0,\pi/2)$. Then there exist constants $\eps_*>0$, $\delta_*>0$, and $c_{\mathrm{ess}}>0$ depending only on $(T^2,d,C_2,r_1)$ such that for every finite $V\subset T^2$, every $d'\in D_{sc}(V)$ with $\|d'-d\|_\infty<\delta_*$, $\Area(T^2,d')\le 2\Area(T^2,d)$, and $V$ an $r_1$-net in $(T^2,d')$, every $h\in\mathcal{H}(d')$ with $0=\min_V h\le\max_V h\le C_2$ and $\sum_{i\in V}|\kappa_i(h)|<\eps_*$, and every essential simple closed cycle $\gamma$ in $\mathcal{T}^*$ for any compatible triangulation $\mathcal{T}$ of $(d',h)$,
\begin{equation}\label{eq:caseA-iso}
L_{\bar\ell}(\gamma) := \sum_{e\in\gamma} \bar\ell_e \ge c_{\mathrm{ess}}.
\end{equation}
\end{proposition}

\begin{proof}
Suppose for contradiction that there exists a sequence $(V_n,d_n,h_n,\mathcal{T}_n,\gamma_n)$ satisfying the hypotheses with $\|d_n-d\|_\infty\to 0$, $\Area(T^2,d_n)\le 2\Area(T^2,d)$, $0=\min_{V_n}h_n\le\max_{V_n}h_n\le C_2$, $2s_n:=\sum_{i\in V_n}|\kappa_i(h_n)|\to 0$, and essential simple closed cycles $\gamma_n$ in $\mathcal{T}_n^*$ with $L_{\bar\ell}(\gamma_n)=\eps_n\to 0$.

\emph{Step 1.} Pull the flat link metric $d_{\bar S_n}$ back to the fixed torus $T^2$ via $\Psi_{\mathrm{link},n}$ by setting $\bar d_n(x,y):=d_{\bar S_n}(\Psi_{\mathrm{link},n}(x),\Psi_{\mathrm{link},n}(y))$. Put $M_u:=e^{C_2}/\cos r_1$. By Proposition~\ref{prop:power}(5), $M_u^{-1}d_n\le\bar d_n\le\sqrt{1+M_u^2}\,d_n$ and $\Area_{\E^2}(\bar S_n)\le 2\sqrt{2}\,M_u\Area(T^2,d)$ uniformly in $n$. Because $d_n\to d$ uniformly on $T^2\times T^2$, the sequence $\{\bar d_n\}$ is uniformly bounded and equicontinuous on $T^2\times T^2$. Passing to a subsequence by Arzel\`a--Ascoli, $\bar d_n\to\bar d_\infty$ uniformly on $T^2\times T^2$, where $\bar d_\infty$ is a length metric satisfying $M_u^{-1}d\le\bar d_\infty\le\sqrt{1+M_u^2}\,d$ and thus $\sysess(T^2,\bar d_\infty)\ge\sysess(T^2,d)/M_u=:s_0>0$.

The total absolute curvature $|\omega_{\bar d_n}|(T^2)=2s_n\to 0$ is uniformly bounded, and positive curvature does not concentrate since $\omega^+_{\bar d_n}(T^2)=s_n\to 0<2\pi$. By Alexandrov--Zalgaller's weak curvature convergence theorem~\cite[Ch.~VII, Theorem~7]{AZ67}, \cite[Theorem~8.1.9]{Res93}, $(T^2,\bar d_\infty)$ is a $2$-manifold of bounded curvature with $\omega_{\bar d_\infty}=\lim_{n\to\infty}\omega_{\bar d_n}=0$. Hence $(T^2,\bar d_\infty)$ is locally Euclidean~\cite[Ch.~II and Ch.~VII]{AZ67}, \cite[Theorem~8.1.1]{Res93}, and therefore isometric to a smooth flat torus $\R^2/\Lambda_\infty$ with $\min_{\lambda\in\Lambda_\infty\setminus\{0\}}|\lambda|\ge s_0>0$.

Identify the universal cover $(\widetilde{T^2},\tilde{\bar d}_\infty)$ with $(\R^2,|\cdot|_{\R^2})$ so that deck transformations act as translations by $\Lambda_\infty$, and fix a compact fundamental domain $\mathcal{F}_0\subset\R^2$. For large $n$, $\sysess(T^2,\bar d_n)\ge s_0/2$, so the covering projection $\R^2\to T^2$ is an isometry on every ball of radius $s_0/10$ for both $\tilde{\bar d}_n$ and $|\cdot|_{\R^2}$. Subdividing Euclidean segments $[x,y]$ for the upper bound and minimizing $\tilde{\bar d}_n$-geodesics for the lower bound into subsegments of length at most $s_0/10$, we get
\begin{equation}\label{eq:lift-unif}
\tilde{\bar d}_n(x,y) \xrightarrow{n\to\infty} |x-y|_{\R^2} \qquad \text{uniformly on compact subsets of } \R^2\times\R^2.
\end{equation}

\emph{Step 2.} Realize $\gamma_n$ as an embedded essential simple closed polygonal curve $\Gamma_n\subset\bar S_n$ by joining the barycenter $c_j\in\Int(\triangle_j)$ of each triangle $\triangle_j$ along $\gamma_n$ to the midpoint $m_j\in\Int(e_j)$ of the shared crossing edge $e_j$ and then to $c_{j+1}$. By~\eqref{eq:power-center-dist} and convexity of $\triangle_j$, every point of $\triangle_j$ lies within Euclidean distance less than $1$ of $\bar v_{\triangle_j}$. Lift $\Gamma_n$ to a properly embedded simple polygonal line $\widetilde\Gamma_n\subset\R^2$ invariant under a primitive deck translation $T_{\gamma_n}(z)=z+\lambda_n$ with $\lambda_n\in\Lambda_\infty\setminus\{0\}$ and $|\lambda_n|\ge s_0$. Set $u_n:=\lambda_n/|\lambda_n|\in S^1$ and $u_{n,\perp}:=R_{\pi/2}(u_n)$. Because $z\mapsto z\cdot u_{n,\perp}$ is $T_{\gamma_n}$-invariant and $\widetilde\Gamma_n/\langle T_{\gamma_n}\rangle$ is compact, it attains its global maximum on $\widetilde\Gamma_n$ at some point $a_n\in\widetilde\Gamma_n$; translating by $\Lambda_\infty$, normalize $a_n\in\mathcal{F}_0$. Introduce orthonormal coordinates $(X,Y)$ on $\R^2$ centered at $a_n=(0,0)$ with $+X$ along $u_n$ and $+Y$ along $u_{n,\perp}$, so that
\[
\widetilde\Gamma_n \subset \{Y\le 0\}, \qquad a_n=(0,0)\in\widetilde\Gamma_n, \qquad T_{\gamma_n}(X,Y)=(X+|\lambda_n|,Y).
\]

\emph{Step 3.} Fix the box corners $P_{TL}=(-30,2)$, $P_{TR}=(30,2)$, $P_{BR}=(30,-30)$, and $P_{BL}=(-30,-30)$ in $(X,Y)$ coordinates, and join consecutive corners by $\tilde{\bar d}_n$-minimizing geodesics $S_{\mathrm{top},n}$, $S_{\mathrm{right},n}$, $S_{\mathrm{bot},n}$, and $S_{\mathrm{left},n}$. By~\eqref{eq:lift-unif}, every point $z$ on a $\tilde{\bar d}_n$-minimizing geodesic $[P,Q]_n$ satisfies $|z-P|+|z-Q|=|P-Q|+o(1)$, so these four geodesics converge uniformly to the Euclidean edges of $R_{\mathrm{box}}:=[-30,30]\times[-30,2]$. Trim each corner by taking the first intersection of the incoming side with the outgoing side: let $P'_{TR}$ be the first point along $S_{\mathrm{top},n}$ (traversed from $P_{TL}$ to $P_{TR}$) lying on $S_{\mathrm{right},n}$, and define $P'_{BR},P'_{BL},P'_{TL}$ analogously. For large $n$, each trimmed vertex lies within $0.1$ of the corresponding corner, consecutive trimmed sides meet only at their shared endpoint, and opposite sides are disjoint. Thus the trimmed cycle $\partial H_n$ bounds a compact flat cone disk $H_n\subset[-31,31]\times[-31,3]$ whose top side $S_{\mathrm{top},n}\subset\{Y>1.9\}$ is disjoint from $\widetilde\Gamma_n\subset\{Y\le 0\}$.

Put $K_0:=\lceil 32/s_0\rceil$, which is independent of $n$ and $|\lambda_n|$. Since $T_{\gamma_n}^{K_0}(a_n)=(K_0|\lambda_n|,0)$ has $X\ge 32>31$, walking forward along $\widetilde\Gamma_n$ from $a_n\in\Int(H_n)$ must first exit $H_n$ at some point $b_n\in\partial H_n\setminus S_{\mathrm{top},n}$ within at most $K_0$ periods of $\gamma_n$. Let $A_n\subset\widetilde\Gamma_n$ be this simple subarc from $a_n$ to $b_n$; then $\Int(A_n)\subset\Int(H_n)$, $L_{\bar\ell}(A_n)\le K_0\eps_n\to 0$, and $|b_n-a_n|\ge 29.9$.

Because $S_{\mathrm{top},n}$ runs continuously from $X(P'_{TL})\approx -30$ to $X(P'_{TR})\approx +30$, the intermediate value theorem gives a point $p_n^{\mathrm{target}}\in S_{\mathrm{top},n}$ with $X(p_n^{\mathrm{target}})=0$ and $|p_n^{\mathrm{target}}-(0,2)|=o(1)$. Let $\sigma_{\mathrm{top},n}$ be a $\tilde{\bar d}_n$-minimizing geodesic from $a_n=(0,0)$ to $p_n^{\mathrm{target}}$. By~\eqref{eq:lift-unif}, $\sigma_{\mathrm{top},n}$ converges uniformly to the vertical segment $[(0,0),(0,2)]$, so for large $n$ every point of $\sigma_{\mathrm{top},n}\cap\{Y\le 0\}$ lies in $B_{\R^2}(0,0.2)$, and $\sigma_{\mathrm{top},n}\cap S_{\mathrm{top},n}$ is nonempty since it contains $p_n^{\mathrm{target}}$. Let $a'_n$ be the last intersection point of $\sigma_{\mathrm{top},n}$ with $A_n$ moving from $a_n$ toward $p_n^{\mathrm{target}}$, and let $p_n$ be the first hit of $\sigma_{\mathrm{top},n}$ on $S_{\mathrm{top},n}$ after $a'_n$. Then $|a'_n|<0.2$, $|p_n-(0,2)|<0.2$, the subarc $\sigma'_n\subset\sigma_{\mathrm{top},n}$ from $a'_n$ to $p_n$ meets $A_n$ only at $a'_n$, and the subarc $A'_n\subset A_n$ from $a'_n$ to $b_n$ satisfies $L_{\bar\ell}(A'_n)\le K_0\eps_n\to 0$ and $|b_n-a'_n|\ge 29.7$.

The simple chord $\sigma'_n\cup A'_n$ joins $p_n\in S_{\mathrm{top},n}$ to $b_n\in\partial H_n\setminus S_{\mathrm{top},n}$ inside $H_n$ and splits $H_n$ into two Jordan disks. Let $D_n\subset H_n$ be the disk bounded by $A'_n$ and $\beta_n:=\sigma'_n\cup\alpha_n$, where $\alpha_n\subset\partial H_n$ is the clockwise boundary arc from $p_n$ through $P'_{TR}$ (and possibly $P'_{BR},P'_{BL}$) to $b_n$. Covering $[-31,31]\times[-31,3]$ by a fixed finite number $N_H$ of $\Lambda_\infty$-translates of $\mathcal{F}_0$ gives uniform bounds
\begin{equation}\label{eq:box-bounds}
\Area_{\tilde{\bar S}_n}(H_n) \le N_H\cdot 2\sqrt{2}\,M_u\Area(T^2,d) =: C_H, \qquad K_n := \sum_{q\in\overline{H_n}}|\kappa_q| \le 2N_H s_n \xrightarrow{n\to\infty} 0.
\end{equation}

\emph{Step 4.} For large $n$, $K_n<0.01$. Slit the compact flat cone disk $D_n$ along a crossing-free shortest-path forest $F_n$ from $S_n:=\{q\in\Int(D_n):\kappa_q\ne 0\}$ to $\partial D_n$, and decompose $F_n\setminus\partial D_n$ into its component trees $T_1,\dots,T_p$ as in Proposition~\ref{prop:caseB}. By Lemma~\ref{lem:inradius}, every $q\in S_n$ satisfies $\dist_{D_n}(q,\partial D_n)\le\sqrt{C_H/3}=:C_{\mathrm{rad},H}$, and the developing map $\dev_n\colon(D_n\setminus F_n)^-\to\R^2$ of the slit disk, which is single-valued, is a local isometry, normalized by $\dev_n(a'_n)=0$ at the initial collar sector along $\beta_n$.

Set $R_{\max,n}$ to be the maximum of $\max_{x\in(D_n\setminus F_n)^-}|\dev_n(x)|$ and $\max_\sigma|\dev_\sigma(\bar v_{\triangle(\sigma)})|$ over all collar sectors $\sigma$ of triangles meeting $A'_n$. Every $x\in(D_n\setminus F_n)^-$ connects inside $(D_n\setminus F_n)^-$ in length at most $2C_{\mathrm{rad},H}$ to a boundary point $y_x\in\partial D_n=A'_n\cup\beta_n$. Walking along $\beta_n$ inside $N_\delta(\partial D_n)$ traverses length at most $\Length(\beta_n)<253$ and crosses each root on $\beta_n$ at most once, moving by at most $2e^{K_n}K_n R_{\max,n}$ by~\eqref{eq:rot-disp}. Walking along $A'_n$ inside $N_\delta(\partial D_n)$ stays within Euclidean distance less than $1$ of $\bar v_{\triangle(\sigma)}$ at every point and steps by $\bar\ell_{e_s}$ with sum at most $K_0\eps_n$, crossing each root on $A'_n$ at most once. By the same bootstrap as~\eqref{eq:R-dev}, we obtain $R_{\max,n}\le 2C_{\mathrm{rad},H}+260=:R_0$ uniformly for large $n$.

Comparing the displacement of $\dev_n$ along the two banks $A'_n$ and $\beta_n$ of $\partial D_n$, we traverse the $A'_n$-bank inside $N_\delta(\partial D_n)$ from $a'_n$ to $b_n$, crossing each root on $A'_n$ at most once to obtain $|\dev_n|_{A'_n}(b_n)-\dev_n|_{A'_n}(a'_n)|\le 2+K_0\eps_n+2e^{K_n}K_n R_0$. At the endpoints $a'_n$ and $b_n$, the two banks $A'_n$ and $\beta_n$ agree up to the holonomy of any roots landing at $a'_n$ or $b_n$, and traversing all of $\partial D_n=A'_n\cup(-\beta_n)$ crosses each root of $F_n$ at most once, so $|\dev_n|_{\beta_n}(b_n)-\dev_n|_{A'_n}(b_n)|+|\dev_n|_{\beta_n}(a'_n)-\dev_n|_{A'_n}(a'_n)|\le 2e^{K_n}K_n R_0$. Letting $n\to\infty$ gives
\begin{equation}\label{eq:dev-upper}
\limsup_{n\to\infty}\bigl|\dev_n|_{\beta_n}(b_n)-\dev_n|_{\beta_n}(a'_n)\bigr| \le 2.
\end{equation}

For a lower bound along $\beta_n$, the arc $\beta_n$ concatenates $r\le 5$ minimizing $\tilde{\bar d}_n$-geodesic segments $g_1,\dots,g_r$ joining vertices $z_0=a'_n$, $z_1=p_n$, $z_2=P'_{TR}$, \dots, $z_r=b_n$. If $|z_r-z_{r-1}|<1$, replace $z_r$ by $z_{r-1}$; this changes $|\dev_n|_{\beta_n}(z_r)-\dev_n|_{\beta_n}(z_0)|$ and $|z_r-z_0|$ by at most $1+o(1)$, so $|z_r-z_0|\ge 28.7$ with every segment of length at least $1$. Along each minimizing geodesic $g_j$, any interior cone point $q\in g_j$ has $\kappa_q<0$ and bends $g_j$ by at most $|\kappa_q|$; across any root of $F_n$ landing on $g_j$, $\dev_n|_{\beta_n}$ jumps in position by at most $2e^{K_n}R_0\sum_{T_m}|\kappa_a|$ and rotates tangents by at most $\sum_{T_m}|\kappa_a|$. Thus the total position jump and tangent rotation along $g_j$ are $O(K_n)\to 0$, while $\Length(g_j)=\tilde{\bar d}_n(z_{j-1},z_j)\to|z_j-z_{j-1}|$.

At each intermediate corner $z_j$ ($1\le j\le r-1$), pick points $u_j\in g_j$ and $u'_j\in g_{j+1}$ at $\tilde{\bar d}_n$-distance $0.5$ from $z_j$ and join them by a minimizing $\tilde{\bar d}_n$-geodesic $[u_j,u'_j]_n$. Since $\tilde{\bar d}_n(u_j,u'_j)\to 0.5\sqrt{2}$ and $g_j,g_{j+1}$ meet only at $z_j$ near $z_j$, for large $n$ all hits of $[u_j,u'_j]_n$ on $g_j$ lie within $o(1)$ of $u_j$ and all hits on $g_{j+1}$ lie within $o(1)$ of $u'_j$. Trimming $[u_j,u'_j]_n$ (traversed from $u_j$ to $u'_j$) at its last hit $v_j\in g_j$ and first hit $v'_j\in g_{j+1}$ leaves an open subarc $(v_j,v'_j)_n$ disjoint from $g_j\cup g_{j+1}$; together with $g_j$ and $g_{j+1}$ this subarc bounds a simple flat cone triangle $T_j\subset H_n\cap B_{\R^2}(z_j,1)$. Moreover, $z_j\notin A'_n$: for $j\in\{1,2\}$ we have $z_j\in S_{\mathrm{top},n}\subset\{Y>1.9\}$ whereas $A'_n\subset\{Y\le 0\}$, and for $j\ge 3$ we have $z_j\in\partial H_n$ with $|b_n-z_j|\ge 1$ while $A'_n\cap\partial H_n=\{b_n\}$. By compactness of $A'_n$, $T_j$ coincides with $D_n$ in a sufficiently small neighborhood of $z_j$. Its side lengths are $0.5+o(1)$, $0.5+o(1)$, and $0.5\sqrt{2}+o(1)$, its area satisfies $\Area(T_j)\le C_H$, and its total curvature is at most $K_n\to 0$. Slitting $T_j$ along a shortest-path forest of radius at most $C_{\mathrm{rad},H}$ (by Lemma~\ref{lem:inradius}) and developing shows that the interior angle $\theta_{\mathrm{int}}(z_j)$ of $T_j$ at $z_j$ satisfies $\cos\theta_{\mathrm{int}}(z_j)=o(1)$. Moreover, piecewise-Euclidean Gauss--Bonnet on the simply connected flat cone disk $T_j$ gives
\[
\theta_{\mathrm{int}}(z_j)+\theta_{\mathrm{int}}(v_j)+\theta_{\mathrm{int}}(v'_j) = \pi + \sum_{q\in\Int(T_j)}\kappa_q + \sum_{q\in\partial T_j\setminus\{z_j,v_j,v'_j\}}\bigl(\pi-\theta_{\mathrm{int}}(q)\bigr) = \pi+O(K_n),
\]
because every interior cone point $q$ on a minimizing geodesic side satisfies $\pi\le\theta_{\mathrm{int}}(q)\le\pi+|\kappa_q|$. Since all three corner angles are positive, $0<\theta_{\mathrm{int}}(z_j)<\pi+o(1)$, which together with $\cos\theta_{\mathrm{int}}(z_j)=o(1)$ forces $\theta_{\mathrm{int}}(z_j)=\frac{\pi}{2}+o(1)$. In particular, values $\frac{3\pi}{2}+o(1)$ or larger are excluded, whether or not $z_j$ is a negative-curvature cone point. Hence $\dev_n|_{\beta_n}$ makes a clockwise right turn of $\frac{\pi}{2}+o(1)$ at every corner $z_1,\dots,z_{r-1}$, matching the Euclidean polygonal path $z_0\to z_1\to\dots\to z_r$. Up to an orientation-preserving Euclidean isometry, $\dev_n|_{\beta_n}(z_j)=z_j+o(1)$ for every $j$. Therefore
\[
\liminf_{n\to\infty}\bigl|\dev_n|_{\beta_n}(b_n)-\dev_n|_{\beta_n}(a'_n)\bigr| \ge 28.7 - 1 = 27.7,
\]
contradicting~\eqref{eq:dev-upper}.
\end{proof}

\subsection{The discrete isoperimetric inequality}\label{sec:iso-cor}

\begin{corollary}\label{cor:iso}
Under the hypotheses of Propositions~\ref{prop:caseB} and~\ref{prop:caseA}---with $|\kappa_i|\le\eps_0 A^*_i$ and $\sArea_{\E^2}(\bar F_i)\ge c_A A^*_i$ for all $i\in V$, $A^*(V)\le A^*_{\max}$, and $\sum_{i\in V}|\kappa_i|<\eps_*$---every subset $U\subset V$ satisfying $0<A^*(U)\le\frac{1}{2}A^*(V)$ satisfies
\begin{equation}\label{eq:iso}
\sum_{e\in\partial U}\bar\ell_e \ge c_{\mathrm{iso}}\sqrt{A^*(U)}, \qquad c_{\mathrm{iso}} := \min\!\left(c_B,\ \frac{c_{\mathrm{ess}}}{\sqrt{A^*_{\max}}}\right) > 0.
\end{equation}
\end{corollary}

\begin{proof}
Let $N(U)$ be the union of the dual cells of vertices in $U$, whose boundary $\partial N(U)$ decomposes into vertex-disjoint simple closed cycles $\gamma_1,\dots,\gamma_k$ in the $3$-regular dual graph $\mathcal{T}^*$. If at least one cycle $\gamma_j$ is essential on $T^2$, then Proposition~\ref{prop:caseA} gives
\[
\sum_{e\in\partial U}\bar\ell_e \ge L_{\bar\ell}(\gamma_j) \ge c_{\mathrm{ess}} \ge \frac{c_{\mathrm{ess}}}{\sqrt{A^*_{\max}}}\sqrt{A^*(U)}.
\]
Suppose instead that every cycle $\gamma_1,\dots,\gamma_k$ is contractible on $T^2$. Among the unique topological disks $\Omega_{\gamma_1},\dots,\Omega_{\gamma_k}$ bounded by these cycles, let $\Omega_{\gamma_{j_1}},\dots,\Omega_{\gamma_{j_p}}$ be the maximal disks under inclusion. They are pairwise disjoint, and the complement $T^2\setminus\bigcup_{a=1}^p\Omega_{\gamma_{j_a}}$ is connected and disjoint from $\partial N(U)$. Hence this complement lies either wholly in $N(V\setminus U)$, so that $U\subseteq\bigcup_{a=1}^p U_{\gamma_{j_a}}$, or wholly in $N(U)$, so that $V\setminus U\subseteq\bigcup_{a=1}^p U_{\gamma_{j_a}}$, whose $A^*$-mass is at least $\frac{1}{2}A^*(V)\ge A^*(U)$. In either case, Proposition~\ref{prop:caseB} gives
\[
\sum_{e\in\partial U}\bar\ell_e \ge \sum_{a=1}^p L_{\bar\ell}(\gamma_{j_a}) \ge c_B\sum_{a=1}^p\sqrt{A^*(U_{\gamma_{j_a}})} \ge c_B\sqrt{A^*(U)}. \qedhere
\]
\end{proof}
\section{Polyhedral stability on the torus}\label{sec:stability}

\subsection{Discrete coarea oscillation bound}\label{sec:stability-coarea}

\begin{lemma}\label{lem:coarea}
Let $P=P(d',V,h)$ with $d'\in D_{sc}(V)$ and $h\in\Int\mathcal{H}(d')$ satisfy the isoperimetric cut bound~\eqref{eq:iso} with constant $c_{\mathrm{iso}}>0$. Let $b\in\R^V$ satisfy $\sum_{i\in V}b_i=0$ and $|b_i|\le C_b A^*_i$ for all $i\in V$, and let $x\in\R^V$ solve $(-M)x=b$, which is unique up to $\R\cdot\mathbf{1}$ since $-M>0$ on $\mathbf{1}^\perp$. Then
\begin{equation}\label{eq:coarea}
\osc_V(x) := \max_V x - \min_V x \le \frac{2C_b}{c_{\mathrm{iso}}^2}\,\Area_{\E^2}(\bar S), \qquad b^T x \le \frac{1}{2}\|b\|_1\,\osc_V(x).
\end{equation}
\end{lemma}

\begin{proof}
Define the $A^*$-median $t_0:=\inf\{t\in\R:A^*(\{i\in V:x_i\le t\})\ge\frac{1}{2}A^*(V)\}\in x(V)$. Then both $A^*(\{i\in V:x_i>t_0\})\le\frac{1}{2}A^*(V)$ and $A^*(\{i\in V:x_i<t_0\})\le\frac{1}{2}A^*(V)$; if a single vertex carries mass greater than $\frac{1}{2}A^*(V)$, then $t_0$ equals its value.

For every $t\in(t_0,\max_V x)\setminus x(V)$, the superlevel set $U_t:=\{i\in V:x_i>t\}$ satisfies $0<A^*(U_t)\le\frac{1}{2}A^*(V)$. Summing $(-M)x=b$ over $i\in U_t$ cancels all internal edges of $U_t$ and leaves
\[
\sum_{e=(ij)\in\partial U_t}\frac{\bar\ell_e}{\bar d_e}(x_i-x_j) = \sum_{i\in U_t}b_i \le C_b A^*(U_t),
\]
where each boundary edge is oriented with $i\in U_t$, $j\notin U_t$, and $x_i>t>x_j$. Applying~\eqref{eq:iso} and Cauchy--Schwarz on $\partial U_t$, we get
\[
c_{\mathrm{iso}}^2 A^*(U_t) \le \left(\sum_{e\in\partial U_t}\bar\ell_e\right)^2 \le \left(\sum_{e\in\partial U_t}\frac{\bar\ell_e}{\bar d_e}(x_i-x_j)\right)\left(\sum_{e\in\partial U_t}\frac{\bar d_e\bar\ell_e}{x_i-x_j}\right) \le C_b A^*(U_t)\sum_{e\in\partial U_t}\frac{\bar d_e\bar\ell_e}{x_i-x_j}.
\]
Dividing by $A^*(U_t)>0$ gives $\frac{c_{\mathrm{iso}}^2}{C_b}\le\sum_{e\in\partial U_t}\frac{\bar d_e\bar\ell_e}{x_i-x_j}$. Repeating the same calculation on $L_t:=\{j\in V:x_j<t\}$ for $t\in(\min_V x,t_0)\setminus x(V)$, where $\sum_{j\in L_t}(-b_j)\le C_b A^*(L_t)$, produces the same inequality on $\partial L_t$. Integrating $t$ over $(\min_V x,\max_V x)$ by Fubini's theorem, each edge $e=(ij)$ with $x_j<x_i$ belongs to $\partial U_t$ or $\partial L_t$ for $t\in(x_j,x_i)$, an interval of length $x_i-x_j$. The denominator $(x_i-x_j)$ cancels, so we obtain
\[
\frac{c_{\mathrm{iso}}^2}{C_b}\,\osc_V(x) \le \sum_{e\in E(\mathcal{T})}\bar d_e\bar\ell_e = 2\Area_{\E^2}(\bar S)
\]
by Proposition~\ref{prop:power}(4). Finally, shifting $x$ by a constant so that $\max_V x=-\min_V x=\frac{1}{2}\osc_V(x)$ preserves $b^T x$ since $\sum_{i\in V}b_i=0$ and gives $b^T x\le\|b\|_1\|x\|_\infty=\frac{1}{2}\|b\|_1\osc_V(x)$.
\end{proof}

\subsection{Sharp oscillation bound for critical points}\label{sec:stability-osc}
By~\cite[Proposition~6.16]{FI11}, for any $d'\in D_{sc}(V)$ there exists $D(d')>0$ such that $-V(d',\cdot)$ has no critical point $h\in\Int\mathcal{H}(d')$ on $\{\osc_V\le\osc_V(h)\}$ whenever $\osc_V(h)\ge D(d')$; equivalently, no $h\in\Int\mathcal{H}(d')$ with $\osc_V(h)\ge D(d')$ satisfies the Karush--Kuhn--Tucker condition~\cite[eq.~(45)]{FI11}:
\begin{equation}\label{eq:kkt-osc}
\kappa_i(h) \begin{cases}
\le 0 & \text{if } h_i = h^- := \min_V h, \\
= 0 & \text{if } h^- < h_i < h^+, \\
\ge 0 & \text{if } h_i = h^+ := \max_V h.
\end{cases}
\end{equation}
We sharpen this qualitative threshold $D(d')$ down to $\osc_V(h^1)$.

\begin{lemma}\label{lem:sharp-osc}
Let $d'\in D_{sc}(V)$, and let $[h^1]\in\Int\mathcal{M}^*(d')$ be the unique genuine convex polyhedral cusp realizing $(T^2,d')$~\cite[Theorem~A]{FI11}. Then for every $C>\osc_V(h^1)$, the functional $-V(d',\cdot)$ on $\{\osc_V\le C\}$ has no critical point in $\{\osc_V(h)=C\}\cap\Int\mathcal{H}(d')$; equivalently, no $h\in\Int\mathcal{H}(d')$ with $\osc_V(h)>\osc_V(h^1)$ satisfies~\eqref{eq:kkt-osc}.
\end{lemma}

\begin{proof}
Suppose for contradiction that $h_0\in\Int\mathcal{H}(d')$ satisfies~\eqref{eq:kkt-osc} with $C_0:=\osc_V(h_0)>\osc_V(h^1)$. By~\cite[Proposition~6.16]{FI11}, we must have $C_0<D(d')$. Normalize heights by $\frac{1}{2}(h^++h^-)=0$, so $h_0^+=+C_0/2$ and $h_0^-=-C_0/2$, and define the active sets
\[
A_+ := \{i\in V:h_{0,i}=+C_0/2,\ \kappa_i(h_0)>0\}, \qquad A_- := \{j\in V:h_{0,j}=-C_0/2,\ \kappa_j(h_0)<0\},
\]
together with the free set $F:=V\setminus(A_+\cup A_-)$. Since $\sum_{i\in V}\kappa_i=0$, if $A_+=\emptyset$ then $A_-=\emptyset$ and $\kappa(h_0)=0$; hence $[h_0]=[h^1]$ by~\cite[Theorem~A]{FI11}, contradicting $C_0>\osc_V(h^1)$. Thus both $A_+$ and $A_-$ are nonempty, and $\kappa_j(h_0)=0$ for every $j\in F$.

At any $h\in\Int\mathcal{H}(d')$, every face of the dual cellulation $\mathcal{R}(P)$ is a strictly convex spherical polygon~\cite[Lemma~4.20]{FI11}, so the graph $G_+$ of positive-weight edges $\{e:w_e>0\}$ is connected. Whenever $F\ne\emptyset$, the principal submatrix $-M_{F,F}(h)$ is symmetric positive definite by~\cite[Proposition~5.14]{FI11}: if $x_F^T(-M_{F,F})x_F=0$, extending $x$ by $0$ on $A_+\cup A_-$ gives $\sum w_e(x_i-x_j)^2=0$, forcing $x\equiv 0$ on connected $G_+$. Because $V(d',\cdot)\in C^2(\mathcal{M}^*(d'))$~\cite[Proposition~5.8]{FI11}, the gradient $\kappa=\nabla V$ is $C^1$ on $\Int\mathcal{H}(d')$ across weighted-Delaunay edge flips with continuous Jacobian $M(h)$. Applying the $C^1$ implicit function theorem to $\Phi(C,h_F):=\kappa_F(h_F,h_{A_+}=+C/2,h_{A_-}=-C/2)=0$ (or using the affine path $h_{A_\pm}(C)=\pm C/2$ when $F=\emptyset$) produces a unique local $C^1$ curve $C\mapsto h(C)$ for $C\ge C_0$ with $h_{A_+}(C)\equiv +C/2$, $h_{A_-}(C)\equiv -C/2$, $\kappa_F(h(C))\equiv 0$, and derivative $\dot h=dh/dC$ solving
\begin{equation}\label{eq:osc-dot}
\dot h_i = +\frac{1}{2}\ \ (i\in A_+), \qquad \dot h_j = -\frac{1}{2}\ \ (j\in A_-), \qquad (M\dot h)_k = 0\ \ (k\in F).
\end{equation}

For every $k\in F$, equation~\eqref{eq:osc-dot} expresses $\dot h_k$ as a weighted average of its $G_+$-neighbors. If $\max_V\dot h$ were attained only on $F$, then connectedness of $G_+$ and nonemptiness of $A_+\cup A_-$ would give a $G_+$-edge from a maximizer $k\in F$ to a neighbor $l$ with $\dot h_l<\dot h_k$; then $(M\dot h)_k<0$, contradicting~\eqref{eq:osc-dot}. Arguing symmetrically for $\min_V\dot h$, we obtain the weak discrete maximum principle
\begin{equation}\label{eq:osc-maxp}
-\frac{1}{2} \le \dot h_k(C) \le +\frac{1}{2} \qquad (\forall k\in F).
\end{equation}
Integrating~\eqref{eq:osc-maxp} from $C_0$ to $C$, we find $-C/2\le h_k(C)\le +C/2$ for all $k\in F$. Since $h_i(C)=+C/2$ on $A_+\ne\emptyset$ and $h_j(C)=-C/2$ on $A_-\ne\emptyset$, we obtain $\max_V h(C)=+C/2$, $\min_V h(C)=-C/2$, $\osc_V(h(C))=C$, and the condition~\eqref{eq:kkt-osc} at $h(C)$, since any vertex $k\in F$ touching $\pm C/2$ has $\kappa_k(h(C))=0$. Moreover, for each $i\in A_+$, the maximality $\dot h_i=+1/2=\max_V\dot h$ implies $\dot\kappa_i=(M\dot h)_i=\sum_l w_{il}(\dot h_l-\dot h_i)\le 0$, and symmetrically $\dot\kappa_j\ge 0$ for each $j\in A_-$. Using $(M\dot h)_k=0$ on $F$ and $\sum_{v\in V}(M\dot h)_v=0$ gives
\[
-\sum_{i\in A_+}\dot\kappa_i = \sum_{j\in A_-}\dot\kappa_j = -\frac{1}{2}\sum_{i\in A_+}\dot\kappa_i + \frac{1}{2}\sum_{j\in A_-}\dot\kappa_j = \dot h^T(-M)\dot h > 0,
\]
because $G_+$ is connected and $\dot h$ takes both values $\pm\frac{1}{2}$, hence is non-constant. Thus $\kappa_i(C)$ is non-increasing on $A_+$ and non-decreasing on $A_-$, with strictly decreasing sum on $A_+$.

Let $[C_0,C_1)$ with $C_1\le D(d')$ be the maximal interval on which $h(C)\in\Int\mathcal{H}(d')$, $\kappa>0$ on $A_+$, and $\kappa<0$ on $A_-$. Since $h(C)$ stays inside the compact set $[-C_1/2,C_1/2]^V\cap\mathcal{H}(d')$, any subsequential limit $h_*=\lim h(C_k)$ as $C_k\uparrow C_1$ satisfies $\kappa_i(h_*)\ge 0$ for all $i\notin A_-$, so every $i\notin A_-$ is non-obstructive at $h_*$ by~\cite[Lemma~6.11]{FI11}. On the other hand, every $j\in A_-$ satisfies $h_{*,j}=-C_1/2=\min_V h_*$. Every defining inequality of $\mathcal{U}(d')=\exp(\mathcal{H}(d'))$ at a vertex $j$~\cite[eq.~(18)]{FI11} takes the form $e^{h_j}\le\sum_{a=1}^3\lambda_a e^{h_{k_a}}$ where $w_j=\sum_{a=1}^3\lambda_a w_{k_a}$ on $S^2$ with $\lambda_a\ge 0$ and at least two positive weights on distinct non-antipodal unit vectors $w_{k_a}$. By the strict triangle inequality on $S^2$, $\sum_{a=1}^3\lambda_a>1$, so $e^{h_{*,j}}=e^{-C_1/2}<(\sum_{a=1}^3\lambda_a)e^{-C_1/2}\le\sum_{a=1}^3\lambda_a e^{h_{*,k_a}}$. Thus every $j\in A_-$ is also non-obstructive at $h_*$, and hence $h_*\in\Int\mathcal{H}(d')$.

Since $\Phi(C_1,h_{*,F})=0$ has invertible Jacobian $M_{F,F}(h_*)<0$ (or $F=\emptyset$), local uniqueness of the $C^1$ implicit-function branch near $(C_1,h_*)$ shows that $\lim_{C\uparrow C_1}h(C)=h_*$ exists uniquely and extends past $C_1$ unless some curvature on $A_+\cup A_-$ vanishes at $C_1$. If $C_1<D(d')$, replace $(A_+,A_-)$ by $A_+':=\{i\in A_+:\kappa_i(h_*)>0\}$ and $A_-':=\{j\in A_-:\kappa_j(h_*)<0\}$. Then $|A_+'|+|A_-'|<|A_+|+|A_-|$, while $A_+'$ and $A_-'$ remain nonempty because otherwise $\kappa(h_*)=0$, which implies $[h_*]=[h^1]$ and contradicts $\osc_V(h_*)=C_1>C_0>\osc_V(h^1)$. Restarting the continuation from $(C_1,h_*)$ with $(A_+',A_-')$ switches at most $|V|-2$ times before reaching $C=D(d')$ at a point $h(D(d'))\in\Int\mathcal{H}(d')$ satisfying~\eqref{eq:kkt-osc} with $\osc_V(h(D(d')))=D(d')$, contradicting~\cite[Proposition~6.16]{FI11}.
\end{proof}

\subsection{Stability independent of combinatorics}\label{sec:stability-main}

\begin{theorem}\label{thm:stab}
Fix a general $\CAT(1)$ metric $(T^2,d)$ with $\sysc(d)>2\pi$, constants $C_0>0$ and $r_1\in(0,\pi/2)$, and masses $\nu_-,\nu_+>0$. Set $C_1:=C_0+10$ and $C_2:=C_1+6=C_0+16$, and let $(\eps_*,\delta_*,c_{\mathrm{ess}})$ be the constants of Proposition~\ref{prop:caseA} for $(T^2,d,C_2,r_1)$. Define the following constants depending only on $(T^2,d,C_0,r_1,\nu_-,\nu_+)$, independent of $|V|$ and triangulations:
\begin{gather*}
M_u := \frac{e^{C_2}}{\cos r_1}, \qquad \cosh R := \sqrt{2}\,M_u, \qquad A^*_{\max} := 2\Area(T^2,d), \qquad C_{\mathrm{area}} := \sqrt{2}\,M_u A^*_{\max}, \\
C_{\mathrm{rad}} := \sqrt{\frac{C_{\mathrm{area}}}{3}}, \qquad R_{\mathrm{dev}} := 3+3C_{\mathrm{rad}}, \qquad c_0 := \min\!\left(\frac{\pi}{4A^*_{\max}},\ \frac{1}{17\cosh^3 R}\right), \\
\lambda_0 := \frac{1}{2}\,c_0\,\nu_+, \qquad c_A := \frac{1}{2}\,e^{-2C_2}\cosh^{-3}(R), \qquad \eps_0 := \min\!\left(\frac{0.01}{A^*_{\max}},\ \frac{1}{14\cosh^3 R},\ \frac{c_A}{4.5R_{\mathrm{dev}}^2}\right), \\
c_{\mathrm{iso}} := \min\!\left(\frac{1}{\sqrt{A^*_{\max}}},\ \sqrt{\pi c_A},\ \frac{c_{\mathrm{ess}}}{\sqrt{A^*_{\max}}}\right), \qquad C_b := \frac{1}{\min(\nu_-,\nu_+)}, \\
C_{\mathrm{osc}} := \frac{2C_b}{c_{\mathrm{iso}}^2}\,C_{\mathrm{area}}, \qquad R_{\mathrm{eff}} := C_{\mathrm{osc}}, \qquad \lambda_1 := \min\!\left(\lambda_0,\ \eps_0\min(\nu_-,\nu_+),\ \frac{\eps_*}{3},\ \frac{5}{C_{\mathrm{osc}}}\right) > 0.
\end{gather*}
Let $V\subset T^2$ be any finite set, and let $d'\in D_{sc}(V)$ satisfy $\|d'-d\|_\infty<\delta_*$, $\Area(T^2,d')\le A^*_{\max}$, and $V$ an $r_1$-net in $(T^2,d')$. Let $P^1=P(d',V,h^1)$ be the unique genuine convex polyhedral cusp realizing $d'$ ($\kappa(h^1)=0$), and let $P^2=P(d',V,h^2)$ with $h^2\in\mathcal{H}(d')$ satisfy $\osc_V(h^1)\le C_0$ and $\osc_V(h^2)\le C_0$. Suppose disjoint nonempty subsets $W_-,W_+\subset V$ satisfy $A^*(W_\pm)\ge\nu_\pm$ and
\[
h^2_w \le h^1_w - \tau \quad (\forall w\in W_-), \qquad h^2_v \ge h^1_v \quad (\forall v\in W_+)
\]
for some $\tau>0$. Then
\begin{equation}\label{eq:stab-bound}
V(P^1) - V(P^2) \ge \frac{1}{2}\min\!\left(\frac{\tau^2}{R_{\mathrm{eff}}},\ \lambda_1\tau\right) > 0.
\end{equation}
\end{theorem}

\begin{proof}
Define probability weights $p_w:=A^*_w/A^*(W_-)$ on $W_-$ and $q_v:=A^*_v/A^*(W_+)$ on $W_+$, extended by $0$ outside $W_\pm$. Set $b:=p-q\in\R^V$, so $\sum_{i\in V}b_i=0$, $\|b\|_1=2$, and $|b_i|\le C_b A^*_i$ for every $i\in V$. Put $L(h):=-b^T h=\sum_{v\in W_+}q_v h_v-\sum_{w\in W_-}p_w h_w$, and for $s\in[0,\lambda_1]$ define the penalized functional and oscillation domains
\[
V_s(h) := V(d',h) + s\bigl(L(h)-L(h^1)\bigr), \qquad X_C := \bigl\{[h]\in\mathcal{M}^*(d') : \osc_V(h)\le C\bigr\} \quad (C\in\{C_1,C_2\}).
\]
Under the $C^\infty$ diffeomorphism $[h]\mapsto u/\sum_{i\in V}u_i$ with $u_i=e^{h_i}$, the set $X_C$ maps onto the compact connected convex polytope
\[
P_C := \left\{u\in\mathcal{U}(d') : \sum_{i\in V}u_i=1,\ \ u_i\le e^C u_j\ (\forall i,j\in V)\right\} \subset \R_{>0}^V
\]
of dimension $|V|-1$ (cf.~\cite[Lemma~6.9]{FI11}), containing $[h^1]$ and $[h^2]$. Moreover, $V_s$ is shift-invariant and $C^2$ on $X_{C_2}$ with $\nabla V_s(h)=\kappa(h)-sb$, $\Hess_h V_s(h)=M(h)$, and $L(h^2)-L(h^1)\ge\tau$.

\emph{Step 1.} We exclude boundary critical points on $\partial\mathcal{H}(d')\cap X_{C_2}$ for all $s\in[0,\lambda_1]$. Let $h\in\partial\mathcal{H}(d')\cap X_{C_2}$ be normalized with $\min_V h=0$ and $\max_V h\le C_2$, and let $O(h)\ne\emptyset$ be its set of obstructive vertices. By Lemma~\ref{lem:net-grad}(3) below, all developed vertices of every face $F_i$ lie in $B_{\Hy^2}(p_i,R)$. For every $i\in O(h)$, Lemma~\ref{lem:nonobs} gives $-\kappa_i(h)\ge c_0 A^*_i$, while $-sb_i\le sq_i\le(s/\nu_+)A^*_i\le\frac{1}{2}c_0 A^*_i$ since $s\le\lambda_1\le\lambda_0=\frac{1}{2}c_0\nu_+$, and hence
\begin{equation}\label{eq:obs-repel}
\frac{\partial V_s}{\partial h_i}(h) = \kappa_i(h)-sb_i \le -\frac{1}{2}\,c_0\,A^*_i < 0 \qquad (\forall i\in O(h)).
\end{equation}
Every defining inequality of $\mathcal{U}(d')$ at a vertex $i$ has the form $e^{h_i}\le\sum_{a=1}^3\lambda_a e^{h_{k_a}}$ with $\lambda_a\ge 0$ and $\sum_{a=1}^3\lambda_a>1$, so no vertex achieving $\min_V h=0$ can make a defining inequality tight; thus $h_i>0$ for every $i\in O(h)$ and $O(h)\subsetneq V$. Setting $\xi_i:=-1$ for $i\in O(h)$ and $\xi_i:=0$ outside $O(h)$ gives $[\xi]\ne 0$, $h+t\xi\in\mathcal{H}(d')$ for small $t>0$~\cite[Proposition~6.10]{FI11}, $\osc_V(h+t\xi)\le\osc_V(h)$ for small $t>0$, and $\partial V_s/\partial\xi=-\sum_{i\in O(h)}\partial V_s/\partial h_i>0$. Hence $-V_s$ has no critical point on $\partial\mathcal{H}(d')\cap X_{C_2}$, and in particular none on $\partial\mathcal{H}(d')\cap X_{C_1}$, for any $s\in[0,\lambda_1]$.

\emph{Step 2.} We show that $-V_s$ has no critical point on $\partial X_{C_1}$ for any $s\in[0,\lambda_1]$. Set $E:=\{s\in[0,\lambda_1]:-V_s\text{ has a critical point on }\partial X_{C_1}\}$. By Step~1 and Lemma~\ref{lem:sharp-osc}, since $C_1=C_0+10>\osc_V(h^1)$, we have $0\notin E$. Suppose for contradiction that $E$ is nonempty, and put $s_0:=\inf E\in[0,\lambda_1]$.

Choose $s_k\in E$ with $s_k\downarrow s_0$ and critical points $[h_k]\in\partial X_{C_1}$ of $-V_{s_k}$. By Step~1, $h_k\in\{\osc_V=C_1\}\cap\Int\mathcal{H}(d')$ for every $k$. Normalizing $\min_V h_k=0$ and passing to a subsequence, $h_k\to h_0\in\{\osc_V=C_1\}\cap\mathcal{H}(d')$. At each $h_k\in\Int\mathcal{H}(d')$, criticality of $-V_{s_k}$ on $\{\osc_V\le C_1\}$ reads
\begin{equation}\label{eq:kkt-sk}
\frac{\partial V_{s_k}}{\partial h_i}(h_k)\ge 0\ \ (i\in S^+_k), \qquad \frac{\partial V_{s_k}}{\partial h_i}(h_k)=0\ \ (i\notin S^+_k\cup S^-_k), \qquad \frac{\partial V_{s_k}}{\partial h_i}(h_k)\le 0\ \ (i\in S^-_k),
\end{equation}
where $S^+_k:=\{i\in V:h_{k,i}=C_1\}$ and $S^-_k:=\{i\in V:h_{k,i}=0\}$. For all large $k$, $S^\pm_k\subseteq S^\pm_0:=\{i\in V:h_{0,i}=C_1\text{ or }0\}$. If $h_0$ lay in $\partial\mathcal{H}(d')$, then any $i\in O(h_0)$ would satisfy $h_{0,i}>0$, hence $i\notin S^-_k$ for large $k$; then~\eqref{eq:kkt-sk} would give $\partial V_{s_k}/\partial h_i(h_k)\ge 0$ and in the limit $\partial V_{s_0}/\partial h_i(h_0)\ge 0$, contradicting~\eqref{eq:obs-repel}. Therefore $h_0\in\Int\mathcal{H}(d')$, and passing to the limit in~\eqref{eq:kkt-sk} confirms that $h_0$ is a critical point of $-V_{s_0}$ on $\partial X_{C_1}$. Thus $s_0\in E$, and consequently $s_0>0$.

Next, suppose $\nabla V_{s_0}(h_0)\ne 0$. Identify $\R^V/\R\cdot\mathbf{1}$ with $Z_0:=\mathbf{1}^\perp=\{h\in\R^V:\sum_{i\in V}h_i=0\}$, inside which $K:=\{h\in Z_0:\osc_V(h)\le C_1\}$ is a closed convex polytope. Since $h_0\in\Int\mathcal{H}(d')$, there exist $\delta>0$ and $c_H>0$ such that the closed Euclidean ball $\overline{B}_\delta(h_0)\subset Z_0$ lies in $\Int\mathcal{H}(d')$, $\Hess V_s=M(h)\le -c_H I$ on $Z_0$ for every $h\in\overline{B}_\delta(h_0)$~\cite[Proposition~5.14]{FI11}, and $\nabla V_{s_0}(h)\ne 0$ throughout $\overline{B}_\delta(h_0)$. For every $h\in\overline{B}_\delta(h_0)\cap K$, convexity gives $h-h_0\in C_{h_0}K$, so criticality gives $\langle\nabla V_{s_0}(h_0),h-h_0\rangle\le 0$. By Taylor's formula,
\[
V_{s_0}(h) \le V_{s_0}(h_0) + \langle\nabla V_{s_0}(h_0),h-h_0\rangle - \frac{c_H}{2}\|h-h_0\|^2 \le V_{s_0}(h_0) - \frac{c_H}{2}\|h-h_0\|^2.
\]
Choose $s:=s_0-\eta\in[0,s_0)$ with $\eta>0$ small enough that $\max_{\overline{B}_\delta(h_0)}|V_s-V_{s_0}|<\frac{1}{4}c_H\delta^2$ and $\nabla V_s\ne 0$ on $\overline{B}_\delta(h_0)$. On $\partial B_\delta(h_0)\cap K$, we have $V_s<V_{s_0}(h_0)-\frac{1}{4}c_H\delta^2<V_s(h_0)$, so the maximum of $V_s$ on $\overline{B}_\delta(h_0)\cap K$ is attained at a point $h_s\in\Int(B_\delta(h_0))\cap K$. Thus $h_s$ is a local maximizer of $V_s$ on $K$, hence a critical point of $-V_s$ on $X_{C_1}$; since $\nabla V_s(h_s)\ne 0$, it must lie in $\partial X_{C_1}$, contradicting $s<s_0=\inf E$.

Consequently, $\nabla V_{s_0}(h_0)=0$ at $h_0\in\{\osc_V=C_1\}\cap\Int\mathcal{H}(d')\subset\Int(X_{C_2})$. Since $M(h_0)<0$ on $Z_0$, apply the $C^1$ implicit function theorem to $\nabla V_s(\tilde h(s))=0$, continuing backward from $\tilde h(s_0)=h_0$ on a maximal interval $(s_{\min},s_0]\subset[0,s_0]$ inside $\Int(X_{C_2})$. For every $s\in(s_{\min},s_0]$, the point $\tilde h(s)\in\Int(X_{C_2})$ satisfies $|\kappa_i(\tilde h(s))|=s|b_i|\le\lambda_1 C_b A^*_i\le\eps_0 A^*_i$ and $\sum_{i\in V}|\kappa_i(\tilde h(s))|=2s\le 2\lambda_1<\eps_*$. Applying Lemma~\ref{lem:klein-area}, Corollary~\ref{cor:iso}, and Lemma~\ref{lem:coarea} to the $\min_V=0$ shift of $\tilde h(s)$---which preserves $\kappa$, $M$, and $\osc_V$ by shift invariance---on the linear system $(-M(\tilde h(s)))(-d\tilde h/ds)=b$ shows that $\osc_V(d\tilde h/ds)\le C_{\mathrm{osc}}$. Integrating backward from $s_0$ gives, for every $s\in(s_{\min},s_0]$,
\[
\bigl|\osc_V(\tilde h(s))-C_1\bigr| \le \osc_V\bigl(\tilde h(s)-h_0\bigr) \le (s_0-s)C_{\mathrm{osc}} \le \lambda_1 C_{\mathrm{osc}} \le 5,
\]
so $C_1-5\le\osc_V(\tilde h(s))\le C_1+5<C_2$. Furthermore, no subsequential limit $h_*$ as $s\downarrow s_{\min}$ can lie on $\partial\mathcal{H}(d')$, because~\eqref{eq:obs-repel} would force $\partial V_{s_{\min}}/\partial h_i(h_*)<0$ on $O(h_*)$, contradicting $\nabla V_{s_{\min}}(h_*)=\lim\nabla V_s(\tilde h(s))=0$. Hence $\tilde h(s)$ remains inside a compact subset of $\Int(X_{C_2})$ and reaches $s_{\min}=0$ with $\kappa(\tilde h(0))=\nabla V_0(\tilde h(0))=0$. By~\cite[Theorem~A]{FI11}, $[\tilde h(0)]=[h^1]$. Hence $\osc_V(h^1)=\osc_V(\tilde h(0))\ge C_1-5=C_0+5>C_0$, a contradiction. Therefore $E=\emptyset$.

\emph{Step 3.} Fix any $s\in[0,\lambda_1]$. Under the diffeomorphism $X_{C_1}\cong P_{C_1}$, the $C^2$ function $f:=-V_s\circ[\ln(\cdot)]$ on the compact connected convex polytope $P_{C_1}$ has no critical points on $\partial P_{C_1}$ by Step~2, and every interior critical point has positive-definite Hessian~\cite[Proposition~5.14]{FI11}. Thus $\Crit(f)=\{p_1,\dots,p_k\}\subset\Int(P_{C_1})$ is finite and nonempty. Since $P_{C_1}$ need not be simple, we do not invoke Morse theory on manifolds with corners~\cite[Appendix~B, Theorems~B.4--B.5 and Corollary~B.6]{Far04} (cf.~\cite[Definition~6.1 and Corollary~6.7]{FI11}); instead we prove $k=1$ with an inward pseudo-gradient field.

For each $x\in\partial P_{C_1}$, non-criticality provides $\xi_x\in C_x P_{C_1}=\overline{\R_{>0}(P_{C_1}-x)}$ with $df_x(\xi_x)<0$. By density of $\R_{>0}(\Int(P_{C_1})-x)$ in $C_x P_{C_1}$, there exists $y_x\in\Int(P_{C_1})$ such that $df_z(y_x-z)<0$ on an open neighborhood $U_x\ni x$ disjoint from $\Crit(f)$. Cover the compact boundary $\partial P_{C_1}$ by finitely many such neighborhoods $U_{x_1},\dots,U_{x_m}$, and take a smooth partition of unity $\{\phi_0,\phi_1,\dots,\phi_m\}$ on $P_{C_1}$ subordinate to $\{\Int(P_{C_1}),U_{x_1},\dots,U_{x_m}\}$, so that $\phi_0\equiv 0$ on $\partial P_{C_1}$ and $\phi_0\equiv 1$ near $\Crit(f)$. Define the $C^1$ vector field
\[
W(z) := \phi_0(z)\bigl(-\nabla f(z)\bigr) + \sum_{r=1}^m \phi_r(z)(y_{x_r}-z).
\]
At every boundary point $z\in\partial P_{C_1}$, corners included, $W(z)=\bar y(z)-z$ where $\bar y(z):=\sum_{r=1}^m\phi_r(z)y_{x_r}\in\Int(P_{C_1})$ by convexity of $\Int(P_{C_1})$. Thus $W(z)$ points into $\Int(P_{C_1})$, so every forward trajectory $\varphi_t(z)$ of $\dot z=W(z)$ remains in $P_{C_1}$ for all $t\ge 0$. Moreover, $df_z(W(z))<0$ everywhere on $P_{C_1}\setminus\Crit(f)$, so every trajectory converges as $t\to+\infty$ to some $p_j\in\Crit(f)$. Because $W=-\nabla f$ near each non-degenerate local minimizer $p_j$, each basin of attraction $B_j:=\{z\in P_{C_1}:\lim_{t\to+\infty}\varphi_t(z)=p_j\}$ is nonempty and open in $P_{C_1}$. Partitioning the connected polytope $P_{C_1}=\bigsqcup_{j=1}^k B_j$ into disjoint nonempty open sets forces $k=1$. Therefore $-V_s$ admits a unique critical point $[h^*(s)]\in\Int(X_{C_1})$, which is the unique global maximizer of $V_s$ on $X_{C_1}\ni[h^2]$.

Set $g(s):=V_s(h^*(s))$ on $[0,\lambda_1]$. Since $h^*(0)=h^1$ and $\nabla V_s(h^*(s))=0$, we have $g\in C^2([0,\lambda_1])$, $g(0)=V(P^1)$, and $g'(s)=L(h^*(s))-L(h^1)$ with $g'(0)=0$. As in Step~2, Lemma~\ref{lem:klein-area}, Corollary~\ref{cor:iso}, and Lemma~\ref{lem:coarea}, applied now to the $\min_V=0$ shift of $h^*(s)$, together with $\|b\|_1=2$, give
\[
g''(s) = -b^T\frac{dh^*}{ds} = b^T\bigl(-M(h^*(s))\bigr)^{-1}b \le \frac{1}{2}\|b\|_1\,\osc_V\!\left(\frac{dh^*}{ds}\right) \le C_{\mathrm{osc}} = R_{\mathrm{eff}}.
\]
Integrating twice, we find $g(\lambda)-g(0)\le\frac{1}{2}R_{\mathrm{eff}}\lambda^2$ for every $\lambda\in(0,\lambda_1]$. Since $V_\lambda(h^2)\le V_\lambda(h^*(\lambda))=g(\lambda)$ and $L(h^2)-L(h^1)\ge\tau$, we obtain
\[
V(P^1)-V(P^2) = g(0)-V_\lambda(h^2)+\lambda\bigl(L(h^2)-L(h^1)\bigr) \ge \lambda\tau - \frac{1}{2}R_{\mathrm{eff}}\lambda^2.
\]
Taking $\lambda:=\min(\lambda_1,\tau/R_{\mathrm{eff}})\in(0,\lambda_1]$ in this inequality, we deduce~\eqref{eq:stab-bound}.
\end{proof}
\section{General hyperbolic cusps and polyhedral transport}\label{sec:cusp}

\subsection{Global dome chart and convergence}\label{sec:cusp-dome}
Let $(G,\Lambda)$ be a convex hyperbolic cusp trapped between horoballs $\{t\ge H'\}\subset G\subset\{t\ge m\}$ with $0<m\le H'<\infty$. By~\cite[Lemma~10.2(c)]{PaperH}, every supporting plane of $G$ is a lower dome $L_G(c)=\partial D(c,\rho_G(c))$ for $c\in\R^2$, where $\rho_G(c)=\dist_E((c,0),G)\in[m,H']$ is $\Lambda$-periodic, $1$-Lipschitz, and semiconcave. Every supergradient of $\rho_G$ satisfies $|\nabla\rho_G|^2\le 1-(m/\rho_G)^2\le 1-(m/H')^2$~\cite[Lemma~4.1(b)]{PaperH}. Hence $(G,\R^2,m)$ forms a single global $\Lambda$-equivariant dome chart for $\Sigma_G\subset\dS^3$, with foot map $q_G\colon\Sigma_G\to\R^2$ given by $L_G(c)\mapsto c$. The intrinsic dual metric $d_{\Sigma_G}$ has chart length element $ds=\rho_G^{-1}\sqrt{|dc|^2-(d\rho_G)^2}$, which satisfies
\begin{equation}\label{eq:dome-bilip}
\frac{m}{(H')^2}\,|dc| \le ds \le \frac{1}{m}\,|dc|.
\end{equation}

On the quotient torus $T^2\cong\Sigma_G/\Lambda$, define the dual curvature-excess measure $\mu_d:=|\cdot|_d-\omega_d$, where $|\cdot|_d$ denotes $2$-dimensional Hausdorff measure and $\omega_d$ is the Alexandrov curvature measure. By the local dual Gauss--Bonnet identity~\cite[Theorem~5(i)]{PaperQ}, $\mu_d(B)=\Area_{\Hy^3}(T(B))\ge 0$ for every Borel set $B\subset\Sigma_G$ with compact closure, where $T(B)\subset\partial G$ is the set of touching points of supporting planes in $B$. Since $\chi(T^2)=0$, we have $\omega_d(T^2)=0$, $\mu_d(T^2)=\Area(T^2,d)=\Area_{\Hy^3}(\partial G/\Lambda)<\infty$, and total cone angle $\theta_p(d)=2\pi+A^*_p(d)\ge 2\pi$ at every $p\in T^2$, where $A^*_p(d):=\mu_d(\{p\})$.

\begin{lemma}\label{lem:conv}
Let $\{G_m\}_{m\ge 1}$ be a sequence of $\Lambda$-invariant convex hyperbolic cusps sharing the same lattice $\Lambda$ and uniform height bounds $\{t\ge H'_1\}\subset G_m\subset\{t\ge m_1\}$ ($0<m_1\le H'_1<\infty$), converging in Hausdorff distance on compact subsets of $\Hy^3$ to a $\Lambda$-invariant cusp $G$. Let $\Phi_m:=q_{G_m}^{-1}\circ q_G\colon\Sigma_G\to\Sigma_{G_m}$ be the $\Lambda$-equivariant foot-matching homeomorphism (the identity in $c\in\R^2$ coordinates), and set $d_m^{\mathrm{pull}}:=\Phi_m^* d_{G_m}$ on $T^2=\Sigma_G/\Lambda$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $h_{G_m}\circ\Phi_m\to h_G$ uniformly on $T^2$;
\item $d_m^{\mathrm{pull}}\to d_G$ uniformly on $T^2\times T^2$ and $\tilde d_m^{\mathrm{pull}}\to\tilde d_G$ uniformly on compact subsets of $\widetilde{T^2}\times\widetilde{T^2}$;
\item $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_{d_G}$, $\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\omega_{d_G}$, and $\mu_{d_m^{\mathrm{pull}}}\rightharpoonup\mu_{d_G}$ weakly on $T^2$;
\item $\liminf_{m\to\infty}\sysc(d_m^{\mathrm{pull}})\ge\sysc(d_G)>2\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\rho_{G_m}(c)=\dist_E((c,0),G_m)$ is $\Lambda$-periodic and attained inside a uniform compact ball around $(c,0)$, Hausdorff convergence $G_m\to G$ on compact sets implies $\rho_{G_m}\to\rho_G$ uniformly on $\R^2$. Thus $h_{G_m}\circ\Phi_m=\ln(t_0/\rho_{G_m})\to h_G$ uniformly on $T^2$, proving~(1).

For~(2) and~(3), on the global dome chart $(G_m,\R^2,m_1)$,~\eqref{eq:dome-bilip} gives $\frac{m_1}{(H'_1)^2}|dc|\le ds_m\le\frac{1}{m_1}|dc|$ uniformly in $m$. By~\cite[Lemma~6.3(a)--(b)]{PaperH}, $\limsup_{m\to\infty}d_m^{\mathrm{pull}}\le d_G$ and $|A|_{d_m^{\mathrm{pull}}}\to|A|_{d_G}$ for every Borel set $A\subset T^2$. By Arzel\`a--Ascoli, every subsequence admits a further subsequence converging uniformly to a length metric $d_*\le d_G$ on $T^2$. Each universal cover $(\widetilde{T^2},\tilde d_m^{\mathrm{pull}})$ is globally $\CAT(1)$~\cite[Lemma~3.1]{PaperH}, \cite{BH99}, and every ball of radius $r_{\mathrm{inj}}/2:=\frac{m_1}{8(H'_1)^2}\min_{\lambda\in\Lambda\setminus\{0\}}|\lambda|>0$ in $(T^2,d_m^{\mathrm{pull}})$ lifts isometrically to $(\widetilde{T^2},\tilde d_m^{\mathrm{pull}})$; this gives a uniform local $\CAT(1)$ scale, so $d_*$ is locally $\CAT(1)$. By~\cite[Theorem~5(i)]{PaperQ}, the total absolute curvature satisfies $|\omega_{d_m^{\mathrm{pull}}}|(T^2)\le |T^2|_{d_m^{\mathrm{pull}}}+\mu_{d_m^{\mathrm{pull}}}(T^2)=2|T^2|_{d_m^{\mathrm{pull}}}\to 2|T^2|_{d_G}<\infty$. Moreover, positive curvature does not concentrate because $0\le\omega_{d_m^{\mathrm{pull}}}^+\le|\cdot|_{d_m^{\mathrm{pull}}}$ has area density $(1-|\nabla\rho_{G_m}|^2)^{1/2}\rho_{G_m}^{-2}\,dc\le m_1^{-2}\,dc$, uniformly bounded in $L^\infty$. By Alexandrov--Zalgaller's weak convergence theorems~\cite[Ch.~VII, Theorem~7 and Ch.~VIII, Theorem~9]{AZ67}, \cite{CHRT25}, we have $\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\omega_{d_*}$ and $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_{d_*}$, so $|\cdot|_{d_*}=|\cdot|_{d_G}$. The area rigidity lemma~\cite[Lemma~6.1 and Remark~7.11]{PaperH} applied to $d_*\le d_G$ gives $d_*=d_G$. Uniqueness of the limit establishes full-sequence convergence, which lifts to compact subsets of $\widetilde{T^2}\times\widetilde{T^2}$ as in~\cite[Lemma~2.2]{PaperF}.

Assertion~(4) follows by the same argument as~\cite[Lemma~2.2(4)]{PaperF}, using global $\CAT(1)$ geometry of $(\widetilde{T^2},\tilde d_m^{\mathrm{pull}})$ and Gauss--Bonnet on small disks to prevent contractible closed local geodesics from collapsing to length $0$.
\end{proof}

\subsection{Reduction to support heights}\label{sec:cusp-heights}

\begin{proposition}\label{prop:height-uniq}
Let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be marked convex hyperbolic cusps realizing $(T^2,d)$ with support height functions $h_1,h_2\colon T^2\to\R$. If $h_2=h_1+c$ for a constant $c\in\R$, then there exists $F\in\Isom^+(\Hy^3)$ fixing $\infty$ such that $F\Lambda_1 F^{-1}=\Lambda_2$, respecting the markings, $F(G_1)=G_2$, and the induced map on dual surfaces coincides with the given dual-metric isometry.
\end{proposition}

\begin{proof}
Replacing $G_1$ by its vertical parabolic dilation $e^{-c}G_1$ shifts $h_1$ to $h_1+c$, so we may assume $h_1=h_2$, that is, $\rho_1=\rho_2$ on $T^2$. Let $f\colon(\Sigma_{G_1},\tilde d_1)\to(\Sigma_{G_2},\tilde d_2)$ be the lifted marking-equivariant isometry, and define $f_\downarrow:=q_{G_2}\circ f\circ q_{G_1}^{-1}\colon\R^2\to\R^2$, which satisfies $\rho_2(f_\downarrow(c))=\rho_1(c)$ for all $c\in\R^2$. By~\eqref{eq:dome-bilip}, both $q_{G_i}^{-1}$ are globally bi-Lipschitz, so $f_\downarrow$ is globally bi-Lipschitz.

For any Euclidean Lipschitz curve $\alpha_1\colon[0,\tau]\to\R^2$, the lifted curves $\sigma_1:=q_{G_1}^{-1}\circ\alpha_1$ and $\sigma_2:=f\circ\sigma_1$ are Lipschitz with equal metric speeds $\dot s_2(t)=\dot s_1(t)$ almost everywhere, and $\alpha_2:=f_\downarrow\circ\alpha_1$ satisfies $\rho_2(\alpha_2(t))=\rho_1(\alpha_1(t))$ identically. By Rademacher's theorem and semiconcavity of $\rho_i$~\cite[\S2.3]{PaperQ}, we have $\dot s_i(t)^2=\rho_i(\alpha_i(t))^{-2}(|\dot\alpha_i(t)|^2-((\rho_i\circ\alpha_i)'(t))^2)$ almost everywhere, and hence
\[
|\dot\alpha_2(t)|^2 = \rho_2(\alpha_2(t))^2\dot s_2(t)^2 + \bigl((\rho_2\circ\alpha_2)'(t)\bigr)^2 = \rho_1(\alpha_1(t))^2\dot s_1(t)^2 + \bigl((\rho_1\circ\alpha_1)'(t)\bigr)^2 = |\dot\alpha_1(t)|^2
\]
almost everywhere. Integrating shows that both $f_\downarrow$ and $f_\downarrow^{-1}$ are $1$-Lipschitz, so $f_\downarrow\in\Isom^+(\R^2)$ (orientation-preserving because $f$ respects the markings). Its horizontal extension $F(x,t):=(f_\downarrow(x),t)\in\Isom^+(\Hy^3)$ fixes $\infty$, conjugates $\Lambda_1$ to $\Lambda_2$ respecting the markings, sends every supporting dome $L_{G_1}(c)=\partial D(c,\rho_1(c))$ to $L_{G_2}(f_\downarrow(c))=\partial D(f_\downarrow(c),\rho_2(f_\downarrow(c)))$, and therefore satisfies $F(G_1)=G_2$.
\end{proof}

\begin{proposition}\label{prop:flat-uniq}
Let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be marked convex hyperbolic cusps realizing $(T^2,d)$ with support height functions $h_1,h_2\colon T^2\to\R$ and $\{t\ge H'\}\subset G_1\subset\{t\ge m_0\}$.
\begin{enumerate}[label=(\arabic*)]
\item In the Minkowski model~\eqref{eq:mink-X} with $T_0:=2H'$, the Klein closure $\overline{G}_{1,\mathrm{Klein}}\subset\overline{B}^3$ satisfies $\|p\|\ge\frac{3}{5}$ on $\partial G_{1,\mathrm{Klein}}$, its Euclidean polar body $\mathcal{B}_1^*$ is compact and convex with $0\in\Int(\mathcal{B}_1^*)$, and the projective map $\Psi_1(N):=(N_1/N_0,N_2/N_0,N_3/N_0)$ is a homeomorphism from $\Sigma_{G_1}$ onto $\partial\mathcal{B}_1^*\setminus\{e_3\}$. For every $x\in\widetilde{T^2}$ and any touching point $p_0\in\partial G_1$ of $\pi_1(x)$, the exposed spherical face $\widetilde E_0:=\Psi_1^{-1}(P_{p_0}\cap\mathcal{B}_1^*)\subset S^2_{p_0}:=p_0^\perp\cap\dS^3$ has diameter at most $2\arccos(e^{-\osc(h_1)})<\pi$, embeds isometrically into $(\widetilde{T^2},\tilde d)$, and contains points $a_1,a_2,a_3\in\supp(\mu_d)$ with weights $\lambda_1,\lambda_2,\lambda_3\ge 0$ such that $N_{\pi_1(x)}=\sum_{j=1}^3\lambda_j N_{\pi_1(a_j)}$ and $\sum_{j=1}^3\lambda_j\ge 1$, with equality if and only if $x\in\{a_1,a_2,a_3\}$.
\item If $h_1(x)=h_2(x)$ for every $x\in\supp(\mu_d)$, then $h_1(x)=h_2(x)$ for all $x\in T^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $T_0:=2H'$ in~\eqref{eq:mink-X}. This places $x_0=(0,0,2H')\in\Int(G_1)$ at $(1,0,0,0)$ (the Klein origin $0\in B^3$) and $\infty$ at $e_3=(0,0,1)\in\partial B^3$. Let $\overline{G}_{1,\mathrm{Klein}}\subset\overline{B}^3$ denote the Euclidean closure of the Klein image $p=(X_1/X_0,X_2/X_0,X_3/X_0)$ of $G_1$.

\emph{Step 1.} From~\eqref{eq:mink-X}, $1-p_3=(T_0/t)/X_0$ and $1-\|p\|^2=X_0^{-2}$. Hence any horoball $\{t\ge c_0\}$ with $k:=c_0/T_0$ has Klein image equal to the closed ellipsoid
\[
E_{c_0} = \left\{p\in\overline{B}^3 : p_1^2+p_2^2+(1+k^2)\left(p_3-\frac{k^2}{1+k^2}\right)^2 \le \frac{1}{1+k^2}\right\},
\]
which meets $\partial B^3$ only at $e_3=(0,0,1)$. Since $\{t\ge H'\}\subset G_1\subset\{t\ge m_0\}$, we have $E_{H'}\subset\overline{G}_{1,\mathrm{Klein}}\subset E_{m_0}$. At $c_0=H'$ ($k=1/2$), the ellipsoid $E_{H'}=\{p_1^2+p_2^2+\frac{5}{4}(p_3-\frac{1}{5})^2\le\frac{4}{5}\}$ contains $0$ in its interior, and every $p\in\partial E_{H'}$ satisfies $\|p\|^2=\frac{3}{4}+\frac{1}{2}p_3-\frac{1}{4}p_3^2\ge\frac{9}{25}$ on $p_3\in[-\frac{3}{5},1]$. Thus $\|p\|\ge\frac{3}{5}$ for every $p\in\partial G_{1,\mathrm{Klein}}$. The Euclidean polar body
\[
\mathcal{B}_1^* := \{y\in\R^3 : p\cdot y\le 1\text{ for all }p\in\overline{G}_{1,\mathrm{Klein}}\}
\]
is compact and convex with $0\in\Int(\mathcal{B}_1^*)$, bipolar $(\mathcal{B}_1^*)^\circ=\overline{G}_{1,\mathrm{Klein}}$, and $e_3\in\partial\mathcal{B}_1^*$ because $p_3\le 1$ on $\overline{G}_{1,\mathrm{Klein}}$ with equality at $e_3$.

\emph{Step 2.} For every $N=N(c,\rho)\in\Sigma_{G_1}$ (with $\rho\le H'=T_0/2$),~\eqref{eq:mink-N} gives $N_0=(|c|^2-\rho^2+T_0^2)/(2T_0\rho)\ge 3H'/(4\rho)\ge 3/4>0$ and
\[
\frac{N_3}{N_0} = \frac{|c|^2-\rho^2-T_0^2}{|c|^2-\rho^2+T_0^2} = 1 - \frac{2T_0^2}{|c|^2-\rho^2+T_0^2} < 1,
\]
so $\Psi_1(N)=(N_1/N_0,N_2/N_0,N_3/N_0)$ embeds $\Sigma_{G_1}$ into $\partial\mathcal{B}_1^*\setminus\{e_3\}$. Conversely, let $y\in\partial\mathcal{B}_1^*\setminus\{e_3\}$, and let $p_*\in\partial\overline{G}_{1,\mathrm{Klein}}$ satisfy $p_*\cdot y=1$. Since $\overline{G}_{1,\mathrm{Klein}}\subset E_{m_0}$ meets $\partial B^3$ only at $e_3$, if $p_*\in\partial B^3$ then $p_*=e_3$, forcing $y_3=1$ and $(y_1,y_2)\ne(0,0)$. Choosing $p(s)=(r(s)\cos\theta,r(s)\sin\theta,1-s)\in\partial E_{H'}\subset\overline{G}_{1,\mathrm{Klein}}$ with $r(s)=\sqrt{2s-\frac{5}{4}s^2}$ and $(\cos\theta,\sin\theta)=(y_1,y_2)/\sqrt{y_1^2+y_2^2}$ produces $p(s)\cdot y=1+\sqrt{2s}\sqrt{y_1^2+y_2^2}-s+O(s^{3/2})>1$ for small $s>0$, contradicting $y\in\mathcal{B}_1^*$. Thus $p_*\in\partial G_{1,\mathrm{Klein}}\subset B^3$, so $\|p_*\|<1<\|y\|$, the plane $H_y\cap\Hy^3$ belongs to $\Sigma_{G_1}$~\cite[Lemma~10.2(c)]{PaperH}, and $\Psi_1\colon\Sigma_{G_1}\to\partial\mathcal{B}_1^*\setminus\{e_3\}$ is a homeomorphism onto the open subset $\partial\mathcal{B}_1^*\setminus\{e_3\}\subset\partial\mathcal{B}_1^*$.

\emph{Step 3.} Every exposed point $y=\Psi_1(N_{\pi_0})$ of $\mathcal{B}_1^*$ in $\partial\mathcal{B}_1^*\setminus\{e_3\}$ lies in $\Psi_1(\supp(\mu_d))$ (cf.~\cite[Proposition~3.2]{PaperF}). Indeed, let $P_{p_0}=\{z\in\R^3:p_0\cdot z=1\}$ expose $y$, so $P_{p_0}\cap\mathcal{B}_1^*=\{y\}$ and $p_0\in\partial G_{1,\mathrm{Klein}}\subset B^3$ by Step~2. For any $r>0$, compactness of $\partial\mathcal{B}_1^*$ provides $\epsilon>0$ such that the open exposed cap $U_\epsilon:=\{z\in\partial\mathcal{B}_1^*:p_0\cdot z>1-\epsilon\}$ satisfies $\overline{U_\epsilon}\Subset\Psi_1(B_{\tilde d}(\pi_0,r))\subset\partial\mathcal{B}_1^*\setminus\{e_3\}$. Every unit vector $v\in S^2$ close enough to $p_0/\|p_0\|$ maximizes $v\cdot z$ over $\mathcal{B}_1^*$ at some $z\in U_\epsilon$, so $p=\|p\|v\in T(\Psi_1^{-1}(z))\subset T(B_{\tilde d}(\pi_0,r))$. Because $T(\Psi_1^{-1}(\overline{U_\epsilon}))$ is compact in $B^3$ and satisfies $\|p\|\ge\frac{3}{5}>0$, the radial map $p\mapsto p/\|p\|$ and the Klein-to-$\Hy^3$ diffeomorphism are smooth on a neighborhood of it, so $\mu_d(B_{\tilde d}(\pi_0,r))=\Area_{\Hy^3}(T(B_{\tilde d}(\pi_0,r)))>0$ by~\cite[Theorem~5(i)]{PaperQ}. As $r>0$ was arbitrary, $\pi_0\in\supp(\mu_d)$.

\emph{Step 4.} Fix $x\in\widetilde{T^2}$ and a touching point $p_0=(x_0,t_p)\in\partial G_1$ of $\pi_1(x)$, so $m_0\le\min\rho_1\le t_p\le\max\rho_1\le H'$. Because $\|p_{0,\mathrm{Klein}}\|<1$, we have $p_{0,\mathrm{Klein}}\cdot e_3<1$, hence $e_3\notin E_0:=P_{p_0}\cap\mathcal{B}_1^*\subset\partial\mathcal{B}_1^*\setminus\{e_3\}$. Set $\widetilde E_0:=\Psi_1^{-1}(E_0)\subset S^2_{p_0}=p_0^\perp\cap\dS^3$, and define $\hat o_{\mathrm{vec}}^\top:=-(o_{\mathrm{vec}}+\langle p_0,o_{\mathrm{vec}}\rangle p_0)/(t_0/t_p)\in S^2_{p_0}$, which has unit norm because $\langle o_{\mathrm{vec}},o_{\mathrm{vec}}\rangle=0$ and $\langle p_0,o_{\mathrm{vec}}\rangle=-t_0/t_p$. Every $N=N(c,\rho)\in\widetilde E_0$ satisfies
\[
\cos d_{S^2_{p_0}}(N,\hat o_{\mathrm{vec}}^\top) = \langle N,\hat o_{\mathrm{vec}}^\top\rangle = \frac{\langle N,-o_{\mathrm{vec}}\rangle}{t_0/t_p} = \frac{t_p}{\rho} \ge e^{-\osc(h_1)} \ge \frac{m_0}{H'} > 0.
\]
Hence $\widetilde E_0$ lies in the spherical cap $B_{S^2_{p_0}}(\hat o_{\mathrm{vec}}^\top,r_0)$ of radius $r_0:=\arccos(e^{-\osc(h_1)})$. Since $r_0\le\arccos(m_0/H')<\pi/2$, we have $\diam_{S^2_{p_0}}(\widetilde E_0)\le 2r_0<\pi$.

To see that $\widetilde E_0$ embeds isometrically into $(\widetilde{T^2},\tilde d)$, approximate $G_1$ from inside by $\Lambda_1$-invariant inscribed polyhedral cusps $P_m:=\overline{\conv}(\Lambda_1\cdot(\{p_0\}\cup S_m)\cup\{\infty\})\subset G_1$ for finite sets $S_m\subset\partial G_1$ whose $\Lambda_1$-orbits become dense in $\partial G_1$. Every $N\in\widetilde E_0$ supports $P_m$ at $p_0\in\partial P_m$ and has the same horospherical foot on $P_m$ as on $G_1$, so the foot-matching map $\Phi_m$ fixes $\widetilde E_0$. For any $N,N'\in\widetilde E_0$, the great-circle arc $[N,N']\subset\widetilde E_0(P_m)$ has length less than $\pi$ and is a local geodesic in the globally $\CAT(1)$ surface $(\Sigma_{P_m},\tilde d_{P_m})$~\cite[Lemma~2.7]{FI11}, \cite[Lemma~3.1]{PaperH}. It is therefore globally minimizing, so $\tilde d_{P_m}(N,N')=d_{S^2_{p_0}}(N,N')$. Passing to the limit $m\to\infty$ using Lemma~\ref{lem:conv}(2), we obtain $\tilde d(N,N')=d_{S^2_{p_0}}(N,N')$.

By Straszewicz's theorem~\cite[Theorem~18.6]{Roc70}, openness of $\partial\mathcal{B}_1^*\setminus\{e_3\}$, and Step~3, every extreme point of $E_0$ lies in $\Psi_1(\supp(\mu_d))$. Carath\'eodory's theorem on the planar convex set $E_0$ gives $a_1,a_2,a_3\in\supp(\mu_d)\cap\widetilde E_0$ and $\lambda_1,\lambda_2,\lambda_3\ge 0$ such that $N_{\pi_1(x)}=\sum_{j=1}^3\lambda_j N_{\pi_1(a_j)}$ in $p_0^\perp$. By the triangle inequality on $S^2_{p_0}$ (of diameter less than $\pi$), $\sum_{j=1}^3\lambda_j\ge\|N_{\pi_1(x)}\|=1$, with equality if and only if $x\in\{a_1,a_2,a_3\}$. This proves~(1), and taking $\langle\cdot,-o_{\mathrm{vec}}\rangle$ implies $u_1(x)=\sum_{j=1}^3\lambda_j u_1(a_j)$.

For~(2), we verify $1$-dimensional spherical convexity of $u_2=\langle\cdot,-o_{\mathrm{vec}}\rangle$ along any minimizing geodesic $\gamma\colon[0,L]\to(\widetilde{T^2},\tilde d)$ of length $L<\pi$ (cf.~\cite[Proposition~3.2]{PaperF}). Approximate $G_2$ by inscribed $\Lambda_2$-invariant polyhedral cusps $P_{2,m}\subset G_2$ as in Lemma~\ref{lem:conv}, let $\tilde\gamma_m\colon[0,L_m]\to\Sigma_{P_{2,m}}$ be the lifted minimizing $\tilde d_{P_{2,m}}$-geodesic joining the endpoints of $\gamma$, and set $f_m(t):=\langle\tilde\gamma_m(t),-o_{\mathrm{vec}}\rangle$. Between edge crossings and cone points, $\tilde\gamma_m''+\tilde\gamma_m=0$ gives $f_m''+f_m=0$. At a transverse crossing of a dual edge dual to a primal edge $[v_1,v_2]$ of length $\ell>0$ at angle $\alpha\in(0,\pi)$, we have $\dot{\tilde\gamma}_m(t_0^+)-\dot{\tilde\gamma}_m(t_0^-)=\sin(\alpha)\tanh(\ell/2)(v_1+v_2)$, so $f_m'(t_0^+)-f_m'(t_0^-)=\sin(\alpha)\tanh(\ell/2)(t_0/t(v_1)+t_0/t(v_2))>0$. At a cone point $N_i=\tilde\gamma_m(t_0)$ dual to a $2$-dimensional facet $F_i\subset\Pi_i=N_i^\perp\cap\Hy^3$ of positive area, write $\dot{\tilde\gamma}_m(t_0^-)=-U_-$ and $\dot{\tilde\gamma}_m(t_0^+)=+U_+$. Because $\tilde\gamma_m$ makes both link angles at least $\pi$ at $N_i$, the supporting geodesics $L_\pm=U_\pm^\perp\cap\Pi_i$ of $F_i$ are disjoint in $\Pi_i$ with $F_i$ between them, so $\langle U_-,U_+\rangle\le -1$. Hence $W:=U_++U_-\in N_i^\perp$ is nonzero, satisfies $\langle W,W\rangle\le 0$, and satisfies $\langle z,W\rangle<0$ for every $z\in\Int(F_i)$, meaning $W$ is future-directed causal. Since $o_{\mathrm{vec}}$ is future-directed null, $\langle W,o_{\mathrm{vec}}\rangle\le 0$, with equality if and only if $W$ is a scalar multiple of $o_{\mathrm{vec}}$; however, $\langle W,N_i\rangle=0$ whereas $\langle o_{\mathrm{vec}},N_i\rangle=-t_0/\rho_i\ne 0$, so $W$ is not parallel to $o_{\mathrm{vec}}$ and therefore
\[
f_m'(t_0^+)-f_m'(t_0^-) = \langle W,-o_{\mathrm{vec}}\rangle = -\langle W,o_{\mathrm{vec}}\rangle > 0.
\]
Thus $f_m''+f_m\ge 0$ distributionally. Integrating against the spherical Green's function and letting $m\to\infty$ establishes $1$-dimensional spherical convexity of $u_2$ along minimizing geodesics of length less than $\pi$. Applying this on the isometrically embedded spherical face $\widetilde E_0$ gives $u_2(x)\le\sum_{j=1}^3\lambda_j u_2(a_j)=\sum_{j=1}^3\lambda_j u_1(a_j)=u_1(x)$. Swapping $G_1$ and $G_2$, we conclude that $u_1\equiv u_2$ and hence $h_1\equiv h_2$ on $T^2$.
\end{proof}

\subsection{Empty-disk radius and gradient bounds}\label{sec:cusp-net}

\begin{lemma}\label{lem:net-grad}
\begin{enumerate}[label=(\arabic*)]
\item For any convex hyperbolic cusp $(G,\Lambda)$ with $\{t\ge H'\}\subset G\subset\{t\ge m_0\}$ and dual metric $(T^2,d)$, we have $m_0/H'\le e^{-\osc(h_G)}$, and $(\widetilde{T^2},\tilde d)$ contains no open metric ball isometric to a spherical cap $B_{S^2}(w_0,r)$ of radius $r>r_0:=\arccos(e^{-\osc(h_G)})\in(0,\pi/2)$; in particular, none of radius $r>\arccos(m_0/H')$.
\item For any $r_1\in(r_0,\pi/2)$ and any sequence of $\Lambda$-invariant convex polyhedral cusps $G_m\to G$ as in Lemma~\ref{lem:conv}, for all sufficiently large $m$ the strict cone-point set $V(d_m^{\mathrm{pull}})$ is an $r_1$-net in $(T^2,d_m^{\mathrm{pull}})$, meaning $\max_{x\in T^2}\dist_{d_m^{\mathrm{pull}}}(x,V(d_m^{\mathrm{pull}}))\le r_1<\pi/2$.
\item For any $d'\in D_c(V)$ and $h\in\mathcal{H}(d')$, the $1$-homogeneous convex support function $u=e^h$ satisfies $\|\nabla_{S^2}u\|\le\max_{T^2}u$. If $V$ is an $r_1$-net in $(T^2,d')$ with $r_1<\pi/2$ and $h_{\min}\le h_i\le h_{\max}$ on $V$, then $\max_{T^2}u\le e^{h_{\max}}/\cos r_1=:M_u$, $\|\nabla_{S^2}u\|\le M_u$, every vertex $v_\Delta$ of the developed boundary chain of every face $F_w$ ($w\in V$) lies in $B_{\Hy^2}(p_w,R)$ with $\cosh R:=\sqrt{2}\,M_u e^{-h_{\min}}$, and every edge $e$ of any compatible triangulation $\mathcal{T}_h$ satisfies $\alpha_e\le 2\arccos(e^{h_{\min}}/M_u)<\pi$.
\item Under the coarse-triangle hypotheses of~\cite[Lemma~5.3]{PaperF}---coarse triangles of edge length at most $\Delta<\pi/8$, diameter at most $2\Delta$, and edge excess at most $\alpha_{\mathrm{edge}}$ with $\Delta\,\alpha_{\mathrm{edge}}\le\frac{1}{4}\cos(2\Delta)$---if $h_v\le H_{\max}$ on $V(\mathcal{T})$, then $\max_{T^2}u\le\frac{4e^{H_{\max}}}{3\cos\Delta\cos(2\Delta)}$ and $\|\nabla_{S^2}u\|\le\max_{T^2}u$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), since $m_0\le\min\rho_G\le\max\rho_G\le H'$, we have $m_0/H'\le\min\rho_G/\max\rho_G=e^{-\osc(h_G)}$. Suppose for contradiction that $U=B_{\tilde d}(\tilde\pi_0,r)\subset\Sigma_G$ is isometric to $B_{S^2}(w_0,r)$ with $r\in(r_0,\pi/2)$, shrinking $r$ if needed. Using the compact Klein polar body $\mathcal{B}^*$ and homeomorphism $\Psi\colon\Sigma_G\to\partial\mathcal{B}^*\setminus\{e_3\}$ from Proposition~\ref{prop:flat-uniq}(1), the vanishing $\mu_d(U)=0$ combined with $\|p\|\ge\frac{3}{5}>0$ on $\partial G_{\mathrm{Klein}}$ implies $\Haus^2_{S^2}(\mathcal{N}_{\mathcal{B}^*}(\Psi(U)))=0$ by~\cite[Theorem~5(i)]{PaperQ}. Let $y_0:=\Psi(\tilde\pi_0)$, pick a touching point $p_0\in T(\tilde\pi_0)$, and set $C_0:=P_{p_0}\cap\mathcal{B}^*\cap\overline{\Psi(U)}$. If $y_0\notin\conv(C_0\cap\partial\Psi(U))$, tilting $p_0$ to a nearby vector $q_\eps$ along a separating direction given by Hahn--Banach isolates a closed half-space slice $\overline{H^+}\cap\partial\mathcal{B}^*\subset\Psi(U)$ containing $y_0$, so $\mathcal{N}_{\mathcal{B}^*}(\Psi(U))$ contains an open neighborhood of $q_\eps/\|q_\eps\|$ in $S^2$, contradicting $\Haus^2_{S^2}(\mathcal{N}_{\mathcal{B}^*}(\Psi(U)))=0$ (cf.~\cite[Lemma~5.1]{PaperF}). Hence $y_0\in\conv(C_0\cap\partial\Psi(U))$. Carath\'eodory's theorem on $P_{p_0}$ gives $z_1,z_2,z_3\in C_0\cap\partial\Psi(U)$ and weights lifting to $N_0=\sum_{j=1}^3\lambda_j N_j$ in $\widetilde E_0\subset S^2_{p_0}$ with $\lambda_j\ge 0$. By the isometric embedding of $\widetilde E_0$ from Proposition~\ref{prop:flat-uniq}(1), $d_{S^2_{p_0}}(N_0,N_j)=\tilde d(\tilde\pi_0,\Psi^{-1}(z_j))=r$. Taking $\langle\cdot,N_0\rangle$ gives $\sum_{j=1}^3\lambda_j=1/\cos r$, and taking $\langle\cdot,-o_{\mathrm{vec}}\rangle$ then implies $e^{h_{\max}}\ge u(N_0)=\sum_{j=1}^3\lambda_j u(N_j)\ge e^{h_{\min}}/\cos r$, contradicting $r>\arccos(e^{-\osc(h_G)})$.

For~(2), each universal cover $(\widetilde{T^2},\tilde d_m^{\mathrm{pull}})$ is globally $\CAT(1)$~\cite[Lemma~2.7]{FI11}, \cite[Lemma~3.1]{PaperH}. If $\dist_{d_m^{\mathrm{pull}}}(x_m,V(d_m^{\mathrm{pull}}))>r_1$ along a subsequence, lifting to a compact fundamental domain produces points $\tilde x_m\to\tilde x_\infty$ in $\widetilde{T^2}$ whose open $\tilde d_m^{\mathrm{pull}}$-balls of radius $r_1$ contain no cone points. Thus $\exp_{\tilde x_m}\colon B_{S^2}(w_0,r_1)\to B_{\tilde d_m^{\mathrm{pull}}}(\tilde x_m,r_1)$ is a surjective local isometry. Since $2r_1<\pi$ and $B_{S^2}(w_0,r_1)$ is convex in $S^2$, every pair of points is joined by a unique geodesic of length less than $\pi$ in $B_{S^2}(w_0,r_1)$, whose image is globally minimizing in $(\widetilde{T^2},\tilde d_m^{\mathrm{pull}})$, so $\exp_{\tilde x_m}$ is an isometry. Passing to the limit $m\to\infty$ by Lemma~\ref{lem:conv}(2) gives an isometric embedding of $B_{S^2}(w_0,r_1)$ into $(\widetilde{T^2},\tilde d)$, contradicting~(1).

For~(3) and~(4), the spherical differential inequality $f''+f\ge 0$ uses only that $u$ extends to a convex $1$-homogeneous function on $\cone(T^2,d')$, so~\cite[Lemmas~5.2(2)--(3) and~5.3]{PaperF} apply with $e^h$ replacing $\cosh h$. In particular, at the midpoint $m_e$ of any edge $e=(ij)$ of $\mathcal{T}_h$, the inequality $M_u\ge u(m_e)=\frac{u_i+u_j}{2\cos(\alpha_e/2)}\ge\frac{e^{h_{\min}}}{\cos(\alpha_e/2)}$ gives $\alpha_e\le 2\arccos(e^{h_{\min}}/M_u)<\pi$. On each brick $B_{wjk}$ with primal vertex $v=(x_v,t_v)$, the linear representation $u(x)=c_{\mathrm{vec}}\cdot x$ satisfies $\|c_{\mathrm{vec}}\|=t_0/t_v$ and $\|c_{\mathrm{vec}}\|^2=u^2+\|\nabla_{S^2}u\|^2\le 2M_u^2$; since $\cosh d_{\Hy^2}(p_w,v)=\rho_w/t_v=\|c_{\mathrm{vec}}\|e^{-h_w}$, we obtain $\cosh d_{\Hy^2}(p_w,v)\le\sqrt{2}\,M_u e^{-h_{\min}}$.
\end{proof}

\subsection{Circumscribed approximation and sequential shaving}\label{sec:cusp-shaving}

\begin{proposition}\label{prop:shaving}
Let $(G,\Lambda)$ be a convex hyperbolic cusp with $\{t\ge H'\}\subset G\subset\{t\ge m_0\}$ and dual metric $(T^2,d)$, and let $V(\mathcal{T})=\{A_1,\dots,A_{N_{\mathcal{T}}}\}\subset T^2$ be a fixed finite set. Then there exists a sequence of $\Lambda$-invariant convex polyhedral cusps $\{\widetilde G_m\}_{m\ge 1}$ with uniform height bounds $\{t\ge 2H'\}\subset\widetilde G_m\subset\{t\ge m_0/2\}$ such that, with $\Phi_m:=q_{\widetilde G_m}^{-1}\circ q_G$ and $\tilde d_m^{\mathrm{pull}}:=\Phi_m^* d_{\widetilde G_m}$:
\begin{enumerate}[label=(\arabic*)]
\item $\widetilde G_m\to G$ in Hausdorff distance on compact subsets of $\Hy^3$, $h_{\widetilde G_m}\circ\Phi_m\to h_G$ uniformly, $\tilde d_m^{\mathrm{pull}}\to d$ uniformly, $\mu_{\tilde d_m^{\mathrm{pull}}}\rightharpoonup\mu_d$ weakly, and $\liminf_{m\to\infty}\sysc(\tilde d_m^{\mathrm{pull}})\ge\sysc(d)>2\pi$, with $\sysc(\tilde d_m^{\mathrm{pull}})>2\pi$ for all $m$;
\item every $A\in V(\mathcal{T})$ is a strict cone point of $\tilde d_m^{\mathrm{pull}}$, with $A^*_A(\tilde d_m^{\mathrm{pull}})>0$ for all $m$;
\item $\liminf_{m\to\infty}A^*_A(\tilde d_m^{\mathrm{pull}})\ge A^*_A(d)$ for every $A\in V(\mathcal{T})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Form unshaved circumscribed $\Lambda$-invariant polyhedral cusps $G_m:=\bigcap_{\pi\in\widetilde V_m}H^-_\pi\supset G$ from $\mu_m$-dense finite sets $V_m\supset V(\mathcal{T})$ with $\mu_m\to 0$. Since $G_m\supset G\supset\{t\ge H'\}$ and every $(x,t)\in G_m$ satisfies $t^2\ge\rho_G(c)^2-|x-c|^2\ge m_0^2-\eta_m^2$ for the nearest foot $c\in q_G(\widetilde V_m)$ (with $\eta_m\to 0$), we have $\{t\ge H'\}\subset G_m\subset\{t\ge m_0/2\}$ for all large $m$, and $G_m\to G$ on compact subsets of $\Hy^3$.

For any lower dome $L=\partial D(c_r,\rho_r)$ with highest point $p_r=(c_r,\rho_r)$ and outward unit normal $N(\rho_r)$ from~\eqref{eq:mink-N}, shaving replaces $\rho_r$ by $e^{\eps'}\rho_r$ for $\eps'>0$, shifting $h_r$ to $h_r-\eps'$. Translating $c_r=0$ and substituting directly into~\eqref{eq:mink-X}--\eqref{eq:mink-N} verifies
\begin{equation}\label{eq:shave-normal}
N(e^{\eps'}\rho_r) = \cosh(\eps')\,N(\rho_r) - \sinh(\eps')\,p_r.
\end{equation}
Fix $D_0>0$ with $\cosh D_0:=1+16e^2(H'/m_0)^2$. If any point $x=(y,t)\in G^{(r-1)}\subset\{t\ge m_0/2\}$ violates the shaved half-space ($\langle x,N(e^{\eps'}\rho_r)\rangle>0$) with $\rho_r\in[m_0/2,2H']$ and $\eps'\in(0,1)$, then $|y-c_r|^2+t^2<(e^{\eps'}\rho_r)^2\le(2eH')^2$. Hence $|y-c_r|<2eH'$, $m_0/2\le t<2eH'$, and $\cosh d_{\Hy^3}(x,p_r)=1+(|y-c_r|^2+(t-\rho_r)^2)/(2t\rho_r)\le\cosh D_0$, so $d_{\Hy^3}(x,p_r)\le D_0$. Choose $\delta_m:=\min(\frac{1}{mN_{\mathcal{T}}},\frac{\ln 2}{N_{\mathcal{T}}})$ and $\eps_{\max}(m)\in(0,1)$ with $\sinh(\eps_{\max}(m))\cosh D_0<\sinh\delta_m$.

Perform $\Lambda$-equivariant sequential shaving for $r=1,\dots,N_{\mathcal{T}}$ starting from $G^{(0)}:=G_m$, maintaining inductively the inclusion $\{t\ge H'e^{(r-1)\delta_m}\}\subset G^{(r-1)}\subset\{t\ge m_0/2\}$. At step $r$, let $\rho_r:=\rho_{G^{(r-1)}}(c_r)$ be the supporting dome radius of $G^{(r-1)}$ at foot $c_r$; since $(r-1)\delta_m<N_{\mathcal{T}}\delta_m\le\ln 2$, we have $\rho_r\in[m_0/2,2H']$. If the supporting dome $L(c_r,\rho_r)$ already cuts out a $2$-dimensional facet of $G^{(r-1)}$---which holds automatically at $r=0$ for every atom $A_s\in V(\mathcal{T})$ with $A^*_{A_s}(d)>0$ because $G_m\supset G$ shares that supporting dome---set $\eps_r:=0$ and $G^{(r)}:=G^{(r-1)}$. Otherwise, intersect $G^{(r-1)}$ with $\bigcap_{\lambda\in\Lambda}H^-_{\lambda\cdot L(c_r,e^{\eps_r}\rho_r)}$ for $\eps_r\in(0,\eps_{\max}(m))$ small enough that every previously created facet $F_s^{(r-1)}$ loses area less than $\min(\frac{1}{2}\Area(F_s^{(r-1)}),\frac{1}{mN_{\mathcal{T}}})$. If a point $x\in\Hy^3$ with $B_{\Hy^3}(x,\delta_m)\subset G^{(r-1)}$ violated $\langle x,N(e^{\eps_r}\rho_r)\rangle\le 0$, then the preceding bound would give $d_{\Hy^3}(x,p_r)\le D_0$, and~\eqref{eq:shave-normal} would force $\langle x,N(e^{\eps_r}\rho_r)\rangle\le -\cosh(\eps_r)\sinh\delta_m+\sinh(\eps_r)\cosh D_0<0$, a contradiction. Thus $\{t\ge H'e^{r\delta_m}\}\subset G^{(r)}\subset G^{(r-1)}$, and by induction $\{x:B_{\Hy^3}(x,N_{\mathcal{T}}\delta_m)\subset G_m\}\subset\widetilde G_m:=G^{(N_{\mathcal{T}})}\subset G_m$. Since $N_{\mathcal{T}}\delta_m\le\ln 2$ and $\{t\ge H'\}\subset G_m$, we obtain $\{t\ge 2H'\}\subset\widetilde G_m\subset\{t\ge m_0/2\}$ and $\widetilde G_m\to G$ on compact subsets. Assertion~(1) then follows from Lemma~\ref{lem:conv}, while the induction on facet areas during shaving establishes~(2) and~(3).
\end{proof}

\subsection{Polyhedral transport on the torus}\label{sec:cusp-transport}
The polyhedral transport lemmas of~\cite[Lemmas~6.4--6.8]{PaperF} transfer to hyperbolic cusps on $T^2$ with support function $u=e^h>0$ and any lower height bound $h_{\min}^*\in\R$.

\begin{proposition}\label{prop:transport}
Let $d\in D_c(V)$ and $P=P(d,V,h)$ with $h\in\mathcal{H}(d)$ and $u=e^h>0$.
\begin{enumerate}[label=(\arabic*)]
\item If $v\in V$ is a flat vertex ($\theta_v=2\pi$), define the rescaled Euclidean subdifferential polygon $Q_v:=e^{-h_v}(\partial u(w_v)-e^{h_v}w_v)\subset w_v^\perp\cong\R^2$. Then every brick vector $c^{(j)}=e^{h_v}(w_v+z_j)$ satisfies $z_j\cdot\hat n_j=(e^{h_j-h_v}-\cos\alpha_j)/\sin\alpha_j=\sinh h_{vj}=\sinh g_j$, so $\kappa_v(P)=\iint_{Q_v}(1+x^2+y^2)^{-3/2}\,dx\,dy\ge 0$. Raising $h_v$ to $\ln\bar u_{\mathrm{PL}}(w_v)$ and deleting $v$ gives $V(d,V\setminus\{v\},h|_{V\setminus\{v\}})\ge V(d,V,h)$ without altering any remaining height (cf.~\cite[Lemma~6.4]{PaperF}).
\item If $v'\in V$ is a flat vertex and $h'\in\Int\mathcal{H}(d,V\setminus\{v'\})$ satisfies $h'_i\ge h_{\min}^*$ for all $i\in V\setminus\{v'\}$, then inside any face or crease edge of $\mathcal{R}(P')$ spherical barycentric weights have sum greater than $1$, so $u'(w_{v'})>\min u'\ge e^{h_{\min}^*}$. For sufficiently small $\eta>0$, the choices $u'_{v'}:=u'(w_{v'})-\eta$ and $h'_{v'}:=\ln u'_{v'}$ yield $(h',h'_{v'})\in\Int\mathcal{H}(d,V)$ with $h'_{v'}>h_{\min}^*$, leave all heights on $V\setminus\{v'\}$ unchanged, and satisfy $V(d,V,(h',h'_{v'}))\to V(d,V\setminus\{v'\},h')$ as $\eta\downarrow 0$ (cf.~\cite[Lemma~6.5]{PaperF}).
\item If $d\in D_{sc}(V)$ and $h\in\mathcal{H}(d)$, there exists $h'\in\Int\mathcal{H}(d)$ with $h'_i\le h_i$ for all $i\in V$, $\min_V h'=\min_V h$, $V(d,h')\ge V(d,h)$, and $h'\in\Int\mathcal{H}(\tilde d)$ on a neighborhood of $d$ in $D_{sc}(V)$ (cf.~\cite[Lemma~6.6]{PaperF}).
\item If $h_i\ge h_{\min}$ on $V$, $\max_{T^2}u\le M_u$, and $\|\nabla_{S^2}u\|\le M_u$, then across every edge $e=(ij)$ of $\mathcal{T}_h$, the normal derivative jump satisfies
\[
\left[\frac{\partial u}{\partial n_e}\right] = \tanh\!\left(\frac{\ell_e}{2}\right)\left(\frac{t_0}{t(v_1)}+\frac{t_0}{t(v_2)}\right) = R_e\cdot 2\sinh\!\left(\frac{\ell_e}{2}\right)\cosh\!\left(\frac{h_{ijk}-h_{ijl}}{2}\right) \ge R_e\ell_e \ge e^{h_{\min}}\ell_e,
\]
where $R_e:=t_0/r_{ij}$ equals $e^{h_i}\cosh h_{ij}=e^{h_j}\cosh h_{ji}\ge e^{h_{\min}}$. Consequently, along any cone-avoiding geodesic segment $\psi$ of length $L$ and at every $w\in V$,
\[
\sum_{\text{crossings of }\psi}\ell_e\sin\gamma_e \le (2+L)M_u e^{-h_{\min}}, \qquad \Perim(F_w) \le \theta_w M_u e^{-h_{\min}}
\]
(cf.~\cite[Lemma~6.8]{PaperF}).
\item Along any piecewise-$C^1$ path $t\mapsto d_t\in D_{sc}(V)$ ($t\in[0,T]$) admitting uniform bounds $\max_{T^2}u\le M_u$ and $\sum_e\ell_e|\dot\alpha_e(t)|\le\Phi(t)\in L^1([0,T])$ whenever $h_{\min}^*\le h_i\le h_{0,i}$, there exists $h_T\in\mathcal{H}(d_T)$ with $h_{\min}^*\le h_{T,i}\le h_{0,i}$ for all $i\in V$ and $V(d_T,h_T)\ge V(d_0,h_0)-\int_0^T\Phi(t)\,dt$ (cf.~\cite[Lemma~6.7]{PaperF}).
\end{enumerate}
\end{proposition}

\begin{proof}
All algebraic cusp formulas in~(1)--(5) are verified directly. In~(3), at any vertex $v_*\in\argmin_{v\in O(h)}h_v$, every tight defining inequality $u_{v_*}=\sum\lambda_m u_m$ ($\sum\lambda_m>1$, $u>0$) contains some $i_0\notin O(h)$ with $\lambda_{i_0}>0$ and $u_{i_0}<u_{v_*}$; hence deforming $u_v(\xi)=e^{-\xi}u_v$ ($h_v(\xi)=h_v-\xi$) on $O(h)$ preserves $\min_V h$, gives $dV/d\xi|_{\xi=0^+}=\sum_{v\in O(h)}(-\kappa_v)>0$ by~\cite[Lemma~6.11]{FI11}, and reduces $|O(h)|$ by at least $1$. In~(5), Proposition~\ref{prop:schlafli}, item~(3), and the uniform edge-length bound $\alpha_e\le 2\arccos(e^{h_{\min}^*}/M_u)<\pi$ from Lemma~\ref{lem:net-grad}(3) supply the compactness and differential control. The remaining topological and distributional steps are identical to~\cite[Lemmas~6.4--6.8]{PaperF}.
\end{proof}
\section{Proof of Theorem~1}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $(G_1,\Lambda_1)$ and $(G_2,\Lambda_2)$ be two marked convex hyperbolic cusps realizing the same $\CAT(1)$ dual metric $(T^2,d)$ with $\sysc(d)>2\pi$, and let $h_1,h_2\colon T^2\to\R$ be their support height functions, with $u_i=e^{h_i}$. Suppose for contradiction that no orientation-preserving isometry of $\Hy^3$ fixing $\infty$ maps $(G_1,\Lambda_1)$ onto $(G_2,\Lambda_2)$ compatibly with the markings and the given isometry between the dual metrics. Set $S:=\supp(\mu_d)$.

If $h_2-h_1$ were constant on $S$, say $h_2-h_1\equiv c$, then dilating $G_1$ vertically by $e^{-c}$ would make $h_1=h_2$ on $S$. Proposition~\ref{prop:flat-uniq}(2) then implies $h_1\equiv h_2$ on $T^2$, and Proposition~\ref{prop:height-uniq} supplies the required isometry of $\Hy^3$ fixing $\infty$, a contradiction. Therefore $\osc_S(h_2-h_1)>0$. Moreover, if $x_0\in T^2$ attains $\min_{T^2}u_i$, then Proposition~\ref{prop:flat-uniq}(1) expresses $N_{\pi_i(x_0)}=\sum_{j=1}^3\lambda_j N_{\pi_i(a_j)}$ with $a_j\in S$, $\lambda_j\ge 0$, and $\sum_{j=1}^3\lambda_j\ge 1$ (strict unless $x_0\in\{a_1,a_2,a_3\}$). Taking $\langle\cdot,-o_{\mathrm{vec}}\rangle$ gives $u_i(x_0)\ge(\sum_{j=1}^3\lambda_j)\min_{T^2}u_i$, forcing $\sum_{j=1}^3\lambda_j=1$ and thus $x_0\in S$. Consequently, $\min_S h_i=\min_{T^2}h_i$ for $i=1,2$.

Set $\Delta_{12}:=(\min_S h_2-\min_S h_1)-\min_S(h_2-h_1)$ and $\Delta_{21}:=(\min_S h_1-\min_S h_2)-\min_S(h_1-h_2)$. Adding gives
\[
\Delta_{12}+\Delta_{21} = -\min_S(h_2-h_1)-\min_S(h_1-h_2) = \osc_S(h_2-h_1) > 0.
\]
Swapping $G_1$ and $G_2$ if necessary, we obtain $\Delta_0:=\Delta_{12}>0$. Put $c_0:=\min_{T^2}h_2-\min_{T^2}h_1$, and choose points $x_+\in S$ attaining $h_1(x_+)=\min_{T^2}h_1$ and $x_-\in S$ attaining $(h_2-h_1)(x_-)=\min_S(h_2-h_1)=c_0-\Delta_0$. Necessarily $x_-\ne x_+$, because equality would give $c_0-\Delta_0=h_2(x_+)-\min_{T^2}h_1\ge\min_{T^2}h_2-\min_{T^2}h_1=c_0$, contradicting $\Delta_0>0$.

\emph{Step 1.} Fix global constants depending only on $(G_1,G_2,d)$:
\begin{gather*}
h_{\min,0} := \min\!\bigl(\min_{T^2}h_1,\ \min_{T^2}h_2\bigr)-1, \qquad H_{\max} := \max\!\bigl(\max_{T^2}h_1,\ \max_{T^2}h_2\bigr)+1, \\
r_1 := \frac{1}{2}\!\left(\arccos\!\bigl(e^{-(H_{\max}-h_{\min,0})}\bigr)+\frac{\pi}{2}\right)\in\left(0,\frac{\pi}{2}\right), \qquad M_u^{(0)} := \frac{e^{H_{\max}}}{\cos r_1}, \qquad M_0 := 2M_u^{(0)}, \\
L_h := M_0 e^{-h_{\min,0}}, \qquad A^*_{\max} := 2\Area(T^2,d), \\
C_0 := \ln M_0-h_{\min,0}, \qquad C_1 := C_0+10, \qquad C_2 := C_1+6.
\end{gather*}
For every $\Delta\in(0,1/8)$, the bound of Lemma~\ref{lem:net-grad}(4) satisfies $\frac{4e^{H_{\max}}}{3\cos\Delta\cos(2\Delta)}<1.5\,e^{H_{\max}}<M_0$. Thus any polyhedral cusp cone-manifold with $h_i\ge h_{\min,0}$ everywhere and $h_v\le H_{\max}$ on $V(\mathcal{T})$, under edge excess $\Delta\,\alpha_{\mathrm{edge}}\le\frac{1}{4}\cos(2\Delta)$, satisfies $\max_{T^2}u\le M_0$, $\osc_V(h)\le\ln M_0-h_{\min,0}=C_0$, and $|\nabla h|=|\nabla u|/u\le M_0 e^{-h_{\min,0}}=L_h$. Fix $(\eps_*,\delta_*,c_{\mathrm{ess}})$ from Proposition~\ref{prop:caseA} for $(T^2,d,C_2,r_1)$.

\emph{Step 2.} Choose $r_U\in\bigl(0,\min(\frac{1}{4}\sysess(d),\frac{1}{3}d(x_-,x_+))\bigr)$ small enough that $2L_h r_U<\frac{1}{16}\Delta_0$. Then $U_\pm:=B_d(x_\pm,r_U)$ are disjoint open balls with $2\nu_\pm:=\mu_d(U_\pm)>0$. Put $\tau:=\frac{1}{2}\Delta_0>0$, fix the constants $(R_{\mathrm{eff}},\lambda_1)$ of Theorem~\ref{thm:stab} for $(T^2,d,C_0,r_1,\nu_-,\nu_+)$, and define
\[
\eps := \frac{1}{5}\cdot\frac{1}{2}\min\!\left(\frac{\tau^2}{R_{\mathrm{eff}}},\ \lambda_1\tau\right) > 0.
\]
Every constant in Steps~1--2 depends only on $(G_1,G_2,d,x_-,x_+)$, independently of $\Delta$, $\mathcal{T}$, and $m$.

\emph{Step 3.} Let $\Delta_{\mathrm{mesh}}(d)>0$ denote the mesh threshold of~\cite[Theorem~7.4(3)]{PaperF}. Choose a coarse mesh $\Delta\in\bigl(0,\min(\frac{1}{8},\frac{1}{4}\sysess(d),\Delta_{\mathrm{mesh}}(d))\bigr)$ small enough that, by~\cite[Theorem~7.4]{PaperF} with $\sinh h_{\min,0}$ replaced by $e^{h_{\min,0}}$ using Proposition~\ref{prop:transport}(4), every intermediate metric along the truncated tripod-boomerang surgery without vertex splitting satisfies $\sysc>2\pi$ and each pass decreases $V$ by less than $\frac{\eps}{4}$, namely
\[
\frac{8(2+2\Delta+3\pi)\,M_0}{3e^{h_{\min,0}}}\,\sin(2\Delta)\,A^*_{\max} < \frac{\eps}{4}.
\]

\emph{Step 4.} Set $\delta:=10^{-3}$ and $S_{\mathrm{big}}:=\{p\in T^2 : A^*_p(d)\ge\min(10^{-8},\delta/4)\}$. Apply the coarse triangulation construction of~\cite[Proposition~6.3]{PaperF} to the closed $\CAT(1)$ surface $(T^2,d)$ with mesh $0.9\Delta$ and fixed vertex set $S_{\mathrm{fix}}:=S_{\mathrm{big}}\cup\{x_-,x_+\}$. Its proof applies with $\{x_-,x_+\}$ in place of $\{x_0\}$, using circumscribed polyhedral cusps $G_m\supset G_1$ from Lemma~\ref{lem:conv} instead of compact Fuchsian polyhedra in the estimate of the area of the branching set. We obtain a strictly short geodesic triangulation $\mathcal{T}$ of $(T^2,d)$ with $\{x_-,x_+\}\subset V(\mathcal{T})$, $l_e(d)\le 0.9\Delta$ and $\mu_d(\Int(e))=0$ for every $e\in E(\mathcal{T})$, all corner angles in $[19.5^\circ,134.5^\circ]$, and $A^*(T,d)<10^{-3}$ on every $T\in\mathcal{T}$. Because $S_{\mathrm{fix}}$ contains $\{x_-,x_+\}$ and each fixed vertex is surrounded by a disjoint ring of at least $6$ vertices, we have $|V(\mathcal{T})|\ge 14$, and Euler's formula on $T^2$ gives $E:=|E(\mathcal{T})|=3|V(\mathcal{T})|\ge 42\ge 9$. Since $3(4/3)^E<2^E$ holds for every $E\ge 3$, the combinatorial threshold of~\cite[Proposition~7.5]{PaperF} is satisfied. Furthermore, by Lemma~\ref{lem:net-grad}(3) and Proposition~\ref{prop:transport}(4)--(5), the coarse-path transport~\cite[Proposition~7.7]{PaperF} transfers to any lower height bound $h_{\min,0}\in\R$, fixing $V(\mathcal{T})$, the piecewise-spherical coarse limit metric $\overline{d}$, and constants $(\sigma_0,C_1^{\mathrm{co}},C_2^{\mathrm{co}})$ depending only on $(\overline{d},\mathcal{T},h_{\min,0},H_{\max})$.

\emph{Step 5.} Apply Proposition~\ref{prop:shaving} to $G_1$ and $G_2$ with $V(\mathcal{T})$ to obtain pulled-back dual metrics $\tilde d^i_m\to d$ uniformly, $\mu_{\tilde d^i_m}\rightharpoonup\mu_d$ weakly, $h^i_m\to h_i$ uniformly, and genuine convex polyhedral cusps $P^i=P(\tilde d^i_m,V(\tilde d^i_m),h^i_m)$ ($i=1,2$) for which every $A\in V(\mathcal{T})$ is stationary and strictly conical. Take $m$ large enough that $\|\tilde d^1_m-d\|_\infty<\delta_*$, $\Area(T^2,\tilde d^i_m)<A^*_{\max}$, and $V(\tilde d^1_m)$ is an $r_1$-net in $(T^2,\tilde d^1_m)$ by Lemma~\ref{lem:net-grad}(2), since $r_1>\arccos(e^{-(H_{\max}-h_{\min,0})})>\arccos(e^{-\osc(h_1)})$. Enlarge $m$ if needed so that $h_{\min,0}+\frac{1}{2}\le h^i_m(x)\le H_{\max}$ and $|h^i_m(x)-h_i(x)|<\frac{1}{32}\Delta_0$ for all $x\in T^2$ ($i=1,2$), that $\tilde d^1_m(x_\pm,w)<2r_U$ for every $w\in U_\pm$, and---by the Portmanteau theorem on the open balls $U_\pm$---that $W_\pm:=V(\tilde d^1_m)\cap U_\pm$ satisfy $A^*(W_\pm)=\mu_{\tilde d^1_m}(U_\pm)>\nu_\pm>0$. Finally, take $m$ sufficiently large so that all thresholds for preliminary removal of cone points from coarse edges~\cite[Corollary~6.2 and Proposition~7.5]{PaperF}, truncated tripod-boomerang surgery~\cite[Theorem~7.4]{PaperF}, and coarse-path transport~\cite[Proposition~7.7]{PaperF} are satisfied: every intermediate metric along the deformation in Step~6 satisfies $\sysc>2\pi$, clearing cone points from coarse edges decreases $V$ by less than $\frac{\eps}{4}$ in both directions, and the coarse path from $\overline{d}_2$ to $\overline{d}_1$ decreases $V$ by less than $\frac{\eps}{2}$.

\emph{Step 6.} Set $h_{\min}^*:=\min_{V(\tilde d^2_m)}h^2_m$. By Step~5, $h_{\min}^*$ satisfies the two bounds
\[
h_{\min}^* > \min_{T^2}h_2 - \frac{1}{32}\Delta_0 \qquad \text{and} \qquad h_{\min}^* \ge h_{\min,0}+\frac{1}{2} > h_{\min,0}.
\]
Transport $P^2$ along the path $\tilde d^2_m\to(\tilde d^2_m)^{\mathrm{cl}}\to\overline{d}_2\to\overline{d}_1\to(\tilde d^1_m)^{\mathrm{cl}}\to\tilde d^1_m$ using the surgeries of~\cite[Theorem~7.4 and Proposition~7.5]{PaperF} and the coarse-path transport of~\cite[Proposition~7.7]{PaperF}, applying Proposition~\ref{prop:transport} with height lower bound $h_{\min}^*$ while bounding perimeters uniformly by $e^{h_{\min}^*}>e^{h_{\min,0}}$ in Proposition~\ref{prop:transport}(4). Along the coarse segment $\overline{d}_2\to\overline{d}_1$ we use the coarse-path transport of Step~4; since $h_{\min}^*>h_{\min,0}$, the constant $C_2^{\mathrm{co}}$ does not depend on $m$. Along the full path, Proposition~\ref{prop:transport}(1) deletes flat vertices without altering the remaining heights; Proposition~\ref{prop:transport}(2) inserts non-coarse flat vertices $v'\notin V(\mathcal{T})$ with $h'_{v'}>h_{\min}^*$ and cumulative decrease in $V$ less than $\frac{\eps}{4}$ without altering coarse heights; Proposition~\ref{prop:transport}(3) lowers only obstructive heights while preserving $\min_V h'=\min_V h\ge h_{\min}^*$; and Proposition~\ref{prop:transport}(5) continues along each metric path while preserving $h_{\min}^*\le h_i\le h_{0,i}$.

This produces a cone-manifold $P^{12}=P(\tilde d^1_m,V(\tilde d^1_m),h^{12})$ satisfying $V(P^2)-V(P^{12})<\frac{7}{4}\eps<2\eps$, $h^{12}_v\le h^2_{m,v}\le H_{\max}$ for every $v\in V(\mathcal{T})$, and $h^{12}_i\ge h_{\min}^*$ for every $i\in V(\tilde d^1_m)$. Consequently, every $i\in V(\tilde d^1_m)$ satisfies both
\[
h^{12}_i > \min_{T^2}h_2 - \frac{1}{32}\Delta_0 \qquad \text{and} \qquad h^{12}_i \ge h_{\min,0}+\frac{1}{2} > h_{\min,0}.
\]
By Step~1 and Lemma~\ref{lem:net-grad}(4), $\osc_V(h^{12})\le C_0$ and $|\nabla h^{12}|\le L_h$, while Step~1 and Lemma~\ref{lem:net-grad}(3) give $\osc_V(h^1_m)\le\ln M_u^{(0)}-h_{\min,0}<C_0$ and $|\nabla h^1_m|\le M_u^{(0)}e^{-h_{\min,0}}<L_h$. Symmetrically, transporting $P^1$ along $\tilde d^1_m\to\overline{d}_1\to\overline{d}_2\to\tilde d^2_m$ produces $P^{21}=P(\tilde d^2_m,V(\tilde d^2_m),h^{21})$ satisfying $V(P^1)-V(P^{21})<2\eps$.

\emph{Step 7.} Shift $h^{12}$ by the constant $-c_0+\frac{1}{4}\Delta_0$, setting $\tilde h^{12}_i:=h^{12}_i-c_0+\frac{1}{4}\Delta_0$. By shift invariance (Proposition~\ref{prop:schlafli}), $V(\tilde d^1_m,\tilde h^{12})=V(P^{12})$ and $\osc_V(\tilde h^{12})=\osc_V(h^{12})\le C_0$. For every $w\in W_+$, since $\tilde d^1_m(x_+,w)<2r_U$, we obtain
\[
\tilde h^{12}_w > \min_{T^2}h_2 - \frac{1}{32}\Delta_0 - c_0 + \frac{1}{4}\Delta_0 = h_1(x_+)+\frac{7}{32}\Delta_0
\]
and
\[
h^1_{m,w} \le h^1_m(x_+)+2L_h r_U < h_1(x_+)+\frac{3}{32}\Delta_0,
\]
so $\tilde h^{12}_w>h^1_{m,w}$ for all $w\in W_+$. For every $w\in W_-$, since $\tilde d^1_m(x_-,w)<2r_U$, $h^{12}_{x_-}\le h^2_{m,x_-}<h_2(x_-)+\frac{1}{32}\Delta_0$, and $h_2(x_-)-c_0=h_1(x_-)-\Delta_0$, we obtain
\[
\tilde h^{12}_w \le h^{12}_{x_-}+2L_h r_U - c_0 + \frac{1}{4}\Delta_0 < h_1(x_-)-\frac{21}{32}\Delta_0
\]
and
\[
h^1_{m,w} \ge h^1_m(x_-)-2L_h r_U > h_1(x_-)-\frac{3}{32}\Delta_0,
\]
so $h^1_{m,w}-\tilde h^{12}_w>\frac{18}{32}\Delta_0>\frac{1}{2}\Delta_0=\tau$ for all $w\in W_-$.

Applying Theorem~\ref{thm:stab} to $P^1$ and $\widetilde P^{12}=P(\tilde d^1_m,V(\tilde d^1_m),\tilde h^{12})$ gives
\[
V(P^1)-V(P^{12}) = V(P^1)-V(\widetilde P^{12}) \ge \frac{1}{2}\min\!\left(\frac{\tau^2}{R_{\mathrm{eff}}},\ \lambda_1\tau\right) = 5\eps.
\]
On the other hand, since $P^2$ is the unique genuine convex polyhedral cusp realizing $\tilde d^2_m$, it is the global maximizer of $V(\tilde d^2_m,\cdot)$ on $\mathcal{H}(\tilde d^2_m)$, so $V(P^2)-V(P^{21})\ge 0$. Indeed, for any $C>\max(\osc_V(h^2_m),\osc_V(h^{21}))$, boundary critical points of $-V(\tilde d^2_m,\cdot)$ on $\partial X_C$ are excluded by Lemma~\ref{lem:sharp-osc} and the boundary exclusion of Theorem~\ref{thm:stab} Step~1 at $s=0$ (using~\cite[Lemma~6.11]{FI11}). Hence the inward pseudo-gradient flow at $s=0$ shows, as in Step~3 of the proof of Theorem~\ref{thm:stab}, that $[h^2_m]$ is the global maximizer on $X_C$ (cf.~\cite[Proposition~6.8]{FI11}). We add the two transport bounds and regroup the four terms:
\begin{align*}
4\eps &> \bigl(V(P^2)-V(P^{12})\bigr) + \bigl(V(P^1)-V(P^{21})\bigr) \\
&= \bigl(V(P^2)-V(P^{21})\bigr) + \bigl(V(P^1)-V(P^{12})\bigr) \ge 0 + 5\eps = 5\eps,
\end{align*}
a contradiction. Therefore there exists an orientation-preserving isometry of $\Hy^3$ fixing $\infty$ that maps $(G_1,\Lambda_1)$ onto $(G_2,\Lambda_2)$ compatibly with the markings and induces the given isometry between the dual metrics.
\end{proof}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AZ67}
A.~D. Aleksandrov and V.~A. Zalgaller, \emph{Intrinsic geometry of surfaces},
  Translations of Mathematical Monographs, vol.~15, Amer. Math. Soc.,
  Providence, RI, 1967, doi:10.1090/mmono/015; translated from \emph{Trudy Mat.
  Inst. Steklov.} 63 (1962), 1--262.

\bibitem{BH99}
M.~R. Bridson and A.~Haefliger, \emph{Metric spaces of non-positive curvature},
  Grundlehren der mathematischen Wissenschaften, vol. 319, Springer-Verlag,
  Berlin, 1999.

\bibitem{CHRT25}
S.~Chowdhury, H.~Hu, M.~Romney, and A.~Tsou, \emph{On {CAT}($\kappa$)
  surfaces}, Differential Geom. Appl. \textbf{101} (2025), Paper No. 102307,
  doi:10.1016/j.difgeo.2025.102307; numbering as in arXiv:2309.13533v3.

\bibitem{Far04}
M.~Farber, \emph{Topology of closed one-forms}, Mathematical Surveys and
  Monographs, vol. 108, Amer. Math. Soc., Providence, RI, 2004,
  doi:10.1090/surv/108.

\bibitem{FI09}
F.~Fillastre and I.~Izmestiev, \emph{Hyperbolic cusps with convex polyhedral
  boundary}, Geom. Topol. \textbf{13} (2009), no.~1, 457--492,
  doi:10.2140/gt.2009.13.457; arXiv:0708.2666.

\bibitem{FI11}
\bysame, \emph{Gauss images of hyperbolic cusps with convex polyhedral
  boundary}, Trans. Amer. Math. Soc. \textbf{363} (2011), no.~10, 5481--5536,
  doi:10.1090/S0002-9947-2011-05325-0; numbering as in arXiv:0908.2044v1.

\bibitem{FIV16}
F.~Fillastre, I.~Izmestiev, and G.~Veronelli, \emph{Hyperbolization of cusps
  with convex boundary}, Manuscripta Math. \textbf{150} (2016), no.~3--4,
  475--492, doi:10.1007/s00229-015-0814-y; arXiv:1505.04412.

\bibitem{LLR26}
F.~Luo, Y.~Luo, and Z.~Rao, \emph{A rigidity theorem for convex sets in
  hyperbolic 3-space}, 2026, Preprint, arXiv:2602.23558v1.

\bibitem{Mil94}
J.~Milnor, \emph{The {S}chl\"afli differential equality}, Collected Papers of
  John Milnor, Vol. 1: Geometry, Publish or Perish, Inc., Houston, TX, 1994,
  pp.~281--295.

\bibitem{Pro23}
R.~Prosanov, \emph{Rigidity of compact {F}uchsian manifolds with convex
  boundary}, Int. Math. Res. Not. IMRN (2023), no.~3, 1959--2094,
  doi:10.1093/imrn/rnab270; arXiv:2007.14334.

\bibitem{Pro25}
\bysame, \emph{Dual metrics on the boundary of strictly polyhedral hyperbolic
  3-manifolds}, J. Differential Geom. \textbf{131} (2025), no.~3, 747--800,
  doi:10.4310/jdg/1760727085; arXiv:2203.16971.

\bibitem{Res93}
Yu.~G. Reshetnyak, \emph{Two-dimensional manifolds of bounded curvature},
  Geometry {IV}: Non-regular {R}iemannian Geometry, Encyclopaedia of
  Mathematical Sciences, vol.~70, Springer-Verlag, Berlin, 1993,
  doi:10.1007/978-3-662-02897-1\_1, pp.~3--163.

\bibitem{Riv94}
I.~Rivin, \emph{Euclidean structures on simplicial surfaces and hyperbolic
  volume}, Ann. of Math. (2) \textbf{139} (1994), no.~3, 553--580,
  doi:10.2307/2118572.

\bibitem{Roc70}
R.~T. Rockafellar, \emph{Convex analysis}, Princeton University Press,
  Princeton, NJ, 1970.

\bibitem{Sch20}
J.-M. Schlenker, \emph{On the {W}eyl problem for complete surfaces in the
  hyperbolic and anti-de {S}itter spaces}, 2024, Preprint, arXiv:2012.14754v2.

\bibitem{PaperH}
T.~S. Tomar, \emph{Convex surfaces in de {S}itter space with prescribed
  metric}, 2026, Version 2, Zenodo, doi:10.5281/zenodo.25185363.

\bibitem{PaperF}
\bysame, \emph{Rigidity of compact {F}uchsian manifolds with convex boundary
  for general dual metrics}, 2026, Version 1, Zenodo,
  doi:10.5281/zenodo.25442160; aiXiv:2612.07501; Hexagon:2612.04759.

\bibitem{PaperQ}
\bysame, \emph{The {W}eyl problems for convex co-compact and geometrically
  finite hyperbolic 3-manifolds, and regularity of convex surfaces in de
  {S}itter space}, 2026, Version 4, Zenodo, doi:10.5281/zenodo.25390158.

\bibitem{Vol68}
Yu.~A. Volkov, \emph{An estimate of the deformation of a convex surface as a
  function of the change in its intrinsic metric}, Ukrain. Geometr. Sb.
  \textbf{5--6} (1968), 44--69, In Russian.

\bibitem{Zhao26}
X.~Zhao, \emph{Rigidity theorems for the {W}eyl problem of convex surfaces in
  hyperbolic 3-space}, 2026, Preprint, arXiv:2606.15402v2.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}